\documentclass[11pt]{article}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{authblk}
\usepackage{booktabs}
\usepackage{comment}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{physics}
\usepackage[labelformat=simple]{subcaption}
\usepackage[normalem]{ulem}
\usepackage{xcolor}

\hypersetup{
  colorlinks,
  linkcolor={red!50!black},
  citecolor={blue!50!black},
  urlcolor={blue!80!black}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\usepackage{dsfont}

\newcommand{\indicator}[1]{\mathds{1}_{#1}}

\newcommand{\E}{\mathbb{E}}

\renewcommand{\P}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\bA}{\mathbb{A}}

\newcommand{\cL}{\mathcal{L}}

\let\emptyset\varnothing

\allowdisplaybreaks

\usepackage{tikz}

\newcommand{\Var}{\mathrm{Var}}

\title{Quasi-long-range positional order in a system of hard disks in $\mathbb{R}^2$}
\author{}
\date{}

\begin{document}

\maketitle

\begin{abstract}
    We study the hard-disk gas in the plane at large fugacity $z$, building on finite-volume estimates from earlier work that established long-range bond-orientational order in this regime.
    We construct an extremal, translation-invariant Gibbs measure that retains this orientational order and, in addition, exhibits the quasi-long-range positional order expected of a two-dimensional solid.
    Specifically, the truncated pair density oscillates on a triangular lattice, and its leading waves decay as $|x|^{-\eta}$, where the exponent $\eta$ is of order $(\log z)^{-2}$.
    Moreover, once this power of the distance is divided out, the amplitude of each wave converges along rays to a strictly positive limit, with an error that decays as a power of the distance, uniformly in the direction.
    The proof rests on two estimates.
    First, a bound on the second derivative of the solution of a Poisson equation on the space of displacements yields a quantitative Gaussian limit for macroscopic displacement differences.
    Second, a comparison of conditional characteristic functions on annuli of increasing radii shows that the errors in the ratios of successive amplitudes are summable.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

\subsection{Background}
\label{sec:background}

The hard-disk gas is a basic model for the melting of a two-dimensional solid.
Its particles are disks of equal radius in the plane, which interact only through the constraint that no two of them overlap, so that its behavior depends on a single parameter, the fugacity~$z$, or equivalently the density.
Since the molecular dynamics simulations of Alder and Wainwright~\cite{alder1962phase}, which gave early evidence of a transition between a fluid and a solid phase, the model has served as a test case for theories of melting in two dimensions; we refer to the review of Strandburg~\cite{strandburg1988two} for the history of the subject up to the late 1980s.

What a two-dimensional solid is, however, is a subtle question.
In a crystal, each particle fluctuates about a site of a periodic lattice.
In two dimensions, though, long-wavelength elastic deformations make the mean square displacement of a particle from its ideal site grow logarithmically with the size of the system, so that distant particles cannot stay locked to a common lattice.
Accordingly, Mermin~\cite{mermin1968crystalline} proved that two-dimensional systems with a broad class of pair interactions have no crystalline order, in the sense of a periodic one-point density, by an argument in the spirit of the theorem of Mermin and Wagner on continuous spin symmetries~\cite{mermin1966absence}.
At the same time, he observed that his argument leaves room for long-range order in the orientations of the bonds between neighboring particles.

Building on this picture and on the theory of topological phase transitions of Kosterlitz and Thouless~\cite{kosterlitz1973ordering}, Halperin and Nelson~\cite{halperin1978theory,nelson1979dislocation} and Young~\cite{young1979melting} developed what is now called the KTHNY theory of two-dimensional melting.
In this theory, a two-dimensional solid has long-range bond-orientational order but only quasi-long-range positional order: its positional correlations decay as a power of the distance, with an exponent determined by its elastic constants.
The solid melts through the unbinding of dislocations into a hexatic phase, in which positional correlations decay exponentially while orientational correlations still decay as a power, and the hexatic phase in turn melts into an isotropic liquid through the unbinding of disclinations.
Even earlier, Jancovici~\cite{jancovici1967infinite} had computed the power-law decay of positional correlations in the two-dimensional harmonic crystal.

For hard disks, the nature of melting remained controversial for several decades.
Eventually, large-scale simulations by Bernard and Krauth~\cite{bernard2011two}, confirmed by Engel et al.~\cite{engel2013hard} with three different algorithms, found a two-step scenario that differs from the KTHNY theory in its second step: the transition from the solid to the hexatic phase is continuous, whereas the transition from the hexatic phase to the liquid is of first order.
In line with this literature, a \textbf{two-dimensional solid} is a state whose bond orientations have long-range order and whose positional order is quasi-long-range~\cite{bernard2011two,HD}.

Rigorous results on this question have mostly concerned the absence of order.
Fr\"ohlich and Pfister~\cite{frohlich1981absence} proved that the Gibbs measures of two-dimensional particle systems with sufficiently regular interactions are translation invariant, and Richthammer~\cite{richthammer2007translation} extended this conclusion to interactions with a hard core, the hard-disk gas included; Ioffe, Shlosman and Velenik~\cite{ioffe2002two} treated singular interactions in lattice models.
Later, Richthammer~\cite{richthammer2016lower} showed that the mean square displacement of a disk near the center of a box of side length~$n$ is at least of order $\log n$, and Mi{\l}o\'s and Peled~\cite{milos2015delocalization} adapted his method to prove that two-dimensional random surfaces with hard-core constraints delocalize logarithmically.
In the opposite direction, the preprint~\cite{HD}, on which the present paper builds, proves that the hard-disk gas has long-range bond-orientational order at large fugacity; among other questions, it leaves open the extremality of the Gibbs measure it constructs and the decay of positional correlations.

Positional order is a property of the displacements of the disks from the sites of a lattice, and its analysis therefore draws on the theory of random gradient models, also known as $\nabla\varphi$ models.
For uniformly convex interactions, the Helffer--Sj\"ostrand representation of covariances~\cite{helffer1994correlation} has been the basic tool since Naddaf and Spencer~\cite{naddaf1997homogenization} used it to identify the scaling limit as a Gaussian free field; see Brydges and Yau~\cite{brydges1990grad} for an earlier perturbative approach, and~\cite{giacomin2001equilibrium,biskup2011scaling} for further developments.
Quantitative refinements include the annealed estimates of Delmotte and Deuschel~\cite{delmotte2005estimating} on the derivatives of the Green function that underlies the Helffer--Sj\"ostrand representation, the strong central limit theorem of Conlon and Spencer~\cite{conlon2014strong}, and the regularity of the surface tension proved by Armstrong and Wu~\cite{armstrong2022regularity} with methods from quantitative homogenization.
The displacement field studied here falls outside these frameworks, however.
Indeed, the curvature of its interaction vanishes on open sets and becomes unbounded near the walls that keep neighboring disks apart, so the uniform convexity on which these methods rely is not available.

In this paper, we show that a Gibbs measure obtained from the construction of~\cite{HD} is a two-dimensional solid in the above sense, and we identify the leading asymptotics of its pair density.
This density oscillates on a triangular lattice, and its leading waves decay as $|x|^{-\eta}$ with an exponent $\eta$ of order $(\log z)^{-2}$.
Once this power of the distance is divided out, the amplitudes of the waves converge along rays.
Moreover, the exponent and the angular dependence of the amplitudes are determined by the elastic constants of a Gaussian field that describes the displacements on large scales, and the exponent is given by the same elastic formula as in the KTHNY theory.

\subsection{Model and notation}
\label{sec:model}

We identify the plane with $\mathbb C$ whenever convenient.
A \textbf{packing} is a locally finite set $X\subset\R^2$ such that $|x-y|\ge2$ for all distinct $x,y\in X$; we think of its points as the centers of disks of radius one, which then have disjoint interiors.
Let $\Lambda\subset\R^2$ be a bounded Borel set, and let $X'$ be a packing that plays the role of a boundary condition.
Then, the \textbf{hard-disk gas} in $\Lambda$ at fugacity $z>0$ with boundary condition $X'$ is the probability measure on packings $X$ that agree with $X'$ outside $\Lambda$, under which a configuration of $n$ points in $\Lambda$ has density proportional to $z^n/n!$ with respect to Lebesgue measure on $\Lambda^n$.
A probability measure $\mu$ on packings of the plane is a \textbf{Gibbs measure} if it satisfies the Dobrushin--Lanford--Ruelle equations: for every bounded Borel set $\Lambda$, the conditional law of $X\cap\Lambda$ given $X\setminus\Lambda$ is, $\mu$-almost surely, the hard-disk gas in $\Lambda$ with boundary condition $X$; see~\cite{ruelle1969statistical,georgii2011gibbs} for background on Gibbs measures.
By Richthammer's theorem~\cite{richthammer2007translation}, every Gibbs measure $\mu$ of the hard-disk gas is translation invariant, so it has a well-defined \textbf{intensity} $\rho=\E_\mu|X\cap[0,1)^2|$.

The positional correlations of $\mu$ are described by its pair density.
For a translation-invariant $\mu$, the \textbf{pair density} $\rho^{(2)}$ is the density, per unit area, of ordered pairs of distinct points as a function of their separation vector; in other words, for every measurable $g\ge0$ on $\R^2$,
\begin{equation}
    \label{eq:pair-density-def}
    \E_\mu\sum_{x\in X\cap[0,1)^2}\ \sum_{y\in X\setminus\{x\}}g(y-x)=\int_{\R^2}g(v)\,\rho^{(2)}(v)\,dv .
\end{equation}
On $\{|v|>2\}$, the pair density has the continuous version $v\mapsto z^2\mu\big(X\cap(B_2(0)\cup B_2(v))=\emptyset\big)$, where $B_2(\cdot)$ denotes an open Euclidean disk of radius two (Section~\ref{sec:pair-density}), and we always use this version.
The difference $\rho^{(2)}-\rho^2$ is the \textbf{truncated pair density}: it vanishes for a Poisson process, and its sign tells whether two disks are separated by a given vector more or less often than they would be if their positions were independent.
In reciprocal space, the corresponding object is the structure factor.
The \textbf{reduced covariance measure} $\rho\delta_0+(\rho^{(2)}(v)-\rho^2)\,dv$ is a positive-definite tempered distribution, so, by the Bochner--Schwartz theorem, its Fourier transform is a positive measure $\mathcal S_\mu$ on $\R^2$, the \textbf{structure factor} of $\mu$~\cite[Section~8.2]{daley2003introduction}.
Throughout, Fourier transforms are normalized as $\widehat f(k)=\int e^{-\mathrm ik\cdot x}f(x)\,dx$.

Bond orientations are measured as in~\cite{HD}.
Fix a smooth function $\chi:[0,\infty)\to[0,1]$ that equals one near $2$ and is supported in $(0,2.1)$.
For each center $x$ of a packing $X$, the \textbf{order parameter} of~\cite{HD} is
\[
    s_X(x)=\frac16\sum_{y\in X\setminus\{x\}}\chi(|y-x|)\Big(\frac{y-x}{|y-x|}\Big)^6,
\]
where the quotient is a complex number of modulus one.
Thus, $|s_X(x)|\le1$, because at most six disks fit within distance $2.1$ of a given one, and $s_X(x)=1$ at every center of a close packing whose bonds include the direction of the real axis.
For a translation-invariant $\mu$, we put
\[
    B_6(X)=\frac1{\rho_*}\sum_{x\in X\cap[0,1)^2}s_X(x),\qquad M_6(\mu)=\E_\mu B_6(X),
\]
where $\rho_*=1/(2\sqrt3)$ is the intensity of the close packing; thus, $M_6(\mu)$ is the \textbf{normalized sixth moment} of~\cite{HD}, the expected sixth moment per unit area, normalized by the density of the close packing.
In particular, $|M_6(\mu)|\le1$, since no translation-invariant random packing has intensity larger than $\rho_*$.

Finally, as in~\cite{HD}, we write $\bA_2=\{m(2,0)+n(1,\sqrt3):m,n\in\Z\}$ for the triangular lattice of spacing two, whose points are the centers of a close packing of unit disks.
For a lattice $\cL\subset\R^2$, its \textbf{reciprocal lattice} is $\cL^*=\{k\in\R^2:k\cdot y\in2\pi\Z\text{ for all }y\in\cL\}$; when $\cL$ is triangular, so is $\cL^*$, and the six shortest nonzero vectors of $\cL^*$ form a regular hexagon.
We write $o_z(1)$ for a quantity that tends to zero as $z\to\infty$, uniformly in all other parameters.
Unless indicated otherwise, $c$ and $C$ denote positive absolute constants whose values may change from one occurrence to the next, and a subscript, as in $C_z$ or $O_z(\cdot)$, indicates a constant that may depend on the quantities in the subscript.
We write $a\asymp b$ if $cb\le a\le Cb$, and $a\asymp_z b$ if the same holds with constants depending on $z$.
Appendix~\ref{app:notation} lists the parameters of the proof and the terms introduced along the way.

\subsection{Main result}
\label{sec:main-result}

\begin{theorem}
    \label{thm:main}
    Assume the results of~\cite{HD} recorded in Section~\ref{sec:inputs}.
    There are absolute constants $c,C,d_0>0$ such that, for every sufficiently large $z$, the hard-disk gas at fugacity $z$ has an extremal, translation-invariant Gibbs measure $\mu$ with the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{itm:main-orientation} Its bonds have long-range orientational order: $\operatorname{Re}M_6(\mu)=1-o_z(1)$, and
        \[
            \lim_{|x|\to\infty}\E_\mu\big[\overline{B_6(X)}\,B_6(X-x)\big]=|M_6(\mu)|^2 .
        \]
        \item \label{itm:main-waves} There are $\lambda=1+(1+o_z(1))/\log z$, an exponent $\eta$ with $c(\log z)^{-2}\le\eta\le C(\log z)^{-2}$, constants $L_{0,\infty},\sigma>0$ and, for each $k\in\mathcal K_+$, a strictly positive continuous function $A_k$ on the unit circle such that, uniformly in the direction of $x$ as $R=|x|\to\infty$,
        \begin{equation}
            \label{eq:main}
            \rho^{(2)}(x)-\rho^2
            =R^{-\eta}L_{0,\infty}\Big(2\sum_{k\in\mathcal K_+}A_k(x/R)\cos(k\cdot x)+O_z(R^{-\sigma})\Big).
        \end{equation}
        Here, $\mathcal K$ is the set of the six shortest nonzero vectors of the reciprocal lattice of $\lambda\bA_2$, and $\mathcal K_+\subset\mathcal K$ contains one vector from each pair $\{k,-k\}$.
        \item \label{itm:main-signs} For all $x$ with $|x|$ sufficiently large depending on $z$, the truncated pair density $\rho^{(2)}(x)-\rho^2$ is positive if $x$ lies within distance $d_0$ of $\lambda\bA_2$, and negative if $x$ lies within distance $d_0$ of the barycenter of an elementary triangle of $\lambda\bA_2$.
        On both sets, $|\rho^{(2)}(x)-\rho^2|\asymp_z|x|^{-\eta}$.
        \item \label{itm:main-peaks} For each $k\in\mathcal K$, there is $0<C_k<\infty$ such that $\mathcal S_\mu(B_r(k))\sim C_kr^\eta$ as $r\downarrow0$, where $B_r(k)$ is the Euclidean disk of radius $r$ about $k$.
    \end{enumerate}
\end{theorem}

Theorem~\ref{thm:main} shows that $\mu$ is a two-dimensional solid in the sense described above.
Part~\ref{itm:main-orientation} is the orientational order established in~\cite{HD}, and the limit in that part, in which $X-x$ denotes the translate of $X$ by $-x$, shows that the orientations of distant bonds are aligned with each other, as befits an extremal measure.
Part~\ref{itm:main-waves} describes the positional order.
Since the one-point density of $\mu$ is constant, positional order can only appear in correlations, and~\eqref{eq:main} shows that the truncated pair density is asymptotically a superposition of three plane waves along the shortest reciprocal vectors of $\lambda\bA_2$.
The amplitude of these waves decays as $R^{-\eta}$, and it depends on the direction of $x$ only through the functions $A_k$.
The error term in~\eqref{eq:main} is additive inside the parentheses, rather than relative to the sum of the waves, since the three waves can cancel each other at some points.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.5]
        \begin{scope}
            \clip (0,0) circle (5.6);
            \foreach \i in {-5,...,5}{
                \foreach \j in {-4,...,4}{
                    \draw[gray!45] ({2*\i+\j},{1.7320508*\j}) -- ++(2,0);
                    \draw[gray!45] ({2*\i+\j},{1.7320508*\j}) -- ++(1,1.7320508);
                    \draw[gray!45] ({2*\i+\j},{1.7320508*\j}) -- ++(-1,1.7320508);
                }
            }
            \foreach \i in {-5,...,5}{
                \foreach \j in {-4,...,4}{
                    \fill[blue!60!black] ({2*\i+\j},{1.7320508*\j}) circle (0.3);
                    \draw[red!75!black, thick] ({2*\i+\j+1},{1.7320508*\j+0.5773503}) circle (0.24);
                    \draw[red!75!black, thick] ({2*\i+\j+2},{1.7320508*\j+1.1547005}) circle (0.24);
                }
            }
        \end{scope}
        \draw[gray] (0,0) circle (5.6);
        \fill[blue!60!black] (7.2,1.2) circle (0.3);
        \node[anchor=west] at (7.7,1.2) {$\rho^{(2)}(x)-\rho^2>0$};
        \draw[red!75!black, thick] (7.2,-1.2) circle (0.24);
        \node[anchor=west] at (7.7,-1.2) {$\rho^{(2)}(x)-\rho^2<0$};
    \end{tikzpicture}
    \caption{Signs of the truncated pair density at large separations $x$, as described in Theorem~\ref{thm:main}\ref{itm:main-signs}.
    The filled disks show neighborhoods of the points of the lattice $\lambda\bA_2$, and the open circles show neighborhoods of the barycenters of its elementary triangles.
    The window shows a piece of the lattice far from the origin; in both kinds of neighborhoods, the modulus of $\rho^{(2)}(x)-\rho^2$ is of order $|x|^{-\eta}$.}
    \label{fig:signs}
\end{figure}

Part~\ref{itm:main-signs} makes the resulting pattern of signs explicit; see Figure~\ref{fig:signs}.
At large distances, two disks are separated by a vector near the lattice $\lambda\bA_2$ more often than they would be if their positions were independent, and by a vector near the center of a triangular hole of the lattice less often.
Part~\ref{itm:main-peaks} expresses the same power law in reciprocal space.
Where a crystal would have Bragg peaks, the structure factor has power-law singularities at the six shortest reciprocal vectors, with mass of order $r^\eta$ in a disk of radius $r$ about each of them; Section~\ref{sec:pair-asymptotics} describes the scaling profile of $\mathcal S_\mu$ near these points.

We keep the full separation vector in the pair density, rather than averaging over directions as is common in the physics literature, because the oscillations in~\eqref{eq:main} have the symmetry of the lattice and an angular average would damp them.
The quantities in~\eqref{eq:main} also have explicit descriptions.
On large scales, the displacements of the disks from the lattice behave like a Gaussian free field whose covariance is the inverse of an elastic tensor, and the exponent $\eta$ is the quadratic form of this inverse at $k/\log z$, averaged over directions.
By the symmetry of the lattice, the elastic tensor is isotropic, so it is determined by two elastic constants; these constants also govern the angular dependence of the amplitudes $A_k$.
The constant $L_{0,\infty}$ is a normalization.
Namely, it is the square of the limit of $R^{\eta/2}$ times the characteristic function, at $k/\log z$, of the displacement of one disk relative to the average displacement on an annulus of radius $R$ around it (Theorem~\ref{thm:exact}).
Both $\eta$ and $L_{0,\infty}$ can be recovered, up to errors that decay as a power of the size, from two averages on a single finite torus (Section~\ref{sec:pair-asymptotics}).

\subsection{Strategy of the proof}
\label{sec:strategy}

The proof starts from the construction of~\cite{HD}, which we recall in Section~\ref{sec:inputs} and use as an input.
On a torus whose size tends to infinity, the hard-disk gas is conditioned on an event whose cost per unit area is small, and two sequences of random replacements, the \textbf{structural procedure} and the \textbf{positional procedure}, then remove the defects of the packing at increasing length scales.
When the replacements succeed, the resulting configuration $Y$ is numbered by the sites $i$ of a discrete torus, and its centers take the form
\[
    y_i=\vartheta+D_ji+u_i/\log z,
\]
where $D_ji$ runs over a slightly dilated triangular lattice, $\vartheta$ is a uniformly random shift, and the \textbf{displacement field} $u$ has an explicit density $e^{-\mathcal H(u)}$.
The Gibbs measure $\mu$ of Theorem~\ref{thm:main} is a limit of the conditioned gases, taken before the maximization of the sixth moment over all Gibbs measures in~\cite[Section~17.6]{HD}.
We use the pressure comparison, the replacement kernels and the functional inequalities of~\cite{HD}, and we indicate at each step where they enter.

The density $e^{-\mathcal H}$ is that of a random gradient model.
Indeed, it depends on $u$ only through the increments of $u$ along the bonds of the lattice, its main part is a sum of convex \textbf{wall potentials} that keep neighboring disks apart, and the remaining interaction is weak, with a small Hessian.
Consequently, $u$ behaves on large scales like a massless Gaussian free field, and the variance of $u_n-u_0$ grows like $\log|n|$.
This logarithmic growth is the source of the power law.
To see why, note that a density wave with reciprocal vector $k$ detects the disk at site $n$ through the phase $e^{\mathrm ik\cdot y_n}$, to which the displacement contributes the factor $e^{\mathrm iq\cdot u_n}$ with $q=k/\log z$.
If $u_n-u_0$ were a centered Gaussian vector with covariance $v\log|n|$ times the identity, then
\[
    \E\,e^{\mathrm iq\cdot(u_n-u_0)}=|n|^{-v|q|^2/2},
\]
a power of the distance whose exponent is of order $(\log z)^{-2}$.

Turning this heuristic into a proof raises three difficulties, which the three parts of the paper address in turn.
First, the original configuration $X$ differs from the numbered configuration $Y$, and although the differences are rare, their effect must be small compared with a signal that decays to zero.
Second, $u$ is not Gaussian, so the mean of a phase is not determined by the variance of the displacement.
Third, identifying the exponent and the amplitude exactly requires a quantitative Gaussian approximation whose errors are summable over infinitely many scales.

Part~\ref{part:displacement} addresses the first difficulty.
Undoing the replacements of~\cite{HD} expresses the original disks near each site of $Y$ in terms of $u$ and of additional randomness (Section~\ref{sec:restoration}).
We show that, given $u$, the expected discrepancy between the original disks in the cell of a site and a single disk at that site is at most $e^{-cm_0}$, where $m_0$ grows with $z$.
Moreover, this discrepancy depends on $u$ only through nearby displacement differences, and it decorrelates between distant cells.
The last two properties matter as much as the first, because a small but nonlocal error could still dominate correlations that decay to zero.
Section~\ref{sec:variance} then compares the variance of linear statistics of $u$ with the lattice Dirichlet energy.
For the lower bound, the perturbation of $u$ moves clusters of nearly touching disks together and thereby avoids the large curvature of the walls, in the spirit of Richthammer's treatment of hard cores, in which a perturbation is slowed down near touching disks~\cite{richthammer2007translation,richthammer2016lower}.

Part~\ref{part:power-law} addresses the second difficulty and proves power-law bounds.
Its central estimate, in Section~\ref{sec:annular-transfer}, is a decorrelation property of $u$: conditioning an observable of the displacement differences near the origin on the differences outside a much larger square reduces its fluctuations by a fixed factor.
We prove it with a Poisson equation on the space of displacements, in the spirit of the Helffer--Sj\"ostrand representation.
A spatial cutoff of the solution yields a variable that correlates with the inner observable but is orthogonal to every exterior observable, and subtracting a multiple of this variable lowers the fluctuations.
The same section derives the extremality of $\mu$.
In Section~\ref{sec:pointwise}, we condition a phase on the exterior of squares of increasing size and divide out the phase of the average displacement on an annulus; the remaining centered part contracts relative to the decaying mean, which yields two-sided power-law bounds for the characteristic functions of displacement differences.
Sections~\ref{sec:fixed-windows} and~\ref{sec:pair-density} transfer these bounds, first to smoothed density fields of the original configuration and then to the pair density itself.
In particular, they prove the signs in part~\ref{itm:main-signs} of Theorem~\ref{thm:main}, with $c|x|^{-C/(\log z)^2}\le|\rho^{(2)}(x)-\rho^2|\le C|x|^{-c/(\log z)^2}$ on the two sets described there; the upper bound holds for all large $|x|$.

Part~\ref{part:exact} addresses the third difficulty and determines the exponent and the amplitudes.
Its main estimate, in Section~\ref{sec:response}, concerns the solution of the Poisson equation with a linear source: its second derivative decays as a power of the distance between its two bond indices.
Section~\ref{sec:limit} uses this estimate twice.
On the one hand, it shows that the inverse covariance of a plane wave of displacements is close to the elastic energy of a uniform strain, which is described by an elastic tensor.
On the other hand, combined with an identity for characteristic functions in the spirit of Stein's method~\cite{stein1986approximate,courtade2019existence} and of Chatterjee's second-order Poincar\'e inequalities~\cite{chatterjee2009fluctuations,nolen2014normal}, it gives a rate of convergence to a Gaussian limit for macroscopic averages of the displacement, and a comparison of two scales on a common torus carries this rate over to infinite volume.
Section~\ref{sec:exact} then compares the mean phases at radii $R$ and $2R$ by replacing the innermost phase with the phase of an annular average at a radius that is smaller than $R$ by a small power of $R$.
Both the error of this replacement and the error of the Gaussian approximation are summable over dyadic scales, which yields the convergence of the amplitudes.
Finally, Section~\ref{sec:pair-asymptotics} derives the asymptotics of the pair density and of the structure factor, which completes the proof of Theorem~\ref{thm:main}.

\subsection{Organization of the paper}
\label{sec:organization}

The rest of the paper is divided into three parts.
Part~\ref{part:displacement} (Sections~\ref{sec:inputs}--\ref{sec:variance}) recalls the construction of~\cite{HD} and the properties of the displacement field that we use, restores the original disks from the numbered configuration, and proves variance bounds for linear statistics of the displacements.
Part~\ref{part:power-law} (Sections~\ref{sec:annular-transfer}--\ref{sec:pair-density}) proves the decorrelation estimate and the extremality of $\mu$, and then power-law bounds for characteristic functions of displacements, for smoothed density fields and for the pair density.
Part~\ref{part:exact} (Sections~\ref{sec:response}--\ref{sec:pair-asymptotics}) proves the decay of second derivatives of solutions of the Poisson equation, the quantitative Gaussian limit and the convergence of the amplitudes, and it completes the proof of Theorem~\ref{thm:main}.
Appendix~\ref{app:notation} collects the parameters of the proof and a glossary of terms.

\part{The displacement field}
\label{part:displacement}

\section{The periodic construction}
\label{sec:inputs}

On a large torus, the construction of~\cite{HD} relates two configurations: the original configuration, which is a sample of a conditioned hard-disk gas, and the numbered configuration, which the structural and positional procedures of~\cite{HD} produce from it.
The proof uses three facts about them.
First, the numbered configuration is described by a displacement field with an explicit law.
Second, the laws of the original configuration converge along a subsequence to the Gibbs measure $\mu$ of Theorem~\ref{thm:main}.
Third, the law of the displacement field satisfies a Poincar\'e inequality and explicit bounds on its interactions.
The first fact explains why the main theorem of~\cite{HD} does not suffice here: positional order is a property of the displacements, and a bound on the sixth moment says nothing about their law.

\subsection{Two configurations on the same torus}
\label{sec:two-configurations}

As in~\cite{HD}, displacements are measured in units of $1/\log z$, the typical size of the gaps between neighboring disks, and we set
\[
    L=(\log\log z)^{1/40},\qquad m_0=L^{1.7},\qquad \varepsilon=(\log z)^{-1/64} .
\]
Here, $L$ bounds the upper arguments of the bonds and $\varepsilon$ is the smoothing scale of the lower walls, both of which are introduced below, while $m_0$ is the first of the parameters $m_i$ of~\cite[(3.2)--(3.7)]{HD}, which control how rare the defects removed by the round with index $i$ are (Section~\ref{sec:restoration}).

The lattices of the construction are dilations of the lattice spanned by the columns of
\[
    D=\begin{pmatrix}2&1\\0&\sqrt3\end{pmatrix},
\]
that is, of the lattice $D\Z^2=\bA_2$ of centers of a close packing; in~\cite{HD}, the matrix $D$ is denoted by $B_0$.
At large fugacity, however, the disks are not packed that tightly.
Accordingly, let $s_j$ be the parameter of the lattice spacing that maximizes the pressure in~\cite[Proposition~11.2]{HD}, and set
\[
    \lambda_j=1+s_j/\log z,\qquad D_j=\lambda_jD ;
\]
the factor $\lambda_j$ is denoted by $a_j$ in~\cite{HD}.
The lattice $D_j\Z^2=\lambda_j\bA_2$ has spacing $2+2s_j/\log z$, so disks centered at its points are separated by gaps of width $2s_j/\log z$.
By~\cite[(11.8)]{HD}, $s_j\to s_\infty$ as $j\to\infty$, and by the uniform estimate on $s_j$ in~\cite[Proposition~11.2]{HD}, $s_\infty=1+o_z(1)$ as $z\to\infty$.
We define $\lambda_\infty=1+s_\infty/\log z$ and $D_\infty=\lambda_\infty D$, so that $D_\infty\Z^2=\lambda_\infty\bA_2$ is the lattice of Theorem~\ref{thm:main}, with $\lambda=\lambda_\infty$.
We write $\mathcal T^*=2\pi D_\infty^{-\mathrm t}\Z^2$ for its reciprocal lattice.

The construction takes place on the torus $\R^2/\ell D_j\Z^2$, whose side length $\ell=\ell(j)$ is chosen sufficiently large at each $j$, as in~\cite[Section~17.2]{HD}, with $\ell\to\infty$ as $j\to\infty$; we write $N=\ell^2$.
On this torus, we start with the periodic hard-disk gas and apply the rounds of the structural procedure, followed by the rounds of the positional procedure, as in~\cite[Section~17.2]{HD}; this includes the random choice of a root and of lattice axes, which~\cite{HD} uses to number the centers.
The rounds of both procedures are indexed by integers $i$, and they act on length scales that grow geometrically with $i$ (Section~\ref{sec:restoration}).
We write $i^{\mathrm{str}}$ for the first index of the structural procedure, which is denoted by $H$ in~\cite[(3.3)--(3.4)]{HD}.
Given $j\ge i^{\mathrm{str}}$, the structural rounds with indices $i^{\mathrm{str}}\le i<j$ are performed first, and their output is the state at \textbf{structural time} $j$.
The positional rounds with indices $0\le i<j$ follow, and their output, the \textbf{final state}, is the state at \textbf{positional time} $j$~\cite[Section~17.2]{HD}.
Throughout, we let $j\to\infty$ at fixed $z$.

The procedures relate two configurations on this torus.
The first one is the \textbf{original configuration} $X$, the initial point set, which is a sample of the periodic hard-disk gas conditioned on an event that we describe in the next subsection.
The second one is the \textbf{numbered configuration} $Y$ of~\cite[Section~17.2]{HD}, which is the configuration of the final state together with a numbering of its centers by the sites $i\in(\Z/\ell\Z)^2$.
On that event, its centers take the form
\begin{equation}
    \label{eq:positions}
    y_i=\vartheta+D_ji+u_i/\log z,\qquad \sum_iu_i=0 ,
\end{equation}
where the positions are lifted to the plane consistently with the periods $\ell D_j\Z^2$, and $\vartheta$ is a point of the torus.
The field $u=(u_i)_i$ is the displacement field: as~\eqref{eq:positions} shows, $u_i$ is the displacement of the $i$th center from its lattice site, measured in units of $1/\log z$.
In~\cite{HD}, the sites are labeled by the points $Di$ of $\bA_2$ rather than by $i$, and the increment of $u$ along a bond, which we denote by $\partial_eu$ below, is written $D_eu$.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.85]
        \coordinate (S0) at (0,0);
        \coordinate (S1) at (2.4,0);
        \coordinate (S2) at (1.2,2.078);
        \coordinate (S3) at (-1.2,2.078);
        \coordinate (S4) at (-2.4,0);
        \coordinate (S5) at (-1.2,-2.078);
        \coordinate (S6) at (1.2,-2.078);
        \foreach \a/\b in {S0/S1,S0/S2,S0/S3,S0/S4,S0/S5,S0/S6,S1/S2,S2/S3,S3/S4,S4/S5,S5/S6,S6/S1}
            \draw[gray!60, dashed] (\a) -- (\b);
        \foreach \c in {(0.15,0.05),(2.38,0.10),(1.26,1.938),(-1.08,2.178),(-2.50,-0.06),(-1.18,-1.928),(1.06,-2.078)}{
            \draw[thick] \c circle (1);
            \fill \c circle (0.045);
        }
        \foreach \s in {S0,S1,S2,S3,S4,S5,S6}{
            \draw[gray!80!black] (\s) ++(-0.09,-0.09) -- ++(0.18,0.18);
            \draw[gray!80!black] (\s) ++(-0.09,0.09) -- ++(0.18,-0.18);
        }
        \draw[blue!60!black, line width=1.6pt] (-1.9228,-0.8768) -- (-1.7572,-1.1112);
        \draw[blue!60!black] (-1.84,-0.994) -- (-3.9,-1.6)
            node[anchor=east, align=right] {gap $\approx(2s_j+n_\beta\cdot\partial_eu)/\log z$};
        \node[anchor=north] at (-1.18,-1.99) {$y_i$};
        \node[anchor=north] at (-2.50,-0.12) {$y_{i+\beta}$};
    \end{tikzpicture}
    \caption{A piece of the numbered configuration.
    The crosses indicate the points $\vartheta+D_ji$ of the dilated lattice, joined by dashed lines along the bonds, and each disk is centered at $y_i=\vartheta+D_ji+u_i/\log z$.
    The highlighted gap belongs to the bond from $i$ to $i+\beta$; to first order in $1/\log z$, its width is the lower margin of the bond divided by $\log z$.
    The displacements and the gaps are exaggerated.}
    \label{fig:numbered}
\end{figure}

The geometry of the numbered configuration is best described bond by bond; see Figure~\ref{fig:numbered}.
We use the positive triangular bonds of the index lattice, one for each unoriented edge: a bond $e$ joins a site $i$ to $i+\beta$, where $\beta$ is one of the three positive steps $e_1$, $e_2$ and $e_2-e_1$.
For such a bond, we write $\partial_eu=u_{i+\beta}-u_i$ for its displacement increment; its reference vector $D\beta$ has length two, and we write $n_\beta=D\beta/2$ for the corresponding unit vector.
By~\eqref{eq:positions}, the two centers of the bond are separated by
\[
    y_{i+\beta}-y_i=D\beta+(s_jD\beta+\partial_eu)/\log z ,
\]
so, to first order in $1/\log z$, the distance between them exceeds two by $(2s_j+n_\beta\cdot\partial_eu)/\log z$.
The quantity $2s_j+n_\beta\cdot\partial_eu$ is the \textbf{lower margin} of the bond; to first order, it is positive exactly when the two disks do not overlap.
Similarly, let $\mathcal S=\{\pm De_1,\pm De_2,\pm D(e_2-e_1)\}$ be the set of the six reference directions, which have length two.
For each $d\in\mathcal S$, the quantity $n_d\cdot(s_jD\beta+\partial_eu)$, where $n_d=d/2$, is an \textbf{upper argument} of the bond, and the construction keeps all upper arguments below $L$.
The lower margin is itself the upper argument with $d=D\beta$, since $n_\beta\cdot D\beta=2$.

\subsection{The crystal event}
\label{sec:numbered-branch}

The law of the displacement field is explicit only on a particular event, the \textbf{crystal event} of~\cite[Section~17.2]{HD}, which we now recall.
It is an event in the joint space of the original configuration and of the randomness used by the procedures, and it is the intersection of the following four events.
\begin{enumerate}
    \item At structural time $j$, there are exactly $N$ centers, all of which satisfy the neighborhood condition of~\cite[Section~2.2]{HD}, and there are no frozen sets.
    \item At structural time $j$, a center, the root, and one of its twelve coordinate systems are chosen uniformly at random, independently of everything else, and their continuation along the bond graph gives the full triangular graph on $(\Z/\ell\Z)^2$, with lifted periods $\ell D_je_a$ along the two coordinate directions $a=1,2$. The positional procedure is then run in these lattice coordinates, and it keeps the resulting numbering, the \textbf{retained numbering}, as part of its data.
    \item At positional time $j$, there are no frozen sets and no surviving structural factors.
    \item The configuration of the final state is a crystal configuration in the sense of~\cite[Section~17.2]{HD}: in the retained numbering, its centers satisfy~\eqref{eq:positions} with all smooth factors positive, that is, with all lower margins positive and all upper arguments below $L$.
\end{enumerate}
On the crystal event, the law of the numbered configuration is explicit, as the following proposition states.

\begin{proposition}
    \label{prop:law}
    On the crystal event, the numbered configuration $Y$ has the form~\eqref{eq:positions}, where $\vartheta$ is uniformly distributed on the torus $\R^2/\ell D_j\Z^2$ and independent of $u$, and where the conditional law of $u$ is
    \begin{equation}
        \label{eq:law}
        \nu(du)=\mathrm{const.}\exp(-\mathcal H_{j,s_j}(u))\,du
    \end{equation}
    on the space of fields $u$ with $\sum_iu_i=0$.
    Here, $\mathcal H_{j,s}$ is the Hamiltonian of~\cite[Sections~7 and~11]{HD}.
\end{proposition}

The law $\nu$ depends on $j$, $\ell$ and $z$, which we suppress from the notation.

\begin{proof}
    We first check that~\eqref{eq:positions} defines $\vartheta$ and $u$ unambiguously.
    On the crystal event, the short bond increments determine a lift of the positions to the plane, unique up to a common period, by the triangle and period conditions of~\cite[Fact~17.7(2)]{HD}.
    For this lift $\tilde y$, the array $w_i=\tilde y_i-D_ji$ is periodic.
    We therefore set $\vartheta=\bar w$ modulo periods and $u_i=(\log z)(w_i-\bar w)$, where the bar denotes the average over the sites, so that~\eqref{eq:positions} holds.
    Moreover, since no frozen bonds survive, each bond carries its smooth factor almost surely, and by~\cite[(17.7)]{HD}, the argument of this factor, the scaled bond vector of the bond, is $s_jD\beta+\partial_eu$.
    Thus, the conditions on the margins in the definition of the crystal event hold in these very coordinates.
    Note also that the numbering is the one retained from the structural output, so no new root is chosen from the final positions.

    Next, we compute the density, starting from the output of the structural procedure, before any positional round.
    On the numbered domain, the density of this output, including the choice of the root and the axes, is the one given in~\cite[Fact~17.7(2)]{HD}, with the prefactor $1/(12N)$; the assignment of the labels has canceled the factorial that the unordered configuration carries.
    The positional rounds then preserve the numbered graph and the periods.
    To account for them, we evaluate the density formula~(5.4) of~\cite[Proposition~5.4]{HD} at the final state.
    In this evaluation, the arguments of every earlier factor are the final positions, with no surviving defects or restrictions, even though the actual configurations at earlier times may contain defects.
    Moreover, no classes occur, every unselected structural factor contributes one, and every single-site factor equals its bulk version.
    The resulting unnormalized measure on the crystal event is
    \[
        \frac{1}{12N}\,e^{NH_j-\mathcal H_{j,s_j}(u)}\prod_vT^2\,dy_v ,
    \]
    where $H_j$ is the log fugacity per site at round $j$~\cite[(11.2)]{HD}.
    Its total mass is the weight of the crystal event in the sense of~\cite[Section~17.2]{HD}, that is, the partition function of the periodic hard-disk gas times the probability of the crystal event.

    It remains to identify the domain of this measure and to change variables.
    By the support calculation following~\cite[Proposition~5.5]{HD}, the measure charges the whole positive domain of the product of the bond factors.
    Moreover, when the surviving lists are empty, the initial bond factors in~(5.4) of~\cite{HD} are precisely the smooth factors, and~\cite[Lemma~17.6(b)]{HD} verifies the graph and list conditions throughout their positive domain.
    Finally, by~\cite[Lemma~17.6]{HD} and the Jacobian calculation of~\cite[Proposition~17.8]{HD}, the product measure $\prod_vT^2\,dy_v$ equals $NT^2\,d\vartheta\,du$, and the change of variables from $(y_v)_v$ to $(\vartheta,u)$ is one-to-one.
    Normalizing the measure therefore gives~\eqref{eq:law}, with $\vartheta$ uniform and independent of $u$.
\end{proof}

Two consequences of this proof will be used later.
First, by~\cite[Proposition~17.8 and Corollary~17.9]{HD}, conditioning on the crystal event costs little per unit area, so the estimates on the original configuration in~\cite[Sections~17.3--17.5]{HD} apply.
Second, conditioning on the crystal event does not reweight the history of the construction.
Indeed, by~\cite[Fact~17.7(4)]{HD}, the crystal event is measurable with respect to the state after any given round together with the randomness used after that round, so the conditional law of the earlier history given these data is unchanged by the conditioning.
This allows us to undo the replacements in Section~\ref{sec:restoration}.

\subsection{The limiting Gibbs measure}
\label{sec:gibbs-limit}

We now pass to the limit $j\to\infty$, which produces the Gibbs measure $\mu$ of Theorem~\ref{thm:main}.
Averages over the original configuration are taken under the conditioning on the crystal event, with an origin chosen uniformly on the torus, as in~\cite[Section~17.3]{HD}.
Moreover, the joint law of the original configuration and the numbered configuration, viewed relative to the numbered centers, is invariant under translations of the indices; this follows from the translation covariance of the procedures, which we verify in Section~\ref{sec:restoration}.

\begin{proposition}
    \label{prop:gibbs-limit}
    Along a subsequence of $j\to\infty$, the laws of the original configuration $X$, conditioned on the crystal event and seen from an origin chosen uniformly on the torus, converge on bounded local observables to a translation-invariant Gibbs measure $\mu$ of the hard-disk gas at fugacity $z$ with $\operatorname{Re}M_6(\mu)\ge1-o_z(1)$.
\end{proposition}

\begin{proof}
    These laws are the laws $Q_j$ of~\cite[Section~17]{HD}, so this is~\cite[Propositions~17.11 and~17.12 and Lemma~17.13]{HD}: the first of these results bounds the real part of the sixth moment from below uniformly in $j$, the second gives the DLR equations approximately, and the third shows that limit points of such laws are Gibbs measures.
    The pressure comparison of~\cite{HD} enters the proof at this step, through the lower bound on the probability of the crystal event.
\end{proof}

We fix such a limit $\mu$ for the rest of the paper.
Since $|M_6(\mu)|\le1$, Proposition~\ref{prop:gibbs-limit} yields the equality $\operatorname{Re}M_6(\mu)=1-o_z(1)$ in Theorem~\ref{thm:main}\ref{itm:main-orientation}; the limit in that part follows from the extremality of $\mu$, which we prove in Section~\ref{sec:ergodicity}.
Later sections pass to further subsequences in order to define limits of other quantities, but these subsequences leave $\mu$ unchanged.

\subsection{Bounds on the displacement law}
\label{sec:displacement-bounds}

Finally, we record the properties of the law $\nu$ that the proof uses, namely the structure of its Hamiltonian, a Poincar\'e inequality, and the rarity of small margins.
We write $H=\mathcal H_{j,s_j}$.
The main part of $H$ is its \textbf{wall part}
\[
    H_0=\sum_e\Big[U_-(2s_j+n_\beta\cdot\partial_eu)+\sum_{d\in\mathcal S}U_+\big(n_d\cdot(s_jD\beta+\partial_eu)\big)\Big],
\]
a sum over the bonds of potentials of their lower margins and of their upper arguments.
Here, $U_-(t)=-\log\Phi(t/\varepsilon)$ and $U_+(t)=-\log\Phi(2-2t/L)$, where $\Phi$ is the distribution function of the probability density on $(0,1)$ proportional to $\exp(-1/t-1/(1-t))$.
Since $\Phi$ is smooth, vanishes on $(-\infty,0]$ and equals one on $[1,\infty)$, the \textbf{lower wall} $U_-$ vanishes when the lower margin is at least $\varepsilon$ and tends to infinity as the margin decreases to zero.
Likewise, the \textbf{upper wall} $U_+$ vanishes when its argument is at most $L/2$ and tends to infinity as the argument increases to $L$.
In the notation of~\cite[(7.2)]{HD}, the walls $U_-$ and $U_+$ are denoted by $V$ and $C_\alpha$, and the function $\Phi$ by $\phi$; we use other letters because $V$ and $\phi$ denote other objects below.
In particular, $\nu$ is supported by the bounded open polytope on which all lower margins are positive and all upper arguments are below $L$, and its density vanishes faster than any power of the distance to the boundary of this polytope.
Besides its walls, $H$ contains the weak interaction $H-H_0$, whose size is controlled in Proposition~\ref{prop:displacement-bounds} below.
By~\cite[(11.3)--(11.4)]{HD} and the symmetry of the interactions in~\cite[Sections~5 and~11]{HD}, the law $\nu$ is centered, and it is invariant under translations of the indices and under the dihedral symmetries of the lattice, applied simultaneously to the indices and to the displacement vectors.

To state the bounds, we measure displacement fields with the norm
\[
    \|v\|_E^2=\sum_i\sum_{a=1}^2|v_{i+e_a}-v_i|^2 ,
\]
where the sum runs over all sites $i$ and the two coordinate directions $e_a$.
We write $E$ for the space of fields $v$ with $\sum_iv_i=0$, equipped with this norm, and $E^*$ for its dual.
By the discrete Korn inequality of~\cite[Section~2.1]{HD}, which controls all bond increments by their stretches $n_\beta\cdot\partial_eu$, the norm $\|\cdot\|_E$ is equivalent to the Euclidean norm of the array of stretches, in which~\cite[Theorem~7.4]{HD} is stated.

\begin{proposition}
    \label{prop:displacement-bounds}
    For all sufficiently large $z$, uniformly in $j$ and in the period $\ell$, the following hold.
    \begin{enumerate}[label=(\alph*)]
        \item \label{itm:bounds-interaction} The walls are convex, and the absolute Hessian of the weak interaction $H-H_0$ in the metric of $E$ is bounded by $\omega=o_z(1)$. Moreover, for each fixed polynomial weight in the diameter, the local terms of $H-H_0$ and their first two derivatives in the increments are absolutely summable with that weight, once $z$ is large enough depending on the weight.
        \item \label{itm:bounds-poincare} The Poincar\'e inequality $\Var_\nu F\le C\,\E_\nu\|dF\|_{E^*}^2$ holds for smooth functions $F$ of $u$. Moreover, for every fixed $p\ge2$ and every linear function $F$ of $u$ with $\E_\nu F=0$, we have $\|F\|_{L^p(\nu)}\le C_p\|dF\|_{E^*}$.
        \item \label{itm:bounds-margins} For every set of $m$ bonds, no two of which share a site, and every $0<r<1$, the probability that all their lower margins are below $r$ is at most $(Cr^c)^m$. Moreover, the second derivative of every upper wall has bounded $L^2(\nu)$ norm, and, at fixed $z$, all first and second derivatives of the walls have bounded moments of every fixed order.
    \end{enumerate}
\end{proposition}

\begin{proof}
    Part~\ref{itm:bounds-interaction} follows from~\cite[(7.4)]{HD}, and the Poincar\'e inequality in part~\ref{itm:bounds-poincare} is~\cite[Theorem~7.4(a) and Section~11.1]{HD}.
    For the moment bound in part~\ref{itm:bounds-poincare}, we apply the Poincar\'e inequality to successive powers $F^{2^k}$, whose differentials are $2^kF^{2^k-1}\,dF$, and interpolate between the resulting bounds.
    Finally, part~\ref{itm:bounds-margins} follows from~\cite[Theorem~7.4(b,c)]{HD}, together with~\cite[(7.3) and Section~7.8]{HD} for the moments of the wall derivatives.
\end{proof}

Two remarks on uniformity simplify the statements in the rest of the paper.
First, the proof uses part~\ref{itm:bounds-interaction} with only finitely many polynomial weights, chosen independently of $z$, so a single threshold on $z$ serves all of them.
Second, the higher moments of linear functions of $u$, which we use at fixed $z$, require only part~\ref{itm:bounds-poincare}.
As announced in Section~\ref{sec:model}, unless subscripted or otherwise specified, the constants $c$ and $C$ in our estimates do not depend on the period $\ell$, on $j$ or on $z$, provided that $z$ is sufficiently large, and their values may change from one use to the next.

\section{Restoration of the original disks}
\label{sec:restoration}

The positional order in Theorem~\ref{thm:main} is a property of the original configuration $X$, whereas Proposition~\ref{prop:law} describes the numbered configuration $Y$.
Undoing the replacements of~\cite{HD} round by round, in the sense of~\cite[Section~4.4]{HD}, expresses the disks of $X$ near each numbered center in terms of the displacement field $u$ and of additional randomness; each \textbf{reverse step} of this procedure undoes the replacements of one round.
Lemma~\ref{lem:restoration} below shows that the expected correction to a single disk per site is exponentially small in $m_0$, that it depends only on nearby displacement differences, and that it decorrelates between distant sites.
All three properties are needed: a small error in the mean density alone would not suffice, since at large enough distances it would dominate a signal that decays as a power of the distance.

To compare the two configurations site by site, we assign to each numbered center a cell of the plane.
We work on the periodic lift and let $V_v$ be the Voronoi cell of $y_v$ among the final centers, assigning ties by the lexicographic order of the vectors from the point in question to the tied centers.
These cells contain $B_1(y_v)$, up to their boundaries, and they lie in $B_{C_0}(y_v)$ for a fixed $C_0$.
Indeed, by~\cite[Lemma~17.6]{HD}, the interpolation of the final positions on triangular faces differs from the affine map by a perturbation with Lipschitz constant $O(L/\log z)$, which gives a uniformly bi-Lipschitz map onto the plane and a uniform covering radius.
In particular, $V_v-y_v$ is determined by the relative positions of a bounded number of nearby numbered sites.

We record the original centers in these cells through the measures
\[
    \xi_v=\sum_{x\in X\cap V_v}\delta_{x-y_v},\qquad
    \Delta_v=\E[\xi_v\mid Y]-\delta_0 .
\]
By the packing condition, the mass of $\xi_v$ is uniformly bounded.
If no reverse step changes the configuration near $y_v$, then the cell $V_v$ contains exactly one original center, located at $y_v$, and $\xi_v=\delta_0$; thus $\Delta_v$ measures the expected effect of the replacements on the cell of $v$.
In the next lemma, the norm of a measure is its total variation, and $d(v,w)$ denotes the periodic maximum distance between the integer coordinates of the sites $v$ and $w$.

\begin{lemma}
    \label{lem:restoration}
    For any fixed $p>0$ and all sufficiently large $z$, uniformly in $j$ and in the admissible periods, almost surely
    \begin{align}
        \|\Delta_v\|&\le C e^{-c m_0}, \label{eq:rest-size}\\
        \|\Delta_v-\Delta_{v,r}\|&\le C_p e^{-c m_0}r^{-p},
        \qquad 1\le r<\ell/C_p, \label{eq:rest-local}\\
        \|\E[\xi_v\otimes\xi_w\mid Y]-\E[\xi_v\mid Y]\otimes\E[\xi_w\mid Y]\|
        &\le C_p e^{-c m_0}(1+d(v,w))^{-p}. \label{eq:rest-pair}
    \end{align}
    Here, $\Delta_{v,r}$ is a signed measure supported in $B_{C_0}(0)$, of norm at most $C e^{-c m_0}$, given by the same measurable function of $(u_{v+h}-u_v)_{|h|_\infty\le r}$ at each site $v$.
    In particular, the estimates apply to integrals of bounded measurable functions against these measures, without any regularity requirement on the functions.
\end{lemma}

The proof occupies the rest of the section.
We first describe a single reverse step, then show that its random choices can be localized near a target, and finally iterate over all reverse steps; Figure~\ref{fig:localized} illustrates the iteration.

\subsection{Reverse steps}
\label{sec:reverse-steps}

We reverse the construction one round at a time, starting from the numbered configuration, and we begin with the order of the reverse steps and the law of each of them.
First, we undo the positional rounds, in decreasing order of their indices.
At that point, we forget the initial bond factors and the choices of structural factors, and we retain only the structural output, which has no surviving frozen sets.
Then, we undo the structural rounds, again in decreasing order.
At each step, we first undo any scheduled conversion of a restriction and remove the walks drawn at that step.
Given the resulting state, we then draw the erased data from the conditional distribution~(5.5) of~\cite{HD}.

This conditional distribution remains valid even though we condition on the crystal event and on the final state.
To see why, let $S$ denote the output just before the new walks are drawn, and let $\mathcal G$ denote the information in those walks and in all subsequent draws.
Given $S$, the distribution of these draws does not depend on the erased data.
Hence, for every bounded function $f$ of the erased data,
\[
    \E[f\mid S,\mathcal G]=\E[f\mid S],
\]
and the right-hand side is computed by~(5.5) of~\cite{HD}.
Both the crystal event and the final state are measurable with respect to $(S,\mathcal G)$, by~\cite[Fact~17.7(4)]{HD}, so revealing them leaves this reverse kernel unchanged.
At the passage from one procedure to the other, the structural output suffices, because all subsequent choices depend on its past only through that output.

The reverse steps act on length scales that grow geometrically with the index.
We write $d_i$ for the larger of the two outer radii $R_i^{\mathrm{Pos}}$ and $R_i^{\mathrm{Str}}$ of~\cite{HD} at index $i$, one for each procedure, extending the formula for the structural radius to indices below $i^{\mathrm{str}}$.
Then, $d_{i+1}=Bd_i$ with $B>4$.
Moreover, by~\cite[(3.2)--(3.7)]{HD}, we have $m_i\le m_{i+1}\le\tau m_i$ with $\tau<2$, $\sup_i\log(2+d_i)/m_i=o_z(1)$, and, for all fixed $a,p>0$,
\begin{equation}
    \label{eq:rest-scales}
    \sum_{i\ge n}(1+d_i)^pe^{-am_i}\le C_{a,p}\,e^{-am_n/2}.
\end{equation}
In this notation, the law of a reverse step has the structure of a hard-core polymer gas in the sense of Koteck\'y and Preiss~\cite{kotecky1986cluster}, with the following three properties.

\begin{lemma}
    \label{lem:reverse-step}
    The reverse step at index $i$ has the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{itm:reverse-polymers} It first draws a family of polymers, with probability proportional to the product of their activities. Here, a polymer $S$ is a connected set of centers in a graph of degree at most $Cd_i^2$ whose edges have Euclidean length at most $Cd_i$; two polymers are incompatible if they meet or are adjacent, and only families of pairwise compatible polymers are drawn. The activities satisfy $0\le A_i(S)\le e^{-am_i|S|}$ for a fixed $a>0$.
        \item \label{itm:reverse-independence} Given the family, the old data are drawn independently for its different polymers: each selected polymer draws from its own integrand, divided by the mass of that integrand. The empty family has weight one.
        \item \label{itm:reverse-locality} The measure in the integral of a polymer $S$, including the checks that make its activity vanish, depends only on the data within distance $Cd_i$ of the vertices of $S$, and the changes made by the step are confined to the same region.
    \end{enumerate}
\end{lemma}

\begin{proof}
    The bound on the activities in part~\ref{itm:reverse-polymers} is~\cite[Proposition~4.5]{HD}.
    For part~\ref{itm:reverse-independence}, the checks, the survival ratio, the integration measures and the local weights in~(4.6) of~\cite{HD} factor over the components, by the proof of~\cite[Lemma~4.6]{HD}, so each selected polymer divides just its own integrand by its mass.
    Part~\ref{itm:reverse-locality} follows from~\cite[Sections~4.4 and~4.6 and Proposition~5.5]{HD}.
    Indeed, a graph search of range $Cd_i$ in bonds also has range at most $Cd_i$ in the plane, and a restored unordered list lies inside the retained curve.
    Moreover, in the component calculation, only the checks affected by a proposed insertion and the local ratios at the affected classes need to be read.
\end{proof}

Part~\ref{itm:reverse-locality} relies on a careful bookkeeping of the data of~\cite{HD}.
At each site, one must record membership in the surviving frozen sets and restrictions for each earlier evaluation of~(5.4) of~\cite{HD}, since a walk that meets the site may have its root far away.
For a deterministic deletion, we therefore read the indicators of the preceding evaluation at the site itself; in particular, these indicators cannot simply be reset on the entire set of a deleted walk, since an older walk may cover the same site.
On the other hand, a walk that is put back by an insertion has its whole set inside the changed region, since it cannot cross the clean annulus.
The same holds for a structural selection together with its converted frozen set, which contains the earlier restricted set, and before conversion, no erasure touching that restriction is allowed.

Finally, the reverse steps respect the symmetries of the construction.
All the rules above commute with a common translation of the centers and with a translation of the final lattice labels.
Indeed, the tests use coordinate differences, as in~(4.3) of~\cite{HD}, and even the choice of the mesh in~\cite[Lemma~4.4]{HD} rounds a displacement relative to the retained anchor, so a common translation of the original lists and of their simulated copies leaves it unchanged.
Moreover, the orders used in the graph searches and in the assignments of walks are relative to the starting coordinate system, with all choices of that system included, by~\cite[Sections~4.1 and~5.1--5.3]{HD}.
The period indices in a local lift change with the choice of representatives, but the lifted increments and the checks do not.
Lastly, the distinguished root serves only to assign the numbering and carries no exceptional interaction.
Consequently, the conditional laws of the relative cell measures $(\xi_v)_v$ given $Y$, jointly or individually, depend only on $u$, and they commute with translations of the indices; this is the translation covariance used in Section~\ref{sec:gibbs-limit}.
In particular, we may condition on $u$ instead of $Y$ in all three estimates of Lemma~\ref{lem:restoration}.

\subsection{Restricted draws}
\label{sec:localized-draws}

The polymers drawn in a reverse step may lie far from the cell of interest, and their draws may depend on distant data.
We now show that this dependence is weak: restricting the draw to a neighborhood of a target disk changes its outcome in the target only with small probability.

Fix a target disk of radius $W$ and a margin $t\ge C_1d_i$.
The \textbf{restricted draw} uses only the polymers that lie wholly in the disk enlarged by $t/2$, with the restriction of the full incompatibility graph to these allowed polymers, and it retains the resulting data on the target disk.
If $C_1$ is large enough, this draw uses only the input on the disk enlarged by $t$.
Indeed, every bond path that can certify the adjacency of vertices of allowed polymers lies in the larger disk, since it has at most $Cd_i$ bonds of bounded length; thus both adjacency and its failure are decided there, as are the local activities.
The same construction applies to two targets whose $t$-enlargements are disjoint, and their restricted draws are independent, since the allowed families have no incompatibilities across the gap.

\begin{lemma}
    \label{lem:localized-draw}
    Suppose that the full and the restricted draws at index $i$ receive inputs that agree in the $t$-enlargement of a target disk of radius $W$.
    Then, there is a coupling of the two draws under which the probability of a discrepancy in the target is at most
    \begin{equation}
        \label{eq:rest-step}
        C(1+W+d_i)^2e^{-cm_it/d_i}.
    \end{equation}
    Moreover, in a full or in a restricted draw, the probability that some insertion affects a given disk of radius $W$ is at most
    \begin{equation}
        \label{eq:rest-touch}
        C(1+W+d_i)^2e^{-cm_i}.
    \end{equation}
\end{lemma}

\begin{proof}
    The coupling swaps the two samples on clusters of polymers, as in Sheffield's cluster swapping~\cite{sheffield2005random}, and it controls discrepancies by paths of disagreement, as in disagreement percolation~\cite{vandenberg1994disagreement}.
    We take independent samples of the full family and of the restricted family, and we color each polymer according to its sample, keeping both copies if a polymer occurs in both.
    We then join incompatible polymers of opposite colors, and on every connected component that consists entirely of allowed polymers, we swap the colors.
    This involution preserves the weights.
    Indeed, both families remain compatible, all activities moved across agree, and the components and the decision to swap are unchanged by the swap.
    After the swap, the transformed full sample and the original restricted sample agree on every swapped component, and we couple the internal data of common polymers identically whenever the inputs agree on the regions that determine them.

    Under this coupling, a discrepancy in the target requires a simple path of incompatible polymers from within distance $Cd_i$ of the target to a polymer that is not allowed.
    The total size $k$ of such a path, counting vertices with multiplicity, is at least $ct/d_i$.
    Deleting all its specified polymers in each of the original independent samples shows that the probability of a specified colored path of size $k$ is at most $e^{-am_ik}$.
    On the other hand, the number of such paths of size $k$ is at most $C(1+W+d_i)^2(Cd_i)^{Ck}$.
    To see this, we choose the initial vertex in at most $C(1+W+d_i)^2$ ways, by the packing condition.
    We then traverse each polymer along a depth-first search of a spanning tree started at its entry vertex, and we start the next polymer at a vertex that is equal or adjacent to a vertex of the current one.
    The compositions of $k$ and the products of the numbers of exit choices cost at most a constant to the power $k$.
    Since $\log(2+d_i)=o_z(m_i)$, summing over $k\ge ct/d_i$ gives~\eqref{eq:rest-step}.
    Finally, counting single polymers in the same way proves~\eqref{eq:rest-touch}.
\end{proof}

\subsection{Iteration over the reverse steps}
\label{sec:restoration-proof}

We now combine the restricted draws over all reverse steps to prove Lemma~\ref{lem:restoration}.
The first estimate follows directly from~\eqref{eq:rest-touch}.
Indeed, $\xi_v=\delta_0$ unless some insertion affects $B_{C_0}(y_v)$, so summing~\eqref{eq:rest-touch} with $W=C_0$ over the reverse steps of both procedures and using~\eqref{eq:rest-scales} proves~\eqref{eq:rest-size}.
Together with the uniform bound on the masses of the cells, the same argument proves~\eqref{eq:rest-pair} when $d(v,w)$ is bounded.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.86]
        \foreach \cx/\name in {0/v, 6.2/w}{
            \foreach \r/\shade in {1.95/6, 1.62/11, 1.33/17, 1.02/24, 0.62/38}{
                \filldraw[fill=blue!\shade, draw=blue!45!black] (\cx,0) circle (\r);
            }
            \fill (\cx,0) circle (0.045);
            \node[anchor=north] at (\cx,-0.04) {$y_\name$};
        }
        \draw[->, thick] (-2.9,1.6) -- (-0.75,0.45);
        \node[anchor=east, align=right] at (-2.9,1.6) {reverse steps\\from $Y$ inward};
        \draw (1.33,0) -- (1.62,0);
        \node[anchor=south] at (1.475,0.02) {\small $t_i$};
        \draw[<->] (0,-2.35) -- (6.2,-2.35);
        \node[anchor=north] at (3.1,-2.4) {distance at least $C_2s$};
        \node[anchor=west, align=left] at (8.3,0.9) {outer disks:\\radius at most $Cs$};
        \draw (8.3,0.9) -- (7.9,0.65);
        \node[anchor=west, align=left] at (8.3,-0.9) {inner disks:\\$B_{C_0}(y_v)$, $B_{C_0}(y_w)$};
        \draw (8.3,-0.9) -- (6.55,-0.3);
    \end{tikzpicture}
    \caption{The localized reverse steps for two targets.
    To determine the original configuration in the inner disks, the reverse steps are applied from the numbered configuration inward: each restricted draw reads its input on a disk and supplies data on a smaller one, and consecutive radii differ by the margins $b_i$.
    Since the margins add up to at most $Cs$, the two localized trajectories are independent when the centers are at distance at least $C_2s$.}
    \label{fig:localized}
\end{figure}

For the other two estimates, we localize all reverse steps at once; see Figure~\ref{fig:localized}.
Given $s\ge1$, let $n$ be the first index with $d_n>s$.
At the steps with index $i\ge n$, we draw the empty family, but we still perform the deterministic deletions.
At the steps with index $i<n$, we use the restricted draw with margin
\[
    t_i=C_1\,2^{n-1-i}d_i .
\]
We start with the disk $B_{C_0}(y_v)$, on which we want to determine the original configuration, and, for a two-site estimate, also with $B_{C_0}(y_w)$.
Going backwards through the list of reverse steps, we determine the input radii by adding each margin when it is used.
Since $B>4$, the margins within each procedure decrease geometrically as the index decreases, and their sum over both procedures is at most $Cs$.
Thus, starting from $Y$, each restricted draw reads its input on a larger disk and supplies the data for the next step on a smaller one.
We require that the shortest period and, for two targets, the distance between their centers exceed $C_2s$ for a sufficiently large constant $C_2$.

These successive restrictions define local kernels.
In fact, on a full input, the law of the restricted family is that of the original step conditioned on the absence of all omitted polymers, an event of positive conditional probability, since the empty family is possible.
Thus, the whole restricted trajectory, completed on the torus in this way, is absolutely continuous with respect to the original one for each finite number of steps, and by the range estimates above, its required marginals use only the stated disks.
This argument also ensures that no unspecified extension of the input outside these disks enters the restricted draws.
The list and integration rules are measurable by~\cite[Section~5.4.1]{HD}, and one may assign them a default value outside their domains.

We now couple the original and the restricted trajectories as long as their inputs agree in the required disks.
At the omitted steps, with $i\ge n$, the sum of the bounds~\eqref{eq:rest-touch} is at most $Ce^{-c'm_n}$, since $W\le Cs$ and $s<d_n$.
At the remaining steps, the sum of the bounds~\eqref{eq:rest-step} is at most
\[
    C(1+s)^2\sum_{i<n}e^{-c\,2^{n-1-i}m_i}\le Ce^{-c'm_n} .
\]
Indeed, $2^{n-1-i}m_i\ge(2/\tau)^{n-i}m_n/2$ and $\log(2+s)\le\log(2+d_n)=o_z(m_n)$.
These estimates also cover the case $n>j$, by using only the steps that occur.
Consequently, for each fixed $p$, the probability that the two trajectories differ in the target disks is at most $C_pe^{-c''m_0}s^{-p}$, once $z$ is large enough depending on $p$.

It remains to turn this coupling into the estimates of the lemma.
For a single cell, we let $\Delta_{v,r}$ be the conditional mean measure of the restricted trajectory, minus $\delta_0$.
Its norm is at most $Ce^{-cm_0}$, by~\eqref{eq:rest-touch}.
By the bi-Lipschitz bound, its input uses only the final relative positions at lattice distance at most $C_3s$ from $v$, hence only the displacement differences in Lemma~\ref{lem:restoration} if we choose $s=r/C_3$ when $r\ge C_3$; for $r<C_3$, we set $\Delta_{v,r}=0$.
We also set $\Delta_{v,r}$ equal to zero on the exceptional arguments that violate the norm bound.
The coupling and the bounded mass of the cells then prove~\eqref{eq:rest-local}.
For two cells at a large distance $d(v,w)$, we take $s$ to be a sufficiently small fixed multiple of $d(v,w)$.
Since the two restricted samples are independent given $Y$, comparing the joint measure and each marginal with their restricted versions gives~\eqref{eq:rest-pair}.
This completes the proof of Lemma~\ref{lem:restoration}.

The proof uses the cell measures only through bounded observations of the original configuration near $y_v$, and it therefore extends as follows.

\begin{remark}
    \label{rem:restoration-general}
    The localization and the bounds on conditional covariances in Lemma~\ref{lem:restoration} hold for any uniformly bounded observation of the original configuration in $B_K(y_v)$, taken relative to $y_v$, for a fixed $K$, even if the observation also depends on the local geometry of the cell.
    It suffices to use $\max(K,C_0)$ in place of $C_0$ in the construction, and, for the analogue of~\eqref{eq:rest-size}, to subtract the value that the observation takes when no reverse step changes the configuration in $B_K(y_v)$.
    The constants may then depend on $K$ and on the bound on the observation.
\end{remark}

\section{Bounds on displacement fluctuations}
\label{sec:variance}

With the original disks under control, we turn to the displacement field itself.
Its basic property, on which the rest of the paper builds, is that linear statistics of $u$ fluctuate like those of a discrete Gaussian free field: their variances are comparable with the dual Dirichlet energy of the test array.
In particular, the displacement difference between two sites has logarithmically growing moments (Corollary~\ref{cor:log-moments}).
We write $-\Delta$ for the lattice Laplacian along the coordinate bonds, so that $\langle v,-\Delta v\rangle=\|v\|_E^2$ and $\langle l,(-\Delta)^{-1}l\rangle=\|l\|_{E^*}^2$.

\begin{lemma}
    \label{lem:elliptic}
    For every array $l=(l_i)_i$ of vectors with $\sum_il_i=0$,
    \[
        c\langle l,(-\Delta)^{-1}l\rangle
        \le\Var_\nu\sum_il_i\cdot u_i
        \le C\langle l,(-\Delta)^{-1}l\rangle .
    \]
\end{lemma}

The upper bound is a direct consequence of the Poincar\'e inequality, and the main content of the lemma is the lower bound.
It rests on an information inequality, which requires some notation.
For a smooth vector field $W$ on $E$, that is, a smooth map from the support of $\nu$ to $E$, we write
\[
    \delta W=dH[W]-\operatorname{div}W ,
\]
where $\operatorname{div}$ is the divergence in the Euclidean structure of $E$.
Whenever integration by parts is valid, $\E[F\,\delta W]=\E\,dF[W]$ for smooth functions $F$; in particular, $\E\,\delta W=0$, and the Cauchy--Schwarz inequality gives
\[
    \Var F\ge\frac{(\E\,dF[W])^2}{\E(\delta W)^2} .
\]
For a constant field $W=v$, the denominator equals $\E H''[v,v]$, which contains the full curvature of the walls.
At the lower walls, this curvature is of order $\varepsilon^{-2}=(\log z)^{1/32}$, so the constant field would lose a power of $\log z$.
To avoid this loss, we use a field that moves whole clusters of nearly touching disks together, so that the active lower walls do not see the perturbation.
This is in the spirit of Richthammer's treatment of hard cores, in which a perturbation is slowed down near touching disks~\cite{richthammer2007translation,richthammer2016lower}.

\begin{proof}[Proof of Lemma~\ref{lem:elliptic}]
    The upper bound is the Poincar\'e inequality of Proposition~\ref{prop:displacement-bounds}\ref{itm:bounds-poincare}, since the differential of $F=\sum_il_i\cdot u_i$ is the constant $l$.

    For the lower bound, we first define the clusters.
    Fix a small constant $\theta_0>0$.
    Given $u$, we open each bond independently with a probability that is a smooth function of its lower margin, equal to one when the margin is at most $\theta_0$ and to zero when it is at least $2\theta_0$, with derivative bounded by $C/\theta_0$.
    A bond is \textbf{possible} if its lower margin is at most $2\theta_0$, and we let $\operatorname{rad}(i)$ be the radius, in the graph distance of the triangular lattice, of the component of possible bonds that contains $i$.
    This radius has an exponential tail, uniformly in the torus.
    Indeed, a simple path of length $m$ contains a matching of at least $m/2$ bonds, and there are at most $6^m$ such paths starting from $i$, so the bound on small margins in Proposition~\ref{prop:displacement-bounds}\ref{itm:bounds-margins} applies once $\theta_0$ is small enough.
    We also choose $\theta_0$ so small that $\P(\operatorname{rad}(i)>0)<1/4$.
    Finally, we take $z$ so large that $\varepsilon<\theta_0$; then the bond of every active lower wall, that is, of every lower wall with margin below $\varepsilon$, is open with probability one.

    Next, for a deterministic field $v$ with $\sum_iv_i=0$, let $V_i(u)$ be the conditional expectation, given $u$, of the average of $v$ over the open component of $i$.
    This field is smooth at fixed period, and it sums to zero.
    The matrix $K$ defined by $Kv=\E V$ acts on the site index, and it is symmetric and stochastic, being an average of averaging matrices.
    Moreover, it commutes with shifts, and its diagonal entries are at least $3/4$, because the component of $i$ is $\{i\}$ with probability at least $3/4$.
    Since its rows sum to one, Gershgorin's theorem gives $K\ge I/2$.

    We now show that
    \[
        \E(\delta V)^2=\E\big\{H''[V,V]+\operatorname{tr}\big((dV)^2\big)\big\}\le C\|v\|_E^2 .
    \]
    For the identity, note that $\E(\delta V)^2=\E\,d(\delta V)[V]$, and that integrating by parts the term containing $dH[dV[V]]$ cancels the second derivatives of $V$; the fast decay of the density at the boundary of its support justifies these integrations by parts.
    For the bound, observe first that every active lower wall has equal endpoint velocities, since its bond is surely open, so the lower walls do not contribute to $H''[V,V]$.
    To bound the remaining terms, we use the Euclidean Hilbert--Schmidt norm to bound the trace.
    On the event $\operatorname{rad}(i)=d$, the partial derivatives of $V_i$ vanish outside the ball of radius $d+1$ about $i$ in the graph distance, and each of them is at most
    \[
        C_{\theta_0}(1+d)^2\sum_{e\subset B^{\mathrm{graph}}_{d+2}(i)}|\partial_ev| ,
    \]
    where $B^{\mathrm{graph}}_{d+2}(i)$ is the ball of radius $d+2$ about $i$ in the graph distance.
    To see this, we differentiate the opening probabilities one at a time, comparing the averages with a bond forced open and forced closed; only possible bonds in the component matter.
    The same bound, with $d=\operatorname{rad}(i)+\operatorname{rad}(j)+1$, holds for $V_i-V_j$ on a bond $ij$.
    After squaring, the multiplicities that come from the edges of each ball, from the derivatives and from the balls containing a fixed edge are polynomial in the radius, whereas the probabilities are exponentially small in it.
    For the terms of the upper walls, we apply the Cauchy--Schwarz inequality to the curvature on each such event, which retains an exponential bound.
    Summing these estimates proves the bound on $\E(\delta V)^2$, since the energy of $v$ on the triangular edges is at most $C\|v\|_E^2$, and since restricting the derivative to the zero-sum space only decreases its Hilbert--Schmidt norm.

    Finally, $\E[\delta V\,\langle l,u\rangle]=\E\langle l,V\rangle=\langle l,Kv\rangle$.
    We choose $v=(-\Delta)^{-1}l$.
    Since $K$ commutes with $-\Delta$ and $K\ge I/2$, the right-hand side is at least $\langle l,v\rangle/2=\langle l,(-\Delta)^{-1}l\rangle/2$, while $\E(\delta V)^2\le C\|v\|_E^2=C\langle l,(-\Delta)^{-1}l\rangle$.
    The information inequality above therefore gives the lower bound.
\end{proof}

Lemma~\ref{lem:elliptic} controls the variance of every linear statistic through the dual Dirichlet energy of its coefficients.
For the displacement difference between two sites, this energy grows only logarithmically with their distance, which gives the following moment bounds.

\begin{corollary}
    \label{cor:log-moments}
    For every fixed integer $m\ge1$ and all sites $n$,
    \[
        \E_\nu|u_n-u_0|^{2m}\le C_m\big(1+\log(2+|n|)\big)^m .
    \]
\end{corollary}

\begin{proof}
    Suppose first that $|n|\le\ell/10$.
    The kernel estimate of~\cite[Section~7.3]{HD}, used as in the proof of~\cite[Lemma~7.20]{HD}, bounds each coordinate of $u_n-u_0$ in absolute value by
    \[
        C\sum_e|\partial_eu|\Big(\frac1{1+d(e,0)}+\frac1{1+d(e,n)}\Big),
    \]
    where $e$ runs over the bonds of a square of side $O(1+|n|)$ that contains $0$ and $n$, and $d(e,x)$ is the distance from $x$ to the bond $e$.
    The sum of the squares of these coefficients is $O(1+\log(2+|n|))$, so by the Cauchy--Schwarz inequality, each coordinate of $u_n-u_0$ is a linear function of $u$ whose differential has $E^*$ norm at most $C(1+\log(2+|n|))^{1/2}$.
    The moment bound of Proposition~\ref{prop:displacement-bounds}\ref{itm:bounds-poincare} therefore gives the claim.
    For $|n|>\ell/10$, we use~\cite[Lemma~7.20]{HD} instead, together with $\ell<10|n|$ and the periodicity of the torus, and the same argument for the moments.
\end{proof}

\part{Power-law bounds}
\label{part:power-law}

\section{Decorrelation of displacement differences}
\label{sec:annular-transfer}

The variance bounds of Section~\ref{sec:variance} show that the displacement field fluctuates like a Gaussian free field, but they say nothing about how the fluctuations on different scales depend on each other.
This section proves the property on which Part~\ref{part:power-law} rests: displacement differences near the origin become nearly independent of those far away, in a quantitative form that can be iterated over all scales.
As a first application, we derive the extremality of $\mu$, which completes the proof of Theorem~\ref{thm:main}\ref{itm:main-orientation}.

We work on the index torus $(\Z/\ell\Z)^2$ with its periodic maximum distance $d$.
For a site $i$ and $r>0$, we write $B_r(i)=\{x:d(i,x)<r\}$ for the square of radius $r$ about $i$, and $A_r(i)=B_{2r}(i)\setminus B_r(i)$ for the corresponding annulus; when the center is the origin, we omit it from the notation.
By the \textbf{information} on a set of sites, we mean the collection of the differences $u_x-u_y$ over all pairs of sites $x,y$ in the set.
We write $\mathcal F_r(i)$ for the $\sigma$-field generated by the information on the complement of $B_r(i)$, and $P^i_r$ for the conditional expectation with respect to $\mathcal F_r(i)$, abbreviated $P_r$ when $i$ is the origin.
The $L^p$ norms of random variables are taken under $\nu$ and denoted by $\|\cdot\|_p$, and unless otherwise indicated, the radii used in the iterations are integers.

\begin{lemma}
    \label{lem:mix-ann}
    Given $0<\theta<1$, there is a power of two $b$, with $c_\theta (\log z)^{1/32}\le\log b\le C_\theta (\log z)^{1/32}$, such that the following holds for all sufficiently large $z$.
    For every $r\ge1$ with $100br<\ell$ and every bounded complex function $F$ of the information on $B_{3r}$,
    \[
        \|P_{br}F-\E F\|_2\le\theta\|F-\E F\|_2+C_\theta r^{-10}\|F\|_\infty .
    \]
    The constants are independent of the period and of the round index $j$.
\end{lemma}

In words, conditioning on the information outside a square that is $b$ times larger reduces the fluctuations of an inner observable by the factor $\theta$, up to a small additive error.
For the original configuration, the lemma yields the following proposition, which we prove at the end of the section.

\begin{proposition}
    \label{prop:extremality}
    The Gibbs measure $\mu$ of Proposition~\ref{prop:gibbs-limit} is ergodic under translations, and it is extremal among all Gibbs measures of the hard-disk gas at fugacity $z$.
    In particular, the tail $\sigma$-field of $\mu$ is trivial, and
    \[
        \lim_{|x|\to\infty}\E_\mu\big[f(X)\,g(X-x)\big]=\E_\mu f\cdot\E_\mu g
    \]
    for all bounded local functions $f$ and $g$.
\end{proposition}

Applied to $f=\overline{B_6}$ and $g=B_6$, Proposition~\ref{prop:extremality} gives the limit in Theorem~\ref{thm:main}\ref{itm:main-orientation}.

The proof of Lemma~\ref{lem:mix-ann} uses the weighted Poisson equation on the space of displacements, which we solve in Section~\ref{sec:weighted-poisson}.
A spatial cutoff applied to its solution gives a variable that correlates with the inner observable but is orthogonal to every exterior observable, and subtracting a multiple of this variable lowers the norm of the inner observable by a factor $1-c\varepsilon^2$ (Section~\ref{sec:cutoff}).
Iterating this step over about $\varepsilon^{-2}$ scales, each eight times larger than the previous one, gives the contraction factor $\theta$ (Section~\ref{sec:iteration}); see Figure~\ref{fig:iteration}.
The weak contraction per scale explains why $b$ must be as large as $\exp(C(\log z)^{1/32})$: the lower walls, whose curvature is of order $\varepsilon^{-2}=(\log z)^{1/32}$, limit how fast the information about the inner observable is lost.

\subsection{The weighted Poisson equation}
\label{sec:weighted-poisson}

We first solve the Poisson equation $\delta\nabla g=f$ on the space $E$ of Section~\ref{sec:displacement-bounds}, where $\nabla$ is the gradient in the Euclidean structure of $E$ and $\delta$ is the divergence introduced in Section~\ref{sec:variance}.
The operator $\delta\nabla$ is minus the generator of the Langevin dynamics that is reversible with respect to $\nu$, so this is the equation behind the Helffer--Sj\"ostrand representation of covariances~\cite{helffer1994correlation,naddaf1997homogenization}.
We write $\|\cdot\|_{\mathrm{HS}}$ for the Hilbert--Schmidt norm in the Euclidean structure of $E$, and we use Proposition~\ref{prop:displacement-bounds} in the form
\[
    \Var f\le C_*\E\|\nabla f\|_E^2,\qquad
    \nabla^2H_0\ge0,\qquad
    \|\nabla^2(H-H_0)\|_{\mathrm{op}}\le\omega=o_z(1),
\]
where $C_*$ is the Poincar\'e constant.

\begin{lemma}
    \label{lem:weighted-poisson}
    For every real, centered $f\in L^4(\nu)$, there is a vector field $V=\nabla g$ that solves $\delta V=f$ weakly, in the sense that $\E\,dh[V]=\E[hf]$ for all smooth bounded functions $h$ with bounded derivatives, and that satisfies
    \begin{align}
        \E\big(\|V\|_E^2+\|dV\|_{\mathrm{HS}}^2+\nabla^2H_0[V,V]\big)&\le C\|f\|_2^2, \label{eq:poisson-local}\\
        \E\|V\|_E^4&\le C\|f\|_4^4. \label{eq:fourth-local}
    \end{align}
    Moreover, every vector field $W$ for which the left-hand sides of~\eqref{eq:poisson-local} and~\eqref{eq:fourth-local} are finite satisfies
    \begin{equation}
        \label{eq:cut-div}
        \E|\delta W|^2\le\E\big(\|dW\|_{\mathrm{HS}}^2+\nabla^2H_0[W,W]+\omega\|W\|_E^2\big).
    \end{equation}
\end{lemma}

\begin{proof}
    We fix the period and let $\Omega$ be the open support of $\nu$.
    Following~\cite[Section~7.2]{HD}, we exhaust $\Omega$ by the sublevel sets $\Omega_n$ of the sum of the reciprocal positive wall margins.
    Above the minimum of this sum, these are smooth, bounded, convex domains, and for large $n$ they contain zero.
    The normalized restrictions $\nu_n$ of $\nu$ to these domains are centered, by the invariance of $\nu$ under translations of the indices.

    The Neumann problem on $\Omega_n$ requires a Poincar\'e inequality for $\nu_n$ that is uniform in $n$, which we now justify.
    We write $H=H_0+H_1$, where the wall part $H_0$ is convex and minimized at zero, and the weak interaction $H_1=H-H_0$ extends continuously to the closure of $\Omega$.
    For $0<r<1$, we put
    \[
        K_r=\sup_{r\le t\le1}\ t^{-\dim E}\exp\Big(\sup_{u\in\Omega}|H_1(tu)-H_1(u)|\Big).
    \]
    At fixed period, $K_r\to1$ as $r\uparrow1$.
    We fix $r$ and take $n$ so large that $r\overline\Omega\subset\Omega_n$.
    Then, the change of variables $v=tu$, together with $H_0(tu)\le H_0(u)$, gives $(t\,\cdot)_*\nu_n\le K_r\nu_n$ for $r\le t\le1$ and $(r\,\cdot)_*\nu\le K_r\nu(\Omega_n)\nu_n$.
    For smooth $h$ on the closure of $\Omega_n$, integration along radii gives
    \[
        \|h-h(r\,\cdot)\|_{L^2(\nu_n)}\le(1-r)\Big(\sup_{u\in\Omega}\|u\|_E\Big)\sqrt{K_r}\,\|\nabla h\|_{L^2(\nu_n;E)} .
    \]
    On the other hand,
    \[
        \Var_{\nu_n}h(r\,\cdot)\le\frac{\Var_\nu h(r\,\cdot)}{\nu(\Omega_n)}\le C_*r^2K_r\,\E_{\nu_n}\|\nabla h\|_E^2 .
    \]
    By the triangle inequality for the $L^2$ norm of centered functions, taking $r$ close enough to one gives a Poincar\'e constant of at most $2C_*$ for $\nu_n$, for all sufficiently large $n$.
    The required $n$ may depend on the period, but the resulting constant does not, and the argument works in either of the equivalent displacement metrics that we use.

    On $\Omega_n$, we center the source for the restricted law, still denoting it by $f$, and we solve the Neumann problem $\delta\nabla g=f$ with $\E_{\nu_n}g=0$.
    We put $V=\nabla g$ and $Q=\|V\|_E^2$.
    The energy identity $\E\|\nabla g\|_E^2=\E[fg]$ and the Poincar\'e inequality give $\E Q\le2C_*\E f^2$.
    Moreover, the Bochner identity of the Bakry--\'Emery calculus~\cite{bakry2014analysis} yields
    \[
        \tfrac12\,\delta\nabla Q=df[V]-\|dV\|_{\mathrm{HS}}^2-\nabla^2H[V,V],\qquad
        \partial_{\mathrm{out}}Q\le0 .
    \]
    The sign of the outward normal derivative follows from the convexity of $\Omega_n$ and the Neumann condition: on the boundary, $\nabla g$ is tangent, and $\partial_{\mathrm{out}}Q$ equals minus twice the second fundamental form evaluated at $\nabla g$.
    Integrating the identity gives~\eqref{eq:poisson-local}, just as in~\cite[Lemma~7.15]{HD}.
    Multiplying it by $Q$ before integrating gives
    \[
        \tfrac12\E\|\nabla Q\|_E^2
        \le\E\big(f^2Q-f\,dQ[V]+\omega Q^2\big)
        \le2\E(f^2Q)+\tfrac14\E\|\nabla Q\|_E^2+\omega\E Q^2 .
    \]
    We apply the Poincar\'e inequality to $Q$ and absorb the term with $\omega$; then, the Cauchy--Schwarz inequality proves~\eqref{eq:fourth-local}.

    These calculations apply first to smooth sources, and then, by approximation in $L^4$, to general ones.
    On a fixed domain of the exhaustion, one may also smooth the interactions, which are only $C^2$, in $C^2$ for the identities, since the density is bounded above and below there and the Poincar\'e inequality persists with an arbitrarily small loss.
    To pass to the full support, we extend $g$, $V$ and $dV$ separately by zero.
    The normalization of the mean and the energy bound also control $\|g\|_2$, so we can take weak limits in $L^2$, $L^4$ and $L^2$, respectively.
    On compact subsets of $\Omega$, the density is bounded above and away from zero, and testing there shows that the limiting fields are $\nabla g$ and its weak derivative; in particular, $dV$ is symmetric.
    Moreover, the weak Neumann identity on each $\Omega_n$ can be tested against the restriction of any smooth bounded function with bounded derivatives, so it passes to the limit, since the restricted means of $f$ tend to zero.
    Finally, lower semicontinuity on compact subsets, followed by the exhaustion, gives the bound for the nonnegative wall form as well.

    It remains to prove~\eqref{eq:cut-div}.
    For compactly supported smooth fields $W$, two integrations by parts give the identity $\E(\delta W)^2=\E\{\operatorname{tr}((dW)^2)+\nabla^2H[W,W]\}$, which implies~\eqref{eq:cut-div}, since $\operatorname{tr}((dW)^2)\le\|dW\|_{\mathrm{HS}}^2$ and $\nabla^2(H-H_0)\ge-\omega$.
    For a general field $W$, we first cut off at wall margins of size $t$, with a cutoff that equals one when all margins exceed $2t$ and vanishes when some margin is below $t$.
    The gradient of this cutoff tends to zero in $L^4$ as $t\to0$, by the decay of the density at fixed period, so the product rule and the Cauchy--Schwarz inequality give convergence in the norms on the right-hand side of~\eqref{eq:cut-div}.
    We then smooth inside the support and pass to the limit, also in the weak divergence identity.
\end{proof}

\subsection{Cutoff of the vector field}
\label{sec:cutoff}

Next, we localize the solution of the Poisson equation in space.
Since the cutoff changes the field near the walls, we first need control of the wall curvatures averaged over a square.
Let $U$ denote any single wall potential, evaluated at its argument; by~\cite[(7.3)]{HD}, its second derivative satisfies $0\le U''\le C\varepsilon^{-2}(1+U)^4$.
We write $J_e$ for the sum of the second derivatives of the walls on the bond $e$, and for $s\ge1$ with $100s<\ell$, we put
\[
    M_s=\Big(s^{-2}\sum_{e\subset B_{4s}}J_e^2\Big)^{1/2}.
\]

\begin{lemma}
    \label{lem:wall-average}
    There is an absolute constant $\bar C$ such that, for every fixed $p>0$,
    \begin{equation}
        \label{eq:wall-av}
        \|M_s\|_4\le C\varepsilon^{-2},\qquad
        \P\{M_s>\bar C\varepsilon^{-2}\}\le C_ps^{-p}.
    \end{equation}
\end{lemma}

\begin{proof}
    By the first paragraph of~\cite[Section~7.8]{HD}, every list of distinct walls $U_i$ satisfies
    \[
        \P\{U_i>v_i\text{ for every }i\}\le\exp\Big(-c\sum_iv_i\Big)\qquad(v_i>0).
    \]
    This gives the moment bound immediately.
    For the second estimate, we split the heights of the walls into dyadic intervals $[n,2n)$, starting from a sufficiently large constant.
    Heights above $s^{1/10}$ have total probability at most $Cs^2e^{-cs^{1/10}}$.
    At a lower level $n$, the probability that $m=\lceil s^2n^{-9}\rceil$ or more walls exceed $n$ is at most
    \[
        \binom{Cs^2}{m}e^{-cnm}\le e^{-c'nm} .
    \]
    These probabilities sum to at most $C_ps^{-p}$.
    Outside all of these events, $s^{-2}\sum_i(1+U_i)^8\le C$ by geometric summation, which proves~\eqref{eq:wall-av}.
\end{proof}

Now, let $f$ be a real, centered, bounded function of the information on $B_s$, and let $V$ be the solution given by Lemma~\ref{lem:weighted-poisson}.
We fix a deterministic cutoff $0\le\psi\le1$ on the sites that equals one on $B_s$, vanishes off $B_{2s}$, and is $C/s$-Lipschitz, and we define
\[
    W=\Pi\big(\psi(V-\bar V)\big),
\]
where $\bar V$ is the mean of $V$ over $B_{4s}$ and $\Pi$ subtracts the global mean.
The linear map $V\mapsto W$ has norm at most $C$ in the metric of $E$, by the product rule and the Poincar\'e inequality $\sum_{i\in B_{4s}}|V_i-\bar V|^2\le Cs^2\|V\|_E^2$ on the square; hence, also $\|dW\|_{\mathrm{HS}}\le C\|dV\|_{\mathrm{HS}}$.
For the wall form, we have
\[
    \nabla^2H_0[W,W]\le2\nabla^2H_0[V,V]+Cs^{-2}\sum_{e=(i,j)\subset B_{4s}}J_e|V_j-\bar V|^2
    \le2\nabla^2H_0[V,V]+CM_s\|V\|_E^2 .
\]
Indeed, each wall acts on a scalar projection of the bond increment, so the first bound follows by splitting that projection into the original one times $\psi_i$ and the error due to the cutoff.
The second inequality follows from the Cauchy--Schwarz inequality and the two-dimensional discrete Sobolev inequality
\[
    \Big(s^{-2}\sum_{i\in B_{4s}}|V_i-\bar V|^4\Big)^{1/2}\le C\|V\|_E^2 .
\]
To prove the latter, one can extend $V$ affinely on the triangular halves of the unit squares and apply the usual Sobolev and Poincar\'e inequalities after rescaling to a unit square.
On each half, the integral of the fourth power is comparable to the sum of the fourth powers at the vertices, by the equivalence of norms in finite dimension, and replacing the continuous mean by the discrete one costs only a fixed factor, by Jensen's inequality.

We now combine these bounds with~\eqref{eq:cut-div}.
We use Lemma~\ref{lem:wall-average} with a sufficiently high power $p$, and we use~\eqref{eq:fourth-local} on its exceptional event, where we apply H\"older's inequality with exponents $4$, $2$ and $4$ to $M_s$, $\|V\|_E^2$ and the indicator of the event, respectively.
Together with~\eqref{eq:poisson-local}, this gives
\begin{equation}
    \label{eq:div-control}
    \|\delta W\|_2^2\le C\varepsilon^{-2}\big(\|f\|_2^2+s^{-40}\|f\|_\infty^2\big).
\end{equation}
The factor $\varepsilon^{-2}$ in this bound, which comes from the curvature of the lower walls, determines the size of the contraction in the following lemma.

\begin{lemma}
    \label{lem:one-step}
    For every $s\ge1$ with $100s<\ell$ and every bounded complex function $f$ of the information on $B_s$,
    \begin{equation}
        \label{eq:rho-small-step}
        \|P_{2s}f-\E f\|_2\le(1-c'\varepsilon^2)\|f-\E f\|_2+Cs^{-20}\|f\|_\infty .
    \end{equation}
\end{lemma}

\begin{proof}
    We first consider a real, centered $f$, for which $W$ and~\eqref{eq:div-control} are available.
    The key point is that $\delta W$ correlates with $f$ but is orthogonal to every function of the exterior information:
    \[
        \E[f\,\delta W]=\|f\|_2^2,\qquad P_{2s}\,\delta W=0 .
    \]
    Indeed, on $B_s$ the differences of $W$ equal those of $V$, and off $B_{2s}$ they vanish.
    For the first identity, we approximate $f$ in $L^2$ by smooth functions $h$ of the information on $B_s$ and use $\E[h\,\delta W]=\E\,dh[W]=\E\,dh[V]=\E[hf]$.
    For the second, we test against smooth functions of the information on the complement of $B_{2s}$, whose differentials vanish in the direction of $W$.
    This is also why we work with differences throughout this section: $W$ agrees with $V$ on $B_s$ only up to an additive constant.
    Consequently, for $t=c\varepsilon^2$ with $c$ sufficiently small,
    \[
        \|P_{2s}f\|_2^2\le\|f-t\,\delta W\|_2^2\le(1-c\varepsilon^2)\|f\|_2^2+Cs^{-40}\|f\|_\infty^2 ,
    \]
    where the first inequality holds because $P_{2s}f=P_{2s}(f-t\,\delta W)$ and conditional expectations contract, and the second follows by expanding the square and using~\eqref{eq:div-control}.
    For a general bounded complex $f$, we apply this inequality to the real and imaginary parts of $f-\E f$, which are real, centered functions of the information on $B_s$, and we add the two resulting inequalities.
    Since $P_{2s}$ maps real functions to real functions, the left-hand sides add up to $\|P_{2s}f-\E f\|_2^2$, and taking square roots proves~\eqref{eq:rho-small-step}.
\end{proof}

\subsection{Iteration over scales}
\label{sec:iteration}

The contraction of Lemma~\ref{lem:one-step} applies only to functions of the information on a square, whereas the conditional expectation $P_sF$ is a function of the information outside a square.
To iterate the lemma, we show that this conditional expectation is, up to a small error, a function of the information on a surrounding annulus.

\begin{lemma}
    \label{lem:annular-approximation}
    If $f$ is a bounded function of the information on $B_s$, then $P_sf$ is within $Cs^{-20}\|f\|_\infty$, in essential supremum, of a function of the information on $B_{3s}\setminus B_s$ whose supremum is at most $\|f\|_\infty$.
\end{lemma}

\begin{proof}
    In the conditional integral that defines $P_sf$, we use one exterior displacement in this annulus as the origin, instead of the condition of zero total displacement; this linear change of coordinates on the quotient by translations has a constant Jacobian.
    In the numerator and in the denominator, we then drop the interactions that meet $B_s$ and have diameter at least $s$.
    By~\cite[(7.4)]{HD}, the sum of their absolute norms is $O(s^{-20})$, as follows by summing over the $O(s^2)$ sites of $B_s$ with a diameter weight of exponent at least $22$.
    All hard walls remain, and the other terms that involve exterior data but no interior variables cancel between the numerator and the denominator.
    Comparing positive densities, we conclude that the resulting normalized integral has the claimed dependence and error.
    On exterior inputs for which the conditional normalizer vanishes, we define the approximation to be zero.
\end{proof}

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.62]
        \fill[gray!14] (-5.4,-4.1) rectangle (6.4,4.1);
        \fill[white] (-3.6,-3.6) rectangle (3.6,3.6);
        \draw[thick] (-3.6,-3.6) rectangle (3.6,3.6);
        \draw[dashed] (-2.2,-2.2) rectangle (2.2,2.2);
        \draw[dashed] (-1.3,-1.3) rectangle (1.3,1.3);
        \draw[dashed] (-0.8,-0.8) rectangle (0.8,0.8);
        \fill[blue!25] (-0.45,-0.45) rectangle (0.45,0.45);
        \draw[blue!60!black] (-0.45,-0.45) rectangle (0.45,0.45);
        \fill (0,0) circle (0.05);
        \draw[->] (7.2,0.2) -- (0.5,0.2);
        \node[anchor=west] at (7.2,0.2) {$B_{3r}$: the function $F$};
        \draw[->] (7.2,-1.5) -- (1.35,-1.05);
        \node[anchor=west] at (7.2,-1.5) {intermediate squares $B_{4\cdot8^kr}$};
        \draw[->] (7.2,-3.0) -- (3.65,-3.0);
        \node[anchor=west] at (7.2,-3.0) {$B_{br}$};
        \node[anchor=west, align=left] at (7.2,3.2) {conditioning on the\\information outside $B_{br}$};
        \draw[->] (7.2,3.2) -- (5.4,3.75);
    \end{tikzpicture}
    \caption{The iteration in the proof of Lemma~\ref{lem:mix-ann}.
    The function $F$ depends on the information on the inner square.
    Conditioning on the information outside each dashed square in turn reduces the fluctuations of $F$ by a factor $1-c'\varepsilon^2$, and after about $\varepsilon^{-2}$ such steps, the square $B_{br}$ is reached and the fluctuations have decreased by the factor $\theta$.}
    \label{fig:iteration}
\end{figure}

\begin{proof}[Proof of Lemma~\ref{lem:mix-ann}]
    We apply Lemma~\ref{lem:annular-approximation} to $F$ at the successive radii $s=4r,\ 4\cdot8r,\ 4\cdot8^2r,\dots$; see Figure~\ref{fig:iteration}.
    By the tower property, Lemma~\ref{lem:one-step}, applied to the annular approximation of $P_sF$ on the square of radius $3s$, gives
    \[
        \|P_{8s}F-\E F\|_2\le(1-c'\varepsilon^2)\|P_sF-\E F\|_2+Cs^{-20}\|F\|_\infty ,
    \]
    where we also used that the $L^2$ norm of a conditional expectation decreases when the conditioning $\sigma$-field shrinks.
    We set $b=4\cdot8^m$ with $m=\lceil C_\theta\varepsilon^{-2}\rceil$, where $C_\theta$ is large enough that $(1-c'\varepsilon^2)^m\le\theta$.
    Iterating the last display $m$ times and summing the additive terms geometrically proves the lemma; moreover, $\log b\asymp_\theta\varepsilon^{-2}=(\log z)^{1/32}$, as claimed.
\end{proof}

\subsection{Extremality of the Gibbs measure}
\label{sec:ergodicity}

As a first application of Lemma~\ref{lem:mix-ann}, we now prove Proposition~\ref{prop:extremality}.
The idea is that bounded local observables of the original configuration, averaged over the cells, decorrelate at large distances: their conditional covariances given the numbered configuration are small by Remark~\ref{rem:restoration-general}, and their conditional means are functions of nearby displacement differences, which decorrelate by Lemma~\ref{lem:mix-ann}.

\begin{proof}[Proof of Proposition~\ref{prop:extremality}]
    Let $F$ be a bounded local function of the original configuration, and let $\bar F_j$ be its expectation at a uniform point of the torus.
    For each site $i$, we put
    \[
        G_i=\int_{V_i}\big(F(X-y)-\bar F_j\big)\,dy,
    \]
    where $X-y$ denotes the translate of $X$ by $-y$.
    These variables are uniformly bounded, and they are centered, by the invariance under translations of the indices and because the cells partition the torus.
    We first claim that
    \[
        \E\big[\overline{G_i}G_l\big]\longrightarrow0\qquad\text{as }d(i,l)\to\infty,
    \]
    uniformly on sufficiently large tori, at fixed $z$.
    Indeed, the conditional covariance of $G_i$ and $G_l$ given $Y$ tends to zero by Remark~\ref{rem:restoration-general}, so it suffices to decorrelate their conditional means.
    By the same remark, each conditional mean can be approximated by a bounded function of the information on a square of fixed radius $r$ about its site, at a cost of $O_{F,z}(r^{-5})$.
    To decorrelate the two approximations, we first choose the contraction factor $\theta$ in Lemma~\ref{lem:mix-ann} arbitrarily small and then $r$ large enough for the additive error of the lemma.
    At fixed $z$, the lemma does allow arbitrarily small contraction factors, because the one-step bound~\eqref{eq:rho-small-step} holds at this $z$ and the sum of the additive errors is at most $Cr^{-20}$, independently of the number of steps.
    Since the second square lies outside the enlarged first square at all sufficiently large separations, this proves the claim.

    Next, we show that spatial averages of $F$ converge.
    For a smooth, compactly supported function $f$ on the plane with integral one, we consider the average
    \[
        R^{-2}\int f\big((y-x)/R\big)\big(F(X-y)-\bar F_j\big)\,dy,
    \]
    where $x$ is uniform on the torus and the packing is lifted periodically.
    By the invariance under translations of the indices, we may instead sample $x$ uniformly in the cell $V_0$, biasing the law by the bounded density $|V_0|/\det D_j$.
    For $\ell\gg R$, replacing the integral by $R^{-2}\sum_if(D_ji/R)G_i$ costs $O_{F,f,z}(\sqrt{1+\log R}/R)$ in $L^2$.
    Indeed, by the bi-Lipschitz bound of Section~\ref{sec:restoration}, only the $O(R^2)$ cells with $|i|\le C_fR$ matter, and within each cell the error in the argument of $f$ is at most $(C+|u_i-u_0|/\log z)/R$, whose $L^2$ norm is controlled by Corollary~\ref{cor:log-moments}.
    The second moment of the sum tends to zero by the claim, first without and then with the bounded bias.
    We pass first to the limit $j\to\infty$, along the subsequence of Proposition~\ref{prop:gibbs-limit}, at each fixed $R$, and then let $R\to\infty$.
    This proves that the spatial averages of $F$ converge to $\E_\mu F$ in $L^2(\mu)$.
    Consequently, every translation-invariant event has zero covariance with every bounded local function, so $\mu$ is ergodic under translations.

    Finally, every Gibbs measure of the hard-disk gas is translation invariant by~\cite[Theorem~1]{richthammer2007translation}, which we apply with the norm $|x|/2$; the convention at exact contact is immaterial, by local absolute continuity.
    Hence, the set of all Gibbs measures coincides with the set of translation-invariant ones, whose extreme points are the ergodic measures~\cite[Chapter~14]{georgii2011gibbs}, so the ergodicity of $\mu$ implies that $\mu$ is extremal among all Gibbs measures.
    It follows that the tail $\sigma$-field of $\mu$ is trivial, since conditioning on a nontrivial tail event and on its complement would decompose $\mu$ into two different Gibbs measures~\cite[Chapter~7]{georgii2011gibbs}.
    The reverse martingale convergence theorem now gives the mixing of bounded local functions under translations, which completes the proof.
\end{proof}

\section{Pointwise characteristic functions}
\label{sec:pointwise}

Section~\ref{sec:annular-transfer} showed that displacement differences near a site decorrelate from those far away.
We now use this decorrelation to prove the basic power-law estimate of the paper: the correlation between the displacements at two sites, seen through a characteristic function at a fixed frequency, decays as a power of their distance, with an exponent proportional to the square of the frequency.
Section~\ref{sec:fixed-windows} then turns these pointwise estimates into estimates for smoothed densities of the original configuration.

For a site $i$ and a frequency $p\in\R^2$, let
\[
    h_i(p)=\E\Big[\int e^{\mathrm ip\cdot y}\,\xi_i(dy)\ \Big|\ u\Big],
\]
where $\xi_i$ is the measure of Section~\ref{sec:restoration} that records the original centers in the cell of site $i$, relative to $y_i$; thus, $h_i(p)-1$ measures the expected effect of the replacements on the cell of site $i$, as $\Delta_i$ does in Lemma~\ref{lem:restoration}.
We put
\[
    q=p/\log z,\qquad F_i(p)=e^{\mathrm iq\cdot u_i}h_i(p),\qquad C_n(p)=\E_\nu\big[\overline{F_0(p)}\,F_n(p)\big] .
\]
The phase $e^{\mathrm iq\cdot u_i}$ records the displacement of the $i$th center from its lattice site, whereas the phase of the lattice site itself is put back in Section~\ref{sec:fixed-windows}, where the disks are counted.
We suppress $p$ from the notation when convenient.
The proof also applies with $h_i=1$, in which case $C_n(p)$ is the characteristic function of $u_n-u_0$ at $q$.

Throughout this section, $p$ ranges over a fixed compact subset of $\R^2\setminus\{0\}$, and all constants are uniform for $p$ in this set.
We use three facts about the ingredients.
First, the functions $h_i$ are translates of a single function of the displacement differences, and $\|h_i-1\|_\infty=o_z(1)$.
Second, each $h_i$ has an approximation that depends only on the information on $B_s(i)$, with uniform error at most $C(\log z)^As^{-10}$, for $s$ large compared with a fixed constant and small compared with $\ell$; these are the estimates~\eqref{eq:rest-size}--\eqref{eq:rest-local} of Section~\ref{sec:restoration}, and increasing the constants or reducing $s$ by a fixed factor does not affect them.
Third, we use Lemma~\ref{lem:mix-ann} with $\theta=1/100$ and a fixed ratio $b$; for this entire section, it suffices that its additive error be at most $C(\log z)^Ar^{-5}\|F\|_\infty$ for $r\ge(\log z)^A$ and that $4\le b\le\exp(C(\log z)^{1/32})$.
The constants $C$ and $A$ may increase from one estimate to the next.

\begin{proposition}
    \label{prop:point}
    There are $c,C>0$ such that, for all sufficiently large $z$ and all sites $n$ with $R=d(0,n)$ sufficiently large depending on $z$,
    \begin{equation}
        \label{eq:point}
        cR^{-C|q|^2}\le\operatorname{Re}C_n(p)\le|C_n(p)|\le CR^{-c|q|^2}.
    \end{equation}
    Moreover, for all sites $v$ with $d(0,v)\le R/2$,
    \begin{equation}
        \label{eq:point-regular}
        |C_{n+v}(p)-C_n(p)|\le C_z\Big(\frac{1+d(0,v)}R\Big)^\gamma,\qquad\gamma=\frac{\log2}{\log b}.
    \end{equation}
    Both estimates hold on all sufficiently large tori, for instance when $\ell\ge CbR$ with $C$ large.
\end{proposition}

The exponent $\gamma$ in~\eqref{eq:point-regular} is small, of order $(\log z)^{-1/32}$, but it is much larger than the exponent in~\eqref{eq:point}, which is of order $|q|^2\asymp(\log z)^{-2}$.
This gap allows Section~\ref{sec:fixed-windows} to replace $C_n(p)$ by its value at a nearby site at a cost that is small compared with $C_n(p)$ itself.

To derive the two estimates, we condition on the information outside increasing squares about the origin.
By Lemma~\ref{lem:mix-ann}, the information about the displacement near the origin that survives at large distances consists of two parts: a phase determined by the average displacement on an annulus around the origin, and a factor that is close in $L^2$ to its own mean.
This mean decays as the annulus grows, at a rate that the fluctuations of the annular averages determine, so the closeness of the factor to its mean must be measured relative to the decaying mean.

\subsection{Averages on annuli}
\label{sec:annular-averages}

The phases that carry the long-range information are built from the average $U_r(i)$ of the displacement field over the annulus $A_r(i)$.
By Lemma~\ref{lem:elliptic}, the fluctuations of such averages are governed by the lattice Dirichlet energy, and the following lemma collects the bounds that we use.

\begin{lemma}
    \label{lem:annular-averages}
    Let $q$ be as above.
    \begin{enumerate}[label=(\alph*)]
        \item \label{itm:annuli-increment} For $4\le s/r\le\ell/(10r)$,
        \begin{equation}
            \label{eq:ann-inc}
            c|q|^2\log(s/r)\le\E\big[(q\cdot(U_s(0)-U_r(0)))^2\big]\le C|q|^2\log(s/r),
        \end{equation}
        and the $L^4$ norm of $q\cdot(U_s(0)-U_r(0))$ is at most $C|q|\sqrt{\log(s/r)}$.
        \item \label{itm:annuli-distant} For annuli of equal radius $r$ about two sites at distance $R\ge r$, with $R\ll\ell$, the $L^2$ and $L^4$ norms of $q$ times the difference of their averages are at most $C|q|\sqrt{1+\log(R/r)}$.
        \item \label{itm:annuli-singleton} If a single site replaces the smaller annulus in~\ref{itm:annuli-increment}, the upper bounds become $C|q|\sqrt{1+\log s}$.
        \item \label{itm:annuli-shift} For $d(0,v)\le r$,
        \begin{equation}
            \label{eq:ann-shift}
            \|U_r(v)-U_r(0)\|_2\le Cd(0,v)/r .
        \end{equation}
    \end{enumerate}
\end{lemma}

\begin{proof}
    The differences in~\ref{itm:annuli-increment}--\ref{itm:annuli-singleton} have zero expectation, and by Lemma~\ref{lem:elliptic}, their second moments are comparable with the squared dual norms of the corresponding linear statistics for the lattice Dirichlet energy.
    For the upper bounds, we subtract the average on one enclosing square of side $O(s)$ or $O(R)$, respectively.
    The kernel estimate of~\cite[Section~7.3]{HD}, used as in the proof of~\cite[Lemma~7.20]{HD}, bounds each difference of averages in absolute value by $C|q|$ times
    \[
        \sum_e\frac{|\partial_eu|}{r+d(e,i)}
    \]
    for an annulus of radius $r$ about $i$, where the sum runs over the bonds of the enclosing square; this follows by averaging the kernel $(1+d(e,i'))^{-1}$ over the sites $i'\in A_r(i)$, and for a single site, we take $r=1$.
    The sum of the squared coefficients is $O(1+\log(s/r))$ or $O(1+\log(R/r))$, which gives the upper bounds, and the $L^4$ bounds follow by applying the Poincar\'e inequality of Proposition~\ref{prop:displacement-bounds} to the squares of the linear forms.
    For the lower bound in~\eqref{eq:ann-inc}, we test the dual norm on the field
    \[
        i\longmapsto\frac q{|q|}\Big(\log\frac s{\max(2r,d(0,i))}\Big)_+ .
    \]
    The difference of its two averages has length $\log(s/(2r))$, and its energy is $O(\log(s/r))$, by summation over square shells.
    Finally, for~\ref{itm:annuli-shift}, a unit coordinate shift changes the average by the average of one increment per site of the annulus.
    The dual norm of this average is at most $C/r$ by the Cauchy--Schwarz inequality, and the triangle inequality along a coordinate path proves~\eqref{eq:ann-shift}.
\end{proof}

\subsection{Conditioning and contraction}
\label{sec:conditioning}

By Lemma~\ref{lem:mix-ann}, conditioning $F_0$ on the information outside a square leaves, besides a factor close to its mean, the phase of the average displacement on a surrounding annulus.
For a site $i$ and a radius $r$, we write
\[
    \phi_r(i)=e^{\mathrm iq\cdot U_r(i)}
\]
for the \textbf{annular phase}, and we put
\[
    g_r=P_r\big(F_0\overline{\phi_r(0)}\big),\qquad a_r=\E g_r,\qquad x_r=g_r-a_r .
\]
Thus, $g_r$ is the conditional mean of $F_0$, with the annular phase at radius $r$ removed, given the information outside $B_r$, and $a_r$ and $x_r$ are its mean and its centered part.
All products to which we apply conditional expectations are invariant under adding a common displacement to $u$, so these conditional expectations are indeed functions of the information.
For $s\ge r$, we write $\phi_{r,s}=\phi_r(0)\overline{\phi_s(0)}$ for the ratio of the annular phases at the two radii.
Since $\phi_{r,s}$ is $\mathcal F_r(0)$-measurable,
\begin{equation}
    \label{eq:tower}
    g_s=P_s(\phi_{r,s}g_r),\qquad a_s=\E(\phi_{r,s}g_r).
\end{equation}
In one step of the ratio $b$, the phase changes little: we put $\kappa=|q|\sqrt{\log b}$, which is $o_z(1)$.

\begin{lemma}
    \label{lem:phase-step}
    Uniformly in $r$,
    \begin{equation}
        \label{eq:one-step-d}
        \|\phi_{r,br}-1\|_2\le C\kappa,\qquad|\E\phi_{r,br}-1|\le C\kappa^2 .
    \end{equation}
\end{lemma}

\begin{proof}
    By Lemma~\ref{lem:annular-averages}\ref{itm:annuli-increment}, the exponent $q\cdot(U_r(0)-U_{br}(0))$ has mean zero and $L^2$ norm at most $C\kappa$.
    Thus, the first bound follows from $|e^{\mathrm it}-1|\le|t|$, and the second from $|e^{\mathrm it}-1-\mathrm it|\le t^2/2$.
\end{proof}

To apply Lemma~\ref{lem:mix-ann} to $g_r$, we need to know that $g_r$ depends, up to a small error, only on the information near the annulus $A_r(0)$.

\begin{lemma}
    \label{lem:local-g}
    For $r\ge(\log z)^A$, the variable $g_r$ can be approximated uniformly, within $C(\log z)^Ar^{-8}$, by a bounded function of the information on $A_r(0)$.
    The same holds for $P_r((F_0-F_v)\overline{\phi_r(0)})$ if $d(0,v)\le r/2$.
\end{lemma}

\begin{proof}
    The proof follows that of Lemma~\ref{lem:annular-approximation}.
    First, we replace $h_0$ by its approximation inside $B_{r/2}$.
    Conditionally on $\mathcal F_r(0)$, we may use any exterior site as the origin for the displacements, instead of requiring zero total displacement, and these linear coordinates on the quotient by translations have constant Jacobian.
    In this conditional integral, we omit the terms of diameter at least $r/2$ that meet $B_r$.
    By~\cite[(7.4)]{HD}, their total absolute value is at most $Cr^{-10}$, as follows by summing first over the $O(r^2)$ sites with a twelfth moment of the diameters.
    The hard constraints are unchanged, so the numerator and the denominator give an error of at most $Cr^{-10}$ in a bounded conditional mean, and in the resulting integral, the only exterior differences needed are those on $A_r$.
    For the second assertion, we use approximations of radius $r/4$ instead.
\end{proof}

With this localization, Lemma~\ref{lem:mix-ann} yields the following contraction, which is the engine of the iteration.

\begin{lemma}
    \label{lem:perturb}
    Let $x$ be a centered random variable with bounded supremum norm that can be approximated as in Lemma~\ref{lem:local-g} by a function of the information on $A_r(0)$.
    Then,
    \begin{equation}
        \label{eq:perturb}
        \|P_{br}(\phi_{r,br}x)\|_2\le\tfrac14\|x\|_2+C(\log z)^Ar^{-5}.
    \end{equation}
\end{lemma}

\begin{proof}
    Let $\psi$ be a unit vector in $L^2(\mathcal F_{br}(0))$.
    The pairing of $\psi$ with $x$ is at most $\theta\|x\|_2+C(\log z)^Ar^{-5}$, by Lemma~\ref{lem:mix-ann} applied to the approximation of $x$.
    For the pairing of $\psi$ with $(\phi_{r,br}-1)x$, on the event $\{|x|\le K\|x\|_2\}$, the contribution is at most $CK\kappa\|x\|_2$, by~\eqref{eq:one-step-d}.
    On the complementary event, we use $|\phi_{r,br}-1|\le2$ and
    \[
        |x|\,\indicator{\{|x|>K\|x\|_2\}}\le2\big(|x|-K\|x\|_2/2\big)_+ .
    \]
    The positive part has $L^1$ norm at most $2\|x\|_2/K$ and $L^2$ norm at most $\|x\|_2$, and it has a local approximation with the same error, since taking positive parts is Lipschitz with constant one.
    Pairing it with $|\psi|$ by the same lemma bounds the remaining contribution by $4(2/K+\theta)\|x\|_2+C(\log z)^Ar^{-5}$.
    Choosing $K$ large and then $z$ large proves~\eqref{eq:perturb}.
\end{proof}

Combining the last three lemmas, we obtain a recursion for the mean and the centered part of $g_r$ from one scale to the next.

\begin{lemma}
    \label{lem:recursion}
    For $r\ge(\log z)^A$,
    \begin{align}
        |a_{br}-a_r|&\le C\kappa^2|a_r|+C\kappa\|x_r\|_2, \label{eq:cash}\\
        \|x_{br}\|_2&\le\tfrac14\|x_r\|_2+C\kappa|a_r|+C(\log z)^Ar^{-5}. \label{eq:cont}
    \end{align}
\end{lemma}

\begin{proof}
    By~\eqref{eq:tower} with $s=br$, we have $a_{br}=a_r\E\phi_{r,br}+\E[(\phi_{r,br}-1)x_r]$, so~\eqref{eq:cash} follows from~\eqref{eq:one-step-d} and the Cauchy--Schwarz inequality.
    Similarly, $x_{br}=a_r(P_{br}\phi_{r,br}-\E\phi_{r,br})+P_{br}(\phi_{r,br}x_r)-\E[\phi_{r,br}x_r]$.
    Since centering decreases the $L^2$ norm, the first term contributes at most $C\kappa|a_r|$ by~\eqref{eq:one-step-d}, and the remaining terms contribute at most $\frac14\|x_r\|_2+C(\log z)^Ar^{-5}$ by Lemmas~\ref{lem:local-g} and~\ref{lem:perturb}.
\end{proof}

\subsection{Decay of the means}
\label{sec:means}

The recursion of Lemma~\ref{lem:recursion} shows that the centered part $x_r$ stays small relative to the mean $a_r$, and that the mean changes by a factor close to one from each scale to the next.
We now make this precise and derive the power-law decay of $a_r$.
To this end, we take $r_0=\lceil(\log z)^{A_0}\rceil$, with $A_0$ fixed and large enough that $C(\log z)^Ar_0^{-5}\le(\log z)^{-4}$ in the previous estimates, and we consider the \textbf{selected radii} $r_h=r_0b^h$, $h\ge0$, as long as the required squares fit on the torus.

\begin{lemma}
    \label{lem:means}
    Let $h_*=\lceil3\log\log z\rceil$.
    For all selected radii $r=r_h$ with $h\ge h_*$,
    \begin{equation}
        \label{eq:rel-x}
        \|x_r\|_2\le C_1\kappa|a_r|,\qquad\Big|\frac{a_{br}}{a_r}-1\Big|\le C_2\kappa^2 ,
    \end{equation}
    and for all $h\ge l\ge h_*$,
    \begin{equation}
        \label{eq:ar-scaling}
        c(r_h/r_l)^{-C|q|^2}\le|a_{r_h}/a_{r_l}|\le C(r_h/r_l)^{-c|q|^2}.
    \end{equation}
    In particular, $cr^{-C|q|^2}\le|a_r|\le Cr^{-c|q|^2}$ for these radii.
\end{lemma}

\begin{proof}
    The approximation of $h_0$ by one and Lemma~\ref{lem:annular-averages}\ref{itm:annuli-singleton} give
    \[
        |a_{r_0}-1|\le o_z(1)+C|q|\sqrt{1+\log r_0}=o_z(1).
    \]
    In particular, $|a_{r_0}|\ge1/2$ and $\|x_{r_0}\|_2\le4|a_{r_0}|$.
    We claim that, at every subsequent step,
    \[
        |a_{br}|\ge\tfrac34|a_r|,\qquad\frac{\|x_{br}\|_2}{|a_{br}|}\le\frac13\,\frac{\|x_r\|_2}{|a_r|}+C\kappa .
    \]
    Indeed, if the previous ratio is at most four, then the first bound follows from~\eqref{eq:cash}.
    In~\eqref{eq:cont}, we may then use $|a_{r_h}|\ge(3/4)^h/2$ and $C(\log z)^Ar_h^{-5}\le(\log z)^{-4}b^{-5h}$ to absorb the additive error, which proves the second bound and closes the induction.
    Since $3^{-h_*}=o(\kappa)$, the initial bound $\|x_{r_0}\|_2\le4|a_{r_0}|$ and the geometric factor $1/3$ give the first bound in~\eqref{eq:rel-x} beyond $h_*$, and the second bound then follows from~\eqref{eq:cash}.
    Moreover, $|a_{r_{h_*}}|\ge c$ uniformly, since even the cruder relative error $C\kappa$ from~\eqref{eq:cash}, summed over the first $h_*$ steps, tends to zero.

    To obtain decay, we compare scales a fixed number $m$ of steps apart, without applying the one-step estimate in between.
    We put $s=b^mr$ and $\zeta=q\cdot(U_r(0)-U_s(0))$, so that $\phi_{r,s}=e^{\mathrm i\zeta}$.
    Then, by~\eqref{eq:tower} and since $x_r$ is centered, for $h\ge h_*$,
    \begin{align}
        \frac{a_s}{a_r}
        &=\E e^{\mathrm i\zeta}+\frac{\E[(e^{\mathrm i\zeta}-1)x_r]}{a_r}
        \nonumber\\
        &=1-\tfrac12\E\zeta^2+O\big(m^{3/2}\kappa^3+C_1\sqrt m\,\kappa^2\big).
        \label{eq:multiratio}
    \end{align}
    Indeed, the $L^4$ bound of Lemma~\ref{lem:annular-averages}\ref{itm:annuli-increment} controls the Taylor remainder, and the last term follows from the Cauchy--Schwarz inequality and~\eqref{eq:rel-x}.
    By~\eqref{eq:ann-inc}, $\E\zeta^2$ lies between $cm\kappa^2$ and $Cm\kappa^2$.
    We first choose $m$ large enough that the error of order $\sqrt m\,\kappa^2$ is at most one eighth of this variance, and we then take $z$ large enough for the same conclusion for the cubic error and for $Cm\kappa^2<1/2$.
    It follows that
    \[
        1-C'm\kappa^2\le|a_s/a_r|\le1-c'm\kappa^2 .
    \]
    Since $m\kappa^2=|q|^2\log(s/r)$, iterating this bound, with~\eqref{eq:rel-x} for a final incomplete group of steps, gives~\eqref{eq:ar-scaling}.
    Finally, the bounds on $|a_r|$ follow from~\eqref{eq:ar-scaling} with $l=h_*$, because $|a_{r_{h_*}}|\ge c$ and $|q|^2\log r_{h_*}=o_z(1)$.
\end{proof}

\subsection{Two distant sites}
\label{sec:two-sites}

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.9]
        \foreach \x/\lab in {0/0,8.4/n}{
            \begin{scope}[shift={(\x,0)}]
                \fill[gray!22] (-1.8,-1.8) rectangle (1.8,1.8);
                \fill[white] (-0.9,-0.9) rectangle (0.9,0.9);
                \draw (-1.8,-1.8) rectangle (1.8,1.8);
                \draw (-0.9,-0.9) rectangle (0.9,0.9);
                \draw[dashed] (-0.45,-0.45) rectangle (0.45,0.45);
                \fill (0,0) circle (0.06);
                \node[anchor=north east, font=\small] at (0,0) {$\lab$};
            \end{scope}
        }
        \draw[<->] (0.1,-2.2) -- (8.3,-2.2) node[midway, below] {$R=d(0,n)$};
        \node[anchor=south, font=\small] at (0,1.85) {$A_r(0)$};
        \node[anchor=south, font=\small] at (8.4,1.85) {$A_r(n)$};
        \draw[->] (4.2,1.2) -- (0.55,0.3);
        \draw[->] (4.2,1.2) -- (7.85,0.3);
        \node[anchor=south, align=center, font=\small] at (4.2,1.2) {approximations\\of $h_0$ and $h_n$};
    \end{tikzpicture}
    \caption{The two-site argument in the proof of Proposition~\ref{prop:point}.
    The functions $h_0$ and $h_n$ are approximated by functions of the information on the dashed squares.
    Conditioning on the information outside $B_r(0)$, and then outside $B_r(n)$, replaces each factor $F$ by its conditional variable times its annular phase, which depends on the average displacement on the shaded annulus.
    The radius $r$ is the largest selected radius with $r\le R/10$.}
    \label{fig:two-sites}
\end{figure}

Finally, we combine the preceding estimates at two sites; see Figure~\ref{fig:two-sites}.
Let $r=r_h$ be the largest selected radius with $r\le R/10$, where $R$ is large enough that $h\ge h_*$, and let $g_r(n)$ be the translate of $g_r$ to the site $n$.
Then,
\begin{equation}
    \label{eq:pair-g}
    C_n(p)=\E\big[\overline{g_r}\,g_r(n)\,\overline{\phi_r(0)}\,\phi_r(n)\big]+O((\log z)^Ar^{-8}).
\end{equation}
Indeed, we write each factor as its annular phase times the factor with this phase removed.
The product $\overline{\phi_r(0)}\phi_r(n)$ of the two annular phases depends only on the information outside both squares $B_r(0)$ and $B_r(n)$.
We truncate $h_n$ inside $B_{r/2}(n)$ and condition first on the information outside $B_r(0)$, which replaces the factor at the origin by $\overline{g_r}$.
We then use the local approximation of $\overline{g_r}$ on $A_r(0)$ given by Lemma~\ref{lem:local-g}, and we condition on the information outside $B_r(n)$; removing the approximations gives~\eqref{eq:pair-g}.

Since $R/r\le10b$, Lemma~\ref{lem:annular-averages}\ref{itm:annuli-distant} shows that the product of the phases in~\eqref{eq:pair-g} differs from one by $O(\kappa)$ in $L^2$ and by $O(\kappa^2)$ in expectation.
We expand $g_r=a_r+x_r$ and use~\eqref{eq:rel-x}.
A term with just one factor $x_r$ has zero expectation when the product of the phases is replaced by one, so it costs $O(\kappa^2|a_r|^2)$, and the term with two centered factors has the same bound, by the Cauchy--Schwarz inequality.
Consequently,
\begin{equation}
    \label{eq:pair-a}
    C_n(p)=|a_r|^2\big(1+O(\kappa^2)\big)+O((\log z)^Ar^{-8}).
\end{equation}
Together with Lemma~\ref{lem:means}, this estimate gives~\eqref{eq:point}.

For~\eqref{eq:point-regular}, we replace $F_0$ by $F_v-F_0$, first taking $d(0,v)\le R/2$, and we denote the resulting conditional variable, its mean and its centered part at radius $t$ by $g'_t$, $a'_t$ and $x'_t$.
By translation invariance, the expectation of $F_v\overline{\phi_t(v)}$ equals that of $F_0\overline{\phi_t(0)}$, so $a'_t=\E[F_v(\overline{\phi_t(0)}-\overline{\phi_t(v)})]$, and~\eqref{eq:ann-shift} gives
\begin{equation}
    \label{eq:primed-a}
    |a'_t|\le C|q|\,d(0,v)/t,\qquad t\ge2d(0,v).
\end{equation}
Moreover,~\eqref{eq:cont} holds with primes at every such $t\ge r_0$, by the localization in Lemma~\ref{lem:local-g}.
We start at $t_0=\max(r_0,2d(0,v))$ and iterate up to the largest radius $t=t_0b^l\le R/10$; if no such radius exists, then boundedness gives the required estimate after increasing $C_z$.
By~\eqref{eq:primed-a}, the inhomogeneous terms at step $k$ are bounded by $Cb^{-k}$, and since $b\ge4$, we obtain
\[
    \|g'_t\|_2\le C2^{-l}\le C_z\big((1+d(0,v))/R\big)^\gamma .
\]
Next, we truncate $h_n$ inside $B_{t/2}(n)$, remove the common phase $\phi_t(0)$ in $\E[\overline{(F_v-F_0)}F_n]$, and condition on the information outside $B_t(0)$.
The absolute value of the result is at most $C\|g'_t\|_2+C(\log z)^At^{-10}$, which is bounded by the last display as well, after enlarging $C_z$.
By translation invariance, this bounds $|C_{n-v}(p)-C_n(p)|$, and replacing $v$ by $-v$ proves~\eqref{eq:point-regular}.
This completes the proof of Proposition~\ref{prop:point}.

\section{Correlations of smoothed densities}
\label{sec:fixed-windows}

Proposition~\ref{prop:point} concerns the numbered configuration, seen through the functions $h_i$.
We now transfer it to the original configuration, which is the subject of Theorem~\ref{thm:main}.
Since a power law with a small exponent can only be seen in correlations, we smooth the original configuration with a function whose Fourier transform is concentrated near one reciprocal vector.
The resulting smoothed density picks out the oscillation of the density along that vector, and we show that its correlations at two distant points decay like the characteristic functions of Section~\ref{sec:pointwise}.
Section~\ref{sec:pair-density} then removes the smoothing.

Recall from Section~\ref{sec:two-configurations} the reciprocal lattice $\mathcal T^*=2\pi D_\infty^{-\mathrm t}\Z^2$ of the limiting lattice, and let $k\in\mathcal T^*\setminus\{0\}$.
A \textbf{window} for $k$ is a complex Schwartz function $f$ on $\R^2$ with $\widehat f(k)\ne0$ whose Fourier transform is supported in a closed ball disjoint from $\mathcal T^*\setminus\{k\}$.
For a packing $X$ and a window $f$, we put
\[
    X_f(x)=\sum_{y\in X}f(x-y),\qquad J_f(x)=\E_\mu\big[\overline{X_f(0)}\,X_f(x)\big],
\]
where $\mu$ is the Gibbs measure of Proposition~\ref{prop:gibbs-limit}; the argument applies to every limit point of the construction.
Since the support of $\widehat f$ avoids the origin, $\widehat f(0)=0$, and the translation invariance of $\mu$ gives $\E_\mu X_f(x)=\rho\widehat f(0)=0$.
Thus, $J_f(x)$ is the covariance of the smoothed density at two points at separation $x$.
The window is fixed as $|x|\to\infty$.

\begin{theorem}
    \label{thm:physical-point}
    There are $c,C>0$ such that, for all sufficiently large $z$, all $k\in\mathcal K$ and all windows $f$ for $k$,
    \[
        c|\widehat f(k)|^2|x|^{-C|k|^2/(\log z)^2}
        \le\operatorname{Re}\big(e^{-\mathrm ik\cdot x}J_f(x)\big)
        \le|J_f(x)|
        \le C|\widehat f(k)|^2|x|^{-c|k|^2/(\log z)^2}
    \]
    for all $x$ with $|x|$ sufficiently large depending on $z$ and $f$.
    The same holds for every fixed reciprocal vector $k=2\pi D_\infty^{-\mathrm t}m$ with $m\in\Z^2\setminus\{0\}$, once $z$ is sufficiently large depending on $m$.
\end{theorem}

The exponents in Theorem~\ref{thm:physical-point} are those of Proposition~\ref{prop:point} at the frequency $k$, since $q=k/\log z$.
The proof rests on an exact formula that expresses the correlation at finite volume as a sum over pairs of cells, one cell about the origin and one cell about a site $n$; we state it first.
Throughout, we work on the torus at a finite index $j$, with the packing lifted periodically and the origin chosen uniformly, and we put
\[
    W_f(v)=\int_{\R^2}\overline{f(y)}\,f(y+v)\,dy,\qquad\text{so that}\qquad\widehat W_f=|\widehat f|^2 .
\]

\begin{lemma}
    \label{lem:unfolding}
    With $\xi_n$ the cell measures of Section~\ref{sec:restoration},
    \begin{equation}
        \label{eq:physical-exact}
        \E\big[\overline{X_f(0)}\,X_f(x)\big]=\frac1{\det D_j}\sum_{n\in\Z^2}\E\iint W_f\Big(x-D_jn-\frac{u_n-u_0}{\log z}-t+s\Big)\,\xi_0(ds)\,\xi_n(dt).
    \end{equation}
    Moreover, let $R=|x|$, and let $n_*\in\Z^2$ satisfy $|D_jn_*-x|\le C$.
    For every fixed integer $m\ge1$, the term of index $n$ in~\eqref{eq:physical-exact} is bounded in absolute value by
    \begin{equation}
        \label{eq:unfold-tail}
        C_{m,f}\,\frac{(1+\log(2+R+|n-n_*|))^m}{(1+|n-n_*|)^{2m}},
    \end{equation}
    and the same bound holds if the cell measures are replaced by their conditional means given $u$, or if $n$ is replaced by $n_*$ in the random terms while $D_jn$ is kept.
\end{lemma}

\begin{proof}
    A pair of original centers $y=y_0+s$ and $y'=y_n+t$, where $s$ and $t$ are atoms of $\xi_0$ and $\xi_n$, contributes $W_f(x-(y'-y))$ after the integration over the origin, and $y'-y=D_jn+(u_n-u_0)/\log z+t-s$.
    To obtain~\eqref{eq:physical-exact}, we group the first point of each pair by the cell that contains it, sum over its periodic copies, and integrate over the origin, which unfolds the integral over the origin to the whole plane.
    For a first cell of index $i$, each second cell on the lift has the index $i+n$ for exactly one $n\in\Z^2$, and the sum over the $\ell^2$ choices of $i$ cancels the same factor in the area of the torus, by the invariance under translations of the indices.
    The series converges absolutely, by the packing condition and the rapid decay of $W_f$.

    For the tail bound, Corollary~\ref{cor:log-moments} gives $\E|u_n-u_0|^{2m}\le C_m(1+\log(2+|n|))^m$ for every fixed $m$, and $|n|\le C(R+|n-n_*|)$.
    Moreover, the masses and supports of the cell measures are bounded, by the packing condition and the bound on the cell diameters.
    Since $|x-D_jn|\ge c|n-n_*|-C$, the rapid decay of $W_f$ and Markov's inequality for $|u_n-u_0|^{2m}$ bound the term of index $n$ by~\eqref{eq:unfold-tail}.
    The same argument applies after the replacements described in the statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:physical-point}]
    We set $R=|x|$, let $n_*$ be a point of $\Z^2$ nearest to $D_\infty^{-1}x$, and take $j$ large enough at fixed $x$ that $|D_jn_*-x|\le C$ and that the squares required in Proposition~\ref{prop:point} fit on the torus for indices of size $O(R)$.
    Let $\gamma$ be the exponent of~\eqref{eq:point-regular}, and put $K=\lceil R^{\gamma/10}\rceil$.

    First, we keep only the indices with $|n-n_*|\le K$ in~\eqref{eq:physical-exact}.
    By~\eqref{eq:unfold-tail} with $m$ sufficiently large depending on $\gamma$, this truncation costs $O_{z,f}(R^{-4})$.
    For the retained indices, $d(0,n)\asymp R$, so~\eqref{eq:rest-pair} allows us to replace the two cell measures by their conditional means given $u$, at a cost of $O_{z,f}(R^{-6})$ per index.
    Since $W_f(w)=(2\pi)^{-2}\int e^{\mathrm ip\cdot w}|\widehat f(p)|^2\,dp$, the definitions of $h_i$ and $F_i$ in Section~\ref{sec:pointwise} then give the contribution of each retained index, before the factor $(\det D_j)^{-1}$, as
    \[
        \frac1{(2\pi)^2}\int e^{\mathrm ip\cdot(x-D_jn)}\,|\widehat f(p)|^2\,\overline{C_n(p)}\,dp .
    \]
    The support of $\widehat f$ is a fixed compact set that avoids the origin, so Proposition~\ref{prop:point} applies at these frequencies.
    By~\eqref{eq:point-regular}, replacing $C_n(p)$ by $C_{n_*}(p)$ in the entire truncated sum costs at most
    \[
        C_{z,f}K^2(K/R)^\gamma\le C_{z,f}R^{-\gamma/2}.
    \]

    Next, we reinstate the omitted indices, using the tail bound~\eqref{eq:unfold-tail} in the form that involves $n_*$, and we evaluate the resulting sum by the Poisson summation formula on $D_j\Z^2$~\cite[Chapter~VII, Section~2]{stein1971introduction}.
    At finite volume, $C_{n_*}(p)$ is smooth in $p$, being the Fourier transform of a finite measure of bounded support.
    For large $j$, the support condition on $\widehat f$ leaves only the reciprocal vector $k_j$ of $D_j\Z^2$ that corresponds to $k$, and we obtain
    \begin{equation}
        \label{eq:pointphysical}
        \E\big[\overline{X_f(0)}\,X_f(x)\big]=\frac{|\widehat f(k_j)|^2}{(\det D_j)^2}\,e^{\mathrm ik_j\cdot x}\,\overline{C_{n_*}(k_j)}+O_{z,f}(R^{-\gamma/2}).
    \end{equation}

    Finally, we let $j\to\infty$ at fixed $x$.
    The left-hand side of~\eqref{eq:pointphysical} converges to $J_f(x)$, by the truncation, the local convergence of Proposition~\ref{prop:gibbs-limit}, and the uniform tail bounds given by the packing condition.
    Moreover, $k_j\to k$ and $d(0,n_*)\asymp R$, so multiplying by $e^{-\mathrm ik\cdot x}$ and applying~\eqref{eq:point} with $q=k/\log z$ proves the theorem.
    Indeed, $\gamma\ge c(\log z)^{-1/32}$, so the error term in~\eqref{eq:pointphysical} decreases faster than the lower bound in~\eqref{eq:point} when $z$ is large; at fixed $z$, we can therefore absorb the error into half of the lower bound, including the factor $|\widehat f(k)|^2>0$, by taking $R$ sufficiently large.
\end{proof}

\section{Bounds on the pair density}
\label{sec:pair-density}

Theorem~\ref{thm:physical-point} controls smoothed densities with windows that are fixed as the separation grows.
To reach the pair density itself, the windows must shrink as the separation grows, and then the Poisson summation of Section~\ref{sec:fixed-windows} involves high frequencies, which Proposition~\ref{prop:point} does not cover.
This section supplies the missing estimates and derives power-law bounds on the truncated pair density, together with its signs near the points of the lattice and near the centers of the triangular holes.
These are the statements of Theorem~\ref{thm:main}\ref{itm:main-signs}, with exponents of order $(\log z)^{-2}$, which Part~\ref{part:exact} sharpens to the exact exponent $\eta$.
As in Section~\ref{sec:model}, $\rho$ is the intensity of $\mu$, and we use the continuous version of its pair density $\rho^{(2)}$ on $\{|x|>2\}$.

\begin{theorem}
    \label{thm:pair-density}
    There are absolute constants $c,C,d_0>0$ such that, for $z$ sufficiently large and $|x|$ sufficiently large depending on $z$, the following hold.
    \begin{enumerate}[label=(\alph*)]
        \item \label{itm:pair-upper} $|\rho^{(2)}(x)-\rho^2|\le C|x|^{-c/(\log z)^2}$.
        \item \label{itm:pair-lattice} If $\operatorname{dist}(x,D_\infty\Z^2)\le d_0$, then $\rho^{(2)}(x)-\rho^2\ge c|x|^{-C/(\log z)^2}$.
        \item \label{itm:pair-holes} If $\operatorname{dist}(x,D_\infty(\Z^2\pm(1/3,1/3)))\le d_0$, then $\rho^{(2)}(x)-\rho^2\le-c|x|^{-C/(\log z)^2}$.
    \end{enumerate}
    Here, $D_\infty(\Z^2\pm(1/3,1/3))$ denotes the union of the two translates of the lattice $D_\infty\Z^2$, whose points are the barycenters of the elementary triangles of $D_\infty\Z^2$.
\end{theorem}

The proof follows that of Theorem~\ref{thm:physical-point}, with windows of width $|x|^{-\sigma}$ for a small $\sigma>0$, so that the Poisson summation involves all reciprocal vectors.

\subsection{Damping at high frequencies}
\label{sec:high-frequencies}

We use the notation of Section~\ref{sec:pointwise} and, as there, we take the periods sufficiently large compared with $R=d(0,n)$.
The following estimate allows the windows to shrink as the separation grows.

\begin{lemma}
    \label{lem:high-frequencies}
    There is an absolute constant $c_0>0$ such that, with $\alpha_{\mathrm h}=c_0(\log z)^{-33/32}$,
    \begin{equation}
        \label{eq:high-all}
        \sup_{|p|\ge(\log z)^{1/2}}|C_n(p)|\le C_zR^{-\alpha_{\mathrm h}}.
    \end{equation}
\end{lemma}

At such frequencies, the vector $q=p/\log z$ has length at least $(\log z)^{-1/2}$, so the annular phases oscillate when the displacement changes by an amount of order one.
Rather than through the logarithmic fluctuations of the annular averages, we exploit this oscillation by an integration by parts in a direction that translates the whole inner region, at a cost controlled by the curvature of the walls.

\begin{proof}
    Let $r$ be an integer radius.
    We replace $g_r$ by its bounded approximation $\tilde g_r$ by a function of the information on $A_r(0)$, given by Lemma~\ref{lem:local-g}.
    The error $O_z(r^{-8})$ is uniform in $p$, because the restoration estimates hold in total variation and the omitted interactions are estimated in absolute value.
    We put
    \[
        G=\phi_{r,8r}\tilde g_r,\qquad G_*=P_{8r}G .
    \]
    For $q\ne0$, we choose a deterministic displacement field $W$ that, before the projection onto $E$, equals $q/|q|$ on $B_{2r}$, vanishes off $B_{4r}$ and has bond increments at most $C/r$; we then subtract the common mean, so that $W\in E$.
    Along $W$, the variable $G$ has derivative $\mathrm i|q|G$, because the annulus $A_r(0)$ is translated by $q/|q|$ and $A_{8r}(0)$ is not, whereas $G_*$ is constant along $W$.
    With $S=dH[W]$, integration by parts gives
    \begin{align}
        \mathrm i|q|\,\E|G_*|^2&=\E\big[(G-G_*)\,\overline{G_*}\,S\big], \label{eq:high-score}\\
        \E\big[|G_*|^2S^2\big]&=\E\big[|G_*|^2\,\nabla^2H[W,W]\big]. \label{eq:high-hess}
    \end{align}
    Indeed, $\tilde g_r$ and $G_*$ depend only on differences that do not change along $W$.
    To justify the integrations by parts, we first approximate them by smooth functions of the same differences with the same bounds and then pass to the limit; at fixed period, the wall factors vanish faster than any power of the distance to the boundary, and $S$ and $\nabla^2H[W,W]$ are integrable to every fixed power.
    In~\eqref{eq:high-score}, we have also used $\E[G\overline{G_*}]=\E|G_*|^2$ and $\E[|G_*|^2S]=0$.

    By Lemma~\ref{lem:wall-average}, the wall part of the right-hand side of~\eqref{eq:high-hess} is at most $C(\log z)^{1/32}(\E|G_*|^2+r^{-20})$.
    Indeed, $r^{-2}\sum_{e\subset B_{8r}}J_e\le CM_{2r}$, and on the exceptional event of that lemma, we use its moment bound and the boundedness of $G_*$.
    The rest of the Hessian contributes at most $C\E|G_*|^2$, since $\|W\|_E\le C$.
    Since $\E|G-G_*|^2=\|G\|_2^2-\|G_*\|_2^2$, the Cauchy--Schwarz inequality therefore gives
    \[
        |q|^2\|G_*\|_2^4\le C(\log z)^{1/32}\big(\|G\|_2^2-\|G_*\|_2^2\big)\big(\|G_*\|_2^2+r^{-20}\big).
    \]
    If $\|G_*\|_2^2\ge r^{-20}$, we divide by $\|G_*\|_2^2$; otherwise, we use the bound $r^{-20}$ itself.
    For $|q|\ge(\log z)^{-1/2}$, undoing the approximation and using~\eqref{eq:tower} then yields
    \[
        \|g_{8r}\|_2^2\le\big(1-c(\log z)^{-33/32}\big)\|g_r\|_2^2+C_zr^{-8}.
    \]
    We iterate this bound along the radii $8^lr_*$, $l\ge0$, for a fixed, sufficiently large integer $r_*$.
    With $\theta_*=1-c(\log z)^{-33/32}$, we obtain
    \[
        \|g_{8^lr_*}\|_2^2\le C\theta_*^l+C_z\sum_{h<l}\theta_*^{l-1-h}8^{-8h}\le C_z\theta_*^l .
    \]
    We stop at the largest such radius that is at most $R/10$ and apply~\eqref{eq:pair-g}, whose proof works at every radius that is at most $R/10$; this proves~\eqref{eq:high-all} with a sufficiently small $c_0$.
\end{proof}

At lower frequencies, Proposition~\ref{prop:point} applies, and we record the uniformity of its constants, together with the value of $C_n$ at the zero frequency.

\begin{lemma}
    \label{lem:low-frequencies}
    The estimate~\eqref{eq:point-regular} holds uniformly for $|p|\le(\log z)^{1/2}$, including $p=0$, and~\eqref{eq:point} holds with the same absolute constants uniformly for $1\le|p|\le(\log z)^{1/2}$.
    Moreover,
    \begin{equation}
        \label{eq:zero-p}
        C_n(0)=\big(\E h_0(0)\big)^2+O_z(R^{-\gamma}),
    \end{equation}
    where $\E h_0(0)=(\det D_j)\rho_j$, and $\rho_j$ is the intensity of the original configuration under the conditioning on the crystal event.
\end{lemma}

\begin{proof}
    All the estimates on the functions $h_i$ are uniform in $p$, and for $|p|\le(\log z)^{1/2}$, we have $\kappa=|q|\sqrt{\log b}\le C(\log z)^{-1/2+1/64}=o(1)$.
    For~\eqref{eq:point}, we still have $|q|\ge1/\log z$, so the same initial error and the same number of initial steps suffice, whereas the proof of~\eqref{eq:point-regular} uses no lower bound on $|q|$.
    At $p=0$, the annular phases equal one, so~\eqref{eq:cont} holds with $\kappa=0$, and together with~\eqref{eq:pair-g}, it gives~\eqref{eq:zero-p}.
    Finally, $\E h_0(0)$ is the expected number of original centers in the cell of the origin, which equals $(\det D_j)\rho_j$ by the invariance under translations of the indices.
\end{proof}

\subsection{Windows of shrinking size}
\label{sec:shrinking-windows}

We now prove parts~\ref{itm:pair-upper} and~\ref{itm:pair-lattice} of Theorem~\ref{thm:pair-density}.
First, the pair density has an explicit continuous version.
By the Nguyen--Zessin formula~\cite{nguyen1979integral}, applied twice, for $|x|>2$,
\[
    \rho^{(2)}(x)=z^2\,\P_\mu\big\{X\cap(B_2(0)\cup B_2(x))=\varnothing\big\},
\]
where $B_2(\cdot)$ denotes an open Euclidean disk of radius two; in a bounded region, this identity follows by isolating two ordered points in the Gibbs density, cancelling the factorial and integrating over the rest of the configuration.
Similarly, the one-point formula gives $\rho=z\,\P_\mu\{X\cap B_2(0)=\varnothing\}\le z$.
Moving $x$ by $h$ changes the event above only if a point lies in a symmetric difference of area at most $C|h|$, so this version of $\rho^{(2)}$ is Lipschitz with constant $Cz^3$.

Next, we put $R=|x|$, $\sigma=\alpha_{\mathrm h}/20$ and $w=R^{-\sigma}$, and we let $f_w(y)=w^{-2}f(y/w)$ for a real, smooth, nonnegative function $f$ of integral one supported in the Euclidean unit disk.
For large $R$, the supports of $f_w$ and $f_w(x-\cdot)$ are disjoint, so no point of $X$ is counted in both smoothed densities, and the Lipschitz bound gives
\[
    \E_\mu\big[\overline{X_{f_w}(0)}\,X_{f_w}(x)\big]=\rho^{(2)}(x)+O_z(w).
\]
We approximate the left-hand side by~\eqref{eq:physical-exact} at fixed $x$ and $w$, taking $j$ arbitrarily large.
Unlike in Section~\ref{sec:fixed-windows}, the Fourier transform of $f_w$ is not compactly supported, so we detail the errors.

First, we retain the indices with $|n-n_*|\le R^\sigma$.
Since $|W_{f_w}|\le Cw^{-2}$ and $W_{f_w}$ vanishes outside the disk of radius $2w$, Corollary~\ref{cor:log-moments} bounds the discarded sum, for every fixed integer $m\ge2$, by
\[
    C_{m,z}\,w^{-2}\sum_{l\ge R^\sigma/2}l^{1-2m}\big(1+\log(2+R+l)\big)^m ,
\]
which is $O_z(R^{-4})$ for $m>3+3/\sigma$; this bound also holds with $n$ replaced by $n_*$ in the random terms.
Next, replacing the cell measures by their conditional means in the retained sum costs at most $C_zR^{2\sigma}w^{-2}R^{-6}$.
For the Fourier inversion, we use $\int|\widehat f(wp)|^2\,dp=C_fw^{-2}$.
By~\eqref{eq:point-regular} for $|p|\le(\log z)^{1/2}$ (Lemma~\ref{lem:low-frequencies}) and by~\eqref{eq:high-all} elsewhere, replacing $C_n(p)$ by $C_{n_*}(p)$ then costs in total at most
\[
    C_zR^{2\sigma}w^{-2}\big(R^{-(1-\sigma)\gamma}+R^{-\alpha_{\mathrm h}}\big)\le C_zR^{-2\sigma}.
\]
We then restore the omitted indices and apply the Poisson summation formula as in Section~\ref{sec:fixed-windows}, which gives the sum over $k_j\in2\pi D_j^{-\mathrm t}\Z^2$ of
\[
    (\det D_j)^{-2}\,e^{\mathrm ik_j\cdot x}\,|\widehat f(wk_j)|^2\,\overline{C_{n_*}(k_j)} .
\]
The terms with $|k_j|>(\log z)^{1/2}$ contribute $O_z(w^{-2}R^{-\alpha_{\mathrm h}})$, by~\eqref{eq:high-all} and the rapid decay of $\widehat f$; indeed, the number of reciprocal vectors of length at most $t$ is at most $C(1+t)^2$, uniformly in $j$, so the sum of $(1+w|k_j|)^{-4}$ is at most $Cw^{-2}$.
The term with $k_j=0$ is $\rho_j^2+O_z(R^{-\gamma})$, by~\eqref{eq:zero-p}, and the packing condition and the local convergence imply $\rho_j\to\rho$.

Next, we pass to a further subsequence along which $C_n(k_j)$ has a limit $c_n(k)$ for each fixed index $n\in\Z^2$ and each fixed reciprocal index, with $k_j\to k\in\mathcal T^*$; boundedness and countability suffice.
We choose a large constant $K$, independent of $z$, that is separated from the lengths of the vectors of $2\pi D^{-\mathrm t}\Z^2$; since $D_\infty=D+O(1/\log z)$, this gives a uniform gap about $K$ for large $z$.
The terms with $K<|k_j|\le(\log z)^{1/2}$ cost at most $C_zR^{-cK^2/(\log z)^2}$, by~\eqref{eq:point} and Lemma~\ref{lem:low-frequencies}, and in the remaining finitely many terms, replacing $|\widehat f(wk_j)|^2$ by one costs $O_z(w)$.
We have proved
\begin{equation}
    \label{eq:raw-expansion}
    \rho^{(2)}(x)-\rho^2=\frac1{(\det D_\infty)^2}\sum_{\substack{k\in\mathcal T^*\\0<|k|<K}}e^{\mathrm ik\cdot x}\,\overline{c_{n_*}(k)}+O_z\big(R^{-\sigma}+R^{-cK^2/(\log z)^2}\big).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:pair-density}\ref{itm:pair-upper} and~\ref{itm:pair-lattice}]
    For the finitely many vectors in~\eqref{eq:raw-expansion}, the expansion~\eqref{eq:pair-a} gives $|\operatorname{Im}c_{n_*}(k)|\le\operatorname{Re}c_{n_*}(k)$ for large $z$ and $R$, and~\eqref{eq:point} bounds the positive real parts above and below by powers of $R$.
    We choose $K$ so large that $cK^2$ exceeds twice the constant in the exponent of the lower bound for the vectors of $\mathcal K$, and we then take $z$ so large that $\sigma$ also exceeds this exponent.
    Then, the error term in~\eqref{eq:raw-expansion} is negligible compared with each term of the first shell, and part~\ref{itm:pair-upper} follows for all $x$.
    Moreover, if the distance from $x$ to $D_\infty\Z^2$ is at most $1/(10K)$, then every phase in~\eqref{eq:raw-expansion} has its argument within $1/10$ of a multiple of $2\pi$, which gives part~\ref{itm:pair-lattice} with $d_0=1/(10K)$.
\end{proof}

\subsection{First shell and triangular holes}
\label{sec:first-shell}

Finally, we prove part~\ref{itm:pair-holes} of Theorem~\ref{thm:pair-density}.
At the centers of the triangular holes, the phases of the vectors of $\mathcal K$ all have real part $-1/2$, whereas those of longer reciprocal vectors have no common sign.
We therefore need to know that the first shell $\mathcal K$ dominates the expansion~\eqref{eq:raw-expansion}, and this is the content of the following lemma, in which we write $Q_1(x)=\sum_{k\in\mathcal K}\operatorname{Re}c_{n_*}(k)$.

\begin{lemma}
    \label{lem:first-shell}
    There is an absolute constant $c_1>0$ such that
    \begin{equation}
        \label{eq:raw-first}
        (\det D_\infty)^2\big(\rho^{(2)}(x)-\rho^2\big)=\sum_{k\in\mathcal K}e^{\mathrm ik\cdot x}\,\overline{c_{n_*}(k)}+O_z\big(Q_1(x)\,|x|^{-c_1/(\log z)^2}\big).
    \end{equation}
\end{lemma}

\begin{proof}
    The proof uses only the symmetry of the law $\nu$ of the displacement field.
    On the torus, $\nu$ is invariant under the simultaneous rotation by $\pi/3$ of the triangular lattice and of the values of the displacement field.
    The bond factors have this symmetry directly, and for the interaction terms, it follows from the averaging over changes of axes at the end of~\cite[Section~5.1]{HD}.

    To use this symmetry, we replace $U_t(0)$, for large integers $t$, by the average $\widetilde U_t$ of $u$ over the sites $i$ with $t\le|Di|<2t$, a region that is invariant under the rotation.
    The $L^2$ norm of the difference $U_t(0)-\widetilde U_t$ is $O(1)$.
    Indeed, each of the two averages has weights bounded by $C/t^2$ in a square of side $O(t)$, so subtracting the mean over that square and using the discrete Poincar\'e inequality gives a bounded dual norm for the Dirichlet energy, and Lemma~\ref{lem:elliptic} converts this into the claim.

    For $s=b^mr$, the covariance matrix of $\widetilde U_r-\widetilde U_s$ is a multiple $v_{r,s}I$ of the identity, by the rotation symmetry.
    By~\eqref{eq:ann-inc} and the bounded errors just proved, $v_{r,s}\asymp m\log b$ for large $m$, and
    \[
        \E\big[(q\cdot(U_r(0)-U_s(0)))^2\big]=|q|^2\big(v_{r,s}+O(\sqrt{m\log b})\big).
    \]
    Thus,~\eqref{eq:multiratio} gives, uniformly for $1\le|p|\le K$,
    \[
        \frac9{10}\,\frac{|p|^2v_{r,s}}{2(\log z)^2}\le-\log\Big|\frac{a_s(p)}{a_r(p)}\Big|\le\frac{11}{10}\,\frac{|p|^2v_{r,s}}{2(\log z)^2}.
    \]
    Here, we first fix $m$ large enough to absorb the relative errors of order $m^{-1/2}$, and we then take $z$ large enough to absorb those of order $\kappa\sqrt m$.
    We use these comparisons at the same radii for every $p$, starting after the largest initial index that~\eqref{eq:multiratio} requires in this range of frequencies.

    A reciprocal vector outside the first shell has squared length at least three times that of the vectors of $\mathcal K$.
    Hence, dividing its $|a_r|$ by that of any vector of $\mathcal K$ gains a factor $\exp(-cm\log b/(\log z)^2)$ every $m$ steps, on the finite tori as well, and a final incomplete group of steps costs a bounded factor, by~\eqref{eq:ar-scaling}.
    We then use~\eqref{eq:pair-a}, pass to the subsequence of Section~\ref{sec:shrinking-windows}, and use the choice of $K$ in~\eqref{eq:raw-expansion}, which proves~\eqref{eq:raw-first}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair-density}\ref{itm:pair-holes}]
    The vectors of $\mathcal K$ are $k=2\pi D_\infty^{-\mathrm t}m$ with $m\in\{\pm(1,0),\pm(0,1),\pm(1,1)\}$.
    At a point $x\in D_\infty(\Z^2\pm(1/3,1/3))$, we have $k\cdot x\in2\pi(\pm1/3+\Z)$ for each of them, so all six phases $e^{\mathrm ik\cdot x}$ have real part $-1/2$.
    By~\eqref{eq:pair-a}, the imaginary part of each coefficient $c_{n_*}(k)$ is at most $1/10$ of its real part in absolute value, for $z$ and then $|x|$ sufficiently large.
    Hence, the sum in~\eqref{eq:raw-first} has real part at most $-Q_1(x)/3$ at such points, and by continuity, at most $-Q_1(x)/4$ within a small absolute distance of them.
    Together with~\eqref{eq:raw-first} and the lower bound in~\eqref{eq:point}, this proves part~\ref{itm:pair-holes}, after decreasing $d_0$ if necessary.
\end{proof}

\part{Exact asymptotics}
\label{part:exact}

\section{Weighted bounds on second derivatives}
\label{sec:response}

Part~\ref{part:power-law} proved power-law bounds whose exponents are known only up to constant factors.
Part~\ref{part:exact} determines the exponent and the amplitudes exactly, and for this, the errors must be small enough to be summed over all the scales of Section~\ref{sec:pointwise}.
This section proves the analytic estimate behind these errors.
It concerns the solution of the Poisson equation of Section~\ref{sec:annular-transfer}, the \textbf{response}, for a source that is either a linear function of the displacements or the derivative of the energy in the direction of a deterministic tilt of the bonds.
The main result, Proposition~\ref{prop:weighted}, shows that the second derivative of the response, viewed as a matrix indexed by pairs of bonds, decays as a power of the distance between the two bonds, in the sense that
\[
    \E\sum_{x,y}\big(\ell_0+d(x,y)\big)^{2s}\,|Z_{xy}|^2\le C_z\,\ell_0^{2s}(1+\log\ell)^{12}\,\mathcal N^2
\]
for a small $s>0$, where $Z$ is this matrix, $\ell_0=\ell^{1/100}$ and $\mathcal N$ is the size of the source.
In Section~\ref{sec:limit}, this decay controls both the error in an identity for characteristic functions and the change of the elastic stiffness with the frequency.

The use of a differentiated Poisson equation follows the covariance representation of Helffer and Sj\"ostrand~\cite{helffer1994correlation}.
For scalar gradient models with uniformly convex potentials, Naddaf and Spencer~\cite{naddaf1997homogenization} used this representation to identify the scaling limit, Delmotte and Deuschel~\cite{delmotte2005estimating} proved annealed bounds on the mixed second derivatives of the associated Green function, which Marahrens and Otto~\cite{marahrens2015annealed} extended to all moments, and Armstrong and Wu~\cite{armstrong2022regularity} obtained quantitative homogenization.
In our problem, however, the curvatures vanish on open sets and become unbounded at the walls.
We obtain coercivity from the Poincar\'e inequality in the metric of the displacements instead, and a second differentiation lets us exploit the locality of the interactions, even though this metric involves a projection with a long-range kernel.
The key step in the proof of Proposition~\ref{prop:weighted} commutes a power of the distance between two bonds through the projection onto gradients (Lemma~\ref{lem:commute}).
The commutator gains one factor of the distance at short separations, and this gain allows us to use spatial averages of the wall curvatures, rather than their maximum, in the coercivity estimate.

\subsection{Poisson equation with a linear source}
\label{sec:minimizer}

We first set up the Poisson equation for the sources of interest and record its basic properties.
Throughout Sections~\ref{sec:response} and~\ref{sec:limit}, we hold $z$ fixed and sufficiently large, and we work first with the numbered torus law~\eqref{eq:law}.
In these two sections, $\partial$ denotes the lattice gradient along all three positive triangular steps $\beta\in\{e_1,e_2,e_2-e_1\}$ in index coordinates,
\[
    (\partial v)_{i,\beta}=v_{i+\beta}-v_i,\qquad\|v\|_E^2=\|\partial v\|^2 ,
\]
where undecorated norms of arrays are Euclidean.
This replaces the metric of Section~\ref{sec:displacement-bounds}, which uses two steps, by a uniformly equivalent one, and the estimates and the proof for the Poisson equation in Section~\ref{sec:annular-transfer} apply unchanged; in particular, we use the same exhaustion with the new metric for the differential operators.
The notation $d$ applied to functions of $u$ denotes their derivative in the displacement variables, and for an array indexed by bonds, we take the Hilbert--Schmidt norm of this derivative from $E$ into the space of such arrays.
Unless normalized explicitly, all inner products over sites and bonds use counting measure.

We view $H$ as a function of the bond increments before the application of $\partial$, with all offsets fixed.
For this, we use the $C^2$ extensions of the weak interactions to all values of their arguments that~\cite[Section~7.1]{HD} fixes; these arguments are the bond increments of~\cite[Section~11.1]{HD} and the matrix arguments that arise in the proof of~\cite[Lemma~5.1]{HD}.
We take these extensions covariant under translations of the indices, which can always be arranged by averaging over the translations of the torus, without affecting the restriction to gradients or the local bounds.
Denoting derivatives in the bond variables by primes, we then have
\[
    H''=H_0''+K,\qquad H_0''=\operatorname{diag}_x\Omega_x,\qquad\Omega_x=\sum_\alpha U''_{x,\alpha}\,n_{x,\alpha}n_{x,\alpha}^{\mathrm t},\qquad J_x=\sum_\alpha U''_{x,\alpha},
\]
where $x$ runs over the bonds, $\alpha$ over the walls of a bond, $U''_{x,\alpha}\ge0$ is the second derivative of the $\alpha$th wall of $x$ at its argument, and $n_{x,\alpha}$ is the corresponding unit normal.
On the full space of arrays over the bonds, the weak part $K$ has operator norm at most $\omega=o_z(1)$; indeed, its block row and column sums of absolute norms have this bound by~\cite[(7.4)]{HD}, including the multiplicities of the arguments.
We also use these sums with fixed polynomial weights in the diameters, and the powers used below are fixed before $z$ is taken large.

For random arrays $G$ and $Y$ indexed by the bonds, we put
\begin{align}
    a(G,Y)&=\E\big[\langle dG,dY\rangle_{\mathrm{HS}}+H''[G,Y]\big], \label{eq:a-form}\\
    \|Y\|_{\mathcal D}^2&=\E\big[\|Y\|^2+\|dY\|_{\mathrm{HS}}^2+H_0''[Y,Y]\big]. \label{eq:edge-norm}
\end{align}
The domain of the norm~\eqref{eq:edge-norm} consists of the fields that have local weak derivatives on the open support and a finite norm.
The forms are first defined for real fields, and we extend them to complex fields by sesquilinearity, conjugating the first argument.
The first lemma shows that the form $a$ is coercive on gradients.

\begin{lemma}
    \label{lem:coerc}
    For every gradient field $Y=\partial W$,
    \[
        c\|Y\|_{\mathcal D}^2\le a(Y,Y)\le C\|Y\|_{\mathcal D}^2 .
    \]
    The upper bound, in absolute value, holds for all fields.
\end{lemma}

\begin{proof}
    For smooth compactly supported $W$, the divergence identity in the proof of~\eqref{eq:cut-div} and the inequality $\operatorname{tr}((dW)^2)\le\|dW\|_{\mathrm{HS}}^2$ for real fields give $\E(\delta W)^2\le a(\partial W,\partial W)$.
    Testing against centered linear functions and using the Poincar\'e inequality, we obtain $\|\E W\|_E^2\le C\E(\delta W)^2$, and applying the Poincar\'e inequality componentwise, in an orthonormal basis of $E$, gives $\E\|W-\E W\|_E^2\le C\E\|dW\|_{\mathrm{HS}}^2$.
    Since $\|dW\|_{\mathrm{HS}}=\|d(\partial W)\|_{\mathrm{HS}}$, the negative contribution of $K$, which is bounded by $\omega\E\|W\|_E^2$, can therefore be absorbed.
    To extend the bound to general $W$, we truncate $W$ by radial projection in $E$, then cut off near the walls and smooth in the interior.
    The projection multiplies all components by a common scalar of modulus at most one, so the derivatives converge by the Lipschitz chain rule, and for bounded fields, the error of the wall cutoff vanishes by the decay of the density at the faces.
    This proves the density of smooth fields in the norm of the lemma.
    Finally, the upper bound follows directly from the bound on $K$.
\end{proof}

Next, let $l$ be a deterministic zero-sum array on the sites, let $M$ be a deterministic array on the bonds, and put $\mathcal N=\|l\|_{E^*}+\|M\|$.
We use the Poisson equation of Section~\ref{sec:annular-transfer} with the source
\begin{equation}
    \label{eq:F-source}
    f=l\cdot u-H'[M]+\E H'[M],\qquad V=\nabla_Eg,\quad\delta V=f,\quad F=M+\partial V .
\end{equation}
The source has $L^4$ norm at most $C_z\mathcal N$.
Indeed, $\|dH'[M]\|_{E^*}\le\|H''M\|$, which has this bound in $L^4$, by the triangle inequality in $L^2$ applied to the sum of squares and by the moments of the curvatures; applying the Poincar\'e inequality to the centered source and to its square, and extending these applications by the same truncation argument, gives the claim.
Thus, the $L^4$ bound~\eqref{eq:fourth-local} applies, and together with the moments of the walls for the deterministic $M$, it gives
\begin{equation}
    \label{eq:V-bounds}
    (\E\|V\|_E^4)^{1/4}+\|F\|_{\mathcal D}\le C_z\mathcal N .
\end{equation}
In particular, $dV$ is symmetric in $E$, by the passage from the exhausting domains on compact sets.
For gradient tests $\partial W$, we have
\begin{equation}
    \label{eq:V-identity}
    a(F,\partial W)=\E[l\cdot W].
\end{equation}
Indeed, for real, compactly supported, smooth tests, the symmetry of $dV$ and the polarized divergence identity give $a(\partial V,\partial W)=\E[f\,\delta W]=\E\,df[W]$, and the terms involving $M$ cancel; general tests follow by density.
When $l$ is complex, the right-hand side of~\eqref{eq:V-identity} involves $\bar l$.

Let $\Sigma_\ell$ be the covariance matrix of $u$ on the zero-mean space of the sites, suppressing the round index $j$ from the notation.
When $M=0$, testing~\eqref{eq:F-source} against linear functions gives $\E V=\Sigma_\ell l$, and hence, for a prescribed mean $v$ in this space,
\begin{equation}
    \label{eq:constrained}
    \min_{\E W=v}a(\partial W,\partial W)=\langle v,\Sigma_\ell^{-1}v\rangle ;
\end{equation}
to see this, we take $l=\Sigma_\ell^{-1}v$ and use~\eqref{eq:V-identity} and Lemma~\ref{lem:coerc} for variations of zero mean, and Lemma~\ref{lem:elliptic} gives $\|l\|_{E^*}\le C\|v\|_E$.
When $l=0$ and $M$ is constant in the site index, $F$ minimizes $a(M+\partial W,M+\partial W)$ over all $W$, and $\E\,\partial V=0$, by the uniqueness of the minimizing gradient, the invariance under translations of the indices and the periodicity.
Thus, both problems may be formulated by adding centered random gradients to their prescribed mean arrays.

\subsection{The equation for the second derivative}
\label{sec:tensor}

We now differentiate the Poisson equation once more, and we use real fields and real data in~\eqref{eq:F-source} throughout this subsection.
In an orthonormal basis $(v_a)$ of $E$, the Hessian in the displacements has the entries $H''[\partial v_a,\partial v_b]$.
We write $Z=dV\in L^2(E\otimes E)$, identifying the dual of $E$ with $E$, and we regard $Z$ also as a field indexed by pairs of bonds, through $\partial\otimes\partial$.
The first index of $Z$ is the index of the response, and the second is the variable of differentiation; the indices $x,y,z$ include the bond directions, and vector and matrix components are contracted in Euclidean coordinates.

For a field $Q$ indexed by pairs of bonds, we use the norm
\[
    \|Q\|_{\mathcal D_2}^2=\E\Big[\|Q\|^2+\|dQ\|^2+\sum_{j=1,2}H''_{0,j}[Q,Q]\Big],
\]
in which undecorated norms are Euclidean, with derivative directions in an orthonormal basis of $E$, and $H''_{0,j}$ acts by the wall Hessian on the index $j$, summed over the other index.
We use $H''_j$ for the full Hessian in the same convention.
A field in this space has a local weak derivative on the open support and a finite norm, and we put
\[
    a_2(Z,Q)=\E\Big[\langle dZ,dQ\rangle+\sum_{j=1,2}H''_j[Z,Q]\Big].
\]

\begin{lemma}
    \label{lem:tensor}
    The field $Z$ belongs to the space of $\|\cdot\|_{\mathcal D_2}$, and for every field $Q$ with values in $E\otimes E$ in this space,
    \begin{equation}
        \label{eq:tensor-eqn}
        a_2(Z,Q)=-\mathcal R(Q),\qquad\mathcal R(Q)=\sum_{a,b}\E\,Q_{ab}\,(d_{v_b}H'')[\partial v_a,F].
    \end{equation}
    Here, $Q_{ab}$ are the coordinates of $Q$ in the basis $(v_a\otimes v_b)$, and only the Hessian is differentiated inside the parentheses, in the sense of distributions specified in the proof.
\end{lemma}

\begin{proof}
    We first work on compact subsets of the open support, in the orthonormal coordinates, and we write $\mathcal L=-\Delta_E+\nabla_EH\cdot\nabla_E$.
    Differentiating the scalar equation gives $\mathcal LV_a+H''[\partial v_a,F]=l\cdot v_a$, which is~\eqref{eq:V-identity} in the interior.
    Since the Hessian is locally bounded and $V$ is locally in $H^1$, the ordinary Laplacian of $V$ in this metric is locally square integrable, and interior elliptic regularity gives $V\in H^2_{\mathrm{loc}}$.
    Differentiating once more in the direction $v_b$, the derivative of the drift coefficient gives $H''_2$ acting on $Z$, and the derivative of $F$ gives $H''_1$.
    This proves~\eqref{eq:tensor-eqn} for smooth compactly supported tests.
    For the weak interaction, which is only $C^2$, a derivative of an entry $K$ of the Hessian is understood as
    \begin{equation}
        \label{eq:tensor-ibp}
        \E[(d_vK)h]=\E\{K(h\,d_vH-d_vh)\}
    \end{equation}
    for constant $v$, where the product $h$ includes the relevant entries of both $Q$ and $F$; this is precisely the distributional product rule on the open support with its weight $e^{-H}$.

    Next, we check that $\mathcal R$ is continuous at fixed $\ell$.
    We write $J_*=\max_xJ_x$ for the largest total wall curvature.
    At fixed $\ell$, the functional $\mathcal R$ extends continuously under the norm $(\E[\|Q\|^2+\|dQ\|^2])^{1/2}$.
    Indeed, in~\eqref{eq:tensor-ibp}, the scores have finite fourth moments, $F$ has a finite $L^4$ norm and $dF$ a finite $L^2$ norm, and the third derivatives of the walls have finite fourth moments as well: for a wall $U$, one has $|U^{(m)}|\le C_z(1+U)^{2m}$ for $1\le m\le3$, by differentiating $-\log\Phi$ in the explicit formula for the walls and using $\Phi(t)\asymp t^2\Phi'(t)$ near zero, and each wall height has an exponential tail.
    Thus, compactly supported $H^1$ tests are admissible as well.

    It remains to treat the boundary, at fixed $\ell$.
    For a bounded scalar cutoff $\psi$ with bounded derivative, we test~\eqref{eq:V-identity} with $\psi^2V$.
    Dropping the nonnegative wall form on $V$, bounding the rest of the Hessian by its operator norm, and applying Young's inequality to the derivative of $\psi^2$, we obtain
    \begin{align}
        \E[\psi^2\|Z\|^2]
        &\le C\E\big[(\psi^2+\|d\psi\|^2)\|V\|_E^2\big]
        \nonumber\\
        &\quad+C\E\big[\psi^2\big(\|l\|_{E^*}^2+(1+J_*)^2\|M\|^2\big)\big].
        \label{eq:Z-psi}
    \end{align}
    To justify this, one can first multiply the test by a smooth cutoff away from every face, and then remove that cutoff using $V\in L^4(E)$, $Z\in L^2$ and the faster than polynomial decay of the density at the boundary; in particular, the identity~\eqref{eq:V-identity} on compact sets suffices here.

    Let $m$ denote the smallest wall margin, and let $t>0$.
    With $\psi=1$ on $\{m<2t\}$, $\psi=0$ on $\{m>4t\}$ and $\|d\psi\|\le C_\ell/t$, the bound~\eqref{eq:Z-psi} gives $\E[\indicator{\{m<2t\}}\|Z\|^2]=O_{\ell,z,p}(t^p)$ for every $p$, where the constants may depend on the source.
    Indeed, the event $\{m\le4t\}$ has probability smaller than any power of $t$, and we use the fourth moment of $V$ and the moments of $J_*$.
    Such cutoffs can be built from products of one-dimensional cutoffs, and the same estimate gives $\E[J_*\|Z\|^2]<\infty$, since $J_*$ grows at most polynomially in $1/m$.
    We then use the compactly supported test $Q=\psi_t^2Z$ in the interior identity, where $\psi_t$ vanishes for $m<t$, equals one for $m>2t$, and has derivative bounded by $C_\ell/t$.
    Then, $\E[\|d\psi_t\|^2\|Z\|^2]\to0$ as $t\to0$, and the continuity of $\mathcal R$ at fixed period, together with Young's inequality, bounds $\E[\psi_t^2\|dZ\|^2]$ independently of $t$.
    Fatou's lemma now proves that $Z$ belongs to the space of $\|\cdot\|_{\mathcal D_2}$.

    Finally, compactly supported smooth tests with values in $E\otimes E$ are dense in this space.
    Indeed, we first truncate the whole tensor radially, which preserves this subspace and decreases the wall terms, and the derivatives converge in $L^2$ by the Lipschitz chain rule and dominated convergence.
    For a bounded tensor, we then apply $\psi_t$ and smooth inside the support, and the error due to $d\psi_t$ vanishes by the decay at the boundary.
    This proves~\eqref{eq:tensor-eqn} for all tests.
\end{proof}

The right-hand side of~\eqref{eq:tensor-eqn} is local, in the following sense: it involves the test $Q$ only near the diagonal, up to a power of the distance.
To quantify this, we fix $\ell_0\ge1$ and put $w(x,y)=\ell_0+d(x,y)$, where $d$ is the periodic maximum distance between the base points of the bonds.
We also use the ordinary first derivative norm $\|Y\|_1^2=\E[\|Y\|^2+\|dY\|^2]$ on fields indexed by pairs of bonds, without wall weights and without a projection after multiplication.

\begin{lemma}
    \label{lem:forcing}
    For $0\le s\le1$ and $Q$ as in Lemma~\ref{lem:tensor},
    \begin{equation}
        \label{eq:tensor-force}
        |\mathcal R(Q)|\le C_z(1+\log\ell)^6\,\ell_0^s\,\|w^{-s}Q\|_1\big(\|V\|_{L^4(E)}+\|Z\|_{L^2}+\|M\|\big).
    \end{equation}
\end{lemma}

\begin{proof}
    It suffices to consider compactly supported smooth $Q$.
    For the wall interactions, the sum over $a$ and $b$ contracts $Q$ against the third derivative of the walls on a single bond $x$, so the contribution of the walls is bounded in absolute value by
    \[
        C\E\Big[\max_{x,U}|U'''_x|\,\sum_x|F_x|\,|Q_{xx}|\Big].
    \]
    The maximum has $L^4$ norm at most $C_z(1+\log\ell)^6$, by a union bound over the $O(\ell^2)$ wall heights with exponential tails.
    The same $L^4$ bound holds for the largest absolute value of a site score $S_t=d_tH$, where $d_t$ is the derivative with respect to a unit displacement at the site $t$, with the common mean subtracted; indeed, only boundedly many wall terms and a uniformly summable family of first derivatives of the weak interaction contribute to it.
    These bounds and the Cauchy--Schwarz inequality give~\eqref{eq:tensor-force} for the walls.

    For the weak interaction, we localize the distributional derivative.
    We write $K_{xy}^A$ for the entries of the Hessian of a single term of the weak interaction whose support is a set $A$ of sites, which includes the endpoints of all its bonds, and we put $k_{xy}^A=\|K_{xy}^A\|_\infty$ and $d_A=1+\operatorname{diam}A$.
    By the summability~\cite[(7.4)]{HD}, after absorbing the polynomial number of entries on each support,
    \begin{equation}
        \label{eq:tensor-row}
        \sup_x\sum_{A,y}d_A^6\,k_{xy}^A+\sup_y\sum_{A,x}d_A^6\,k_{xy}^A\le C_z .
    \end{equation}
    Fix a site $t_*$ of $A$.
    Since $K_{xy}^A$ uses only differences within $A$, its directional derivative in the direction $v_b$ equals
    \[
        \sum_{t\in A}(v_b(t)-v_b(t_*))\cdot d_tK_{xy}^A
    \]
    in the sense of distributions, summing over the displacement components.
    We write each difference as a signed sum of bond gradients along a path from $t_*$ to $t$ of length at most $Cd_A$, so that each bond $z$ of the path satisfies $d(x,z)\le Cd_A$.
    After the summation over $a$ and $b$ in~\eqref{eq:tensor-eqn}, the coefficient of the tensor for this path bond is an entry of $Q_{xz}$, up to sign.
    Thus,~\eqref{eq:tensor-ibp} bounds the contribution of $A,x,y,t,z$ by
    \[
        Ck_{xy}^A\,\E\Big[\big(|S_t|\,|F_y|+\|dF_y\|\big)|Q_{xz}|+|F_y|\,\|dQ_{xz}\|\Big],
    \]
    where $d_t$, as a testing direction, has bounded norm in $E$, and $\|dF\|=\|Z\|$ pointwise.
    Inserting $w^{-s}$ on $Q$ or $dQ$ costs at most $C\ell_0^sd_A$, and for each $A,x,y$, the number of pairs $t,z$ counted along the paths is $O(d_A^3)$.
    Hence, the nonnegative matrix from $y$ to $(x,z)$ obtained by summing $d_Ak_{xy}^A$ over these incidences has bounded row and column sums, by~\eqref{eq:tensor-row}, and therefore a bounded operator norm.
    We apply this estimate pointwise, replacing $|S_t|$ by its maximum, and then use H\"older's inequality in probability, which gives~\eqref{eq:tensor-force}.
    These absolutely convergent estimates also justify the summation of the distributional identities.
\end{proof}

The coercivity in the proof of Proposition~\ref{prop:weighted} requires the wall curvatures to be bounded on average over large squares.
The following lemma shows that the exceptional event where this fails is negligible.

\begin{lemma}
    \label{lem:rare}
    Let $\ell_0=\ell^{1/100}$, and let $\mathcal B$ be the event that, for some lattice square $B_r(i)$ of radius $r\ge\ell_0$,
    \[
        \frac1{|B_r(i)|}\sum_{x:\,\mathrm{base}(x)\in B_r(i)}J_x^2>C_z ,
    \]
    with a sufficiently large threshold $C_z$.
    For all $p,m>0$,
    \begin{equation}
        \label{eq:tensor-rare}
        \E\big[\indicator{\mathcal B}(1+J_*)^m\|Z\|^2\big]\le C_{z,p,m}\,\ell^{-p}\big(\|V\|_{L^4(E)}^2+\|l\|_{E^*}^2+\|M\|^2\big).
    \end{equation}
\end{lemma}

\begin{proof}
    The probability of $\mathcal B$, even with half the threshold, is $O_{z,p}(\ell^{-p})$ for every $p$.
    Indeed, the proof of Lemma~\ref{lem:wall-average} by dyadic levels uses only the joint tail of the walls and the number of walls in the set, and for a set of $n$ base points, it gives a failure probability of $O_{z,p}(n^{-p})$ for every $p$.
    This joint tail is the bound $\P(U_i>v_i\text{ for all }i)\le\exp(-c\sum_iv_i)$ of~\cite[Section~7.8]{HD}, for distinct walls and $v_i>0$.
    We exclude heights larger than $n^{1/20}$ by a union bound, and for each dyadic level $h$ from a sufficiently large constant up to $n^{1/20}$, we exclude the event that $\lceil nh^{-9}\rceil$ or more heights exceed $h$; at this level, the union bound costs at most $(Ch^9e^{-ch})^{\lceil nh^{-9}\rceil}$.
    Outside these exceptional events, the sum of $(1+U)^8$ over the walls is $O(n)$, which suffices for the squared curvatures.
    Finally, the squares in the lemma have at least $c\ell^{1/50}$ sites, and there are only $O(\ell^3)$ distinct ones.

    Next, we take a smooth scalar function $\psi$ equal to the sum, over these squares, of smooth cutoffs of the displayed averages, vanishing up to half the threshold and equal to one above the threshold, multiplied by $(1+\sum_xJ_x^2)^k$ with $4k\ge m$.
    Then, $\psi^2\ge c_m(1+J_*)^m$ on $\mathcal B$.
    Moreover, $\psi$ and $d\psi$ vanish outside the enlarged exceptional event, and all fixed moments of their norms grow at most polynomially in $\ell$, by the bounds on the first three derivatives of the walls; by the Cauchy--Schwarz inequality, they therefore have moments smaller than every inverse power of $\ell$.
    Applying~\eqref{eq:Z-psi} and H\"older's inequality proves~\eqref{eq:tensor-rare}.
    This use of an unbounded cutoff is justified by first truncating it smoothly and then passing to the limit, by Fatou's lemma on the left-hand side and dominated convergence on the right-hand side; equivalently, one can first cut it off near the faces, whose contribution vanishes as in Lemma~\ref{lem:tensor}.
\end{proof}

\subsection{Commutator with a distance weight}
\label{sec:commutator}

The equation~\eqref{eq:tensor-eqn} holds for tests with values in $E\otimes E$, that is, for gradients in both indices, whereas the weight $w^s$ does not preserve gradients.
We therefore need to commute the weight with the projection onto gradients.
Let $P$ be the orthogonal projection, with respect to counting measure on the positive triangular bonds, onto the space of gradients of periodic displacements.
A bond index $x$ specifies a starting site and one of the three steps $e_1$, $e_2$ and $e_2-e_1$ in index coordinates, and $d(x,y)$ is the periodic maximum distance between the starting sites.
We write $P_x$ for the projection in the first index of a tensor indexed by bonds, and in the following lemma, norms sum over both indices, without normalization.
For $q\ge1$, we write $\|\cdot\|_q$ for the norm of $q$-summable arrays with respect to counting measure.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.55]
        \fill[blue!12] (-2.4,-2.4) rectangle (2.4,2.4);
        \fill[white] (-1.2,-1.2) rectangle (1.2,1.2);
        \foreach \r in {0.6,1.2,2.4,4.8}{
            \draw[gray!70] (-\r,-\r) rectangle (\r,\r);
        }
        \fill (0,0) circle (0.08) node[above left, font=\small] {$y$};
        \fill (1.6,0.9) circle (0.08) node[above right, font=\small] {$x$};
        \fill (2.0,-0.6) circle (0.08) node[right, font=\small] {$x'$};
        \draw[thick] (1.6,0.9) -- (2.0,-0.6);
        \fill (0.35,-0.35) circle (0.08) node[below, font=\small] {$x''$};
        \draw[thick, dashed] (1.6,0.9) -- (0.35,-0.35);
        \node[anchor=west, font=\small, align=left] at (5.6,1.6) {$x,x'$ in neighboring shells:\\the weights differ by a factor\\$1+O(|s|\,d(x,x')/t_k)$};
        \node[anchor=west, font=\small, align=left] at (5.6,-1.6) {$x,x''$ in distant shells:\\$d(x,x'')\ge\max(t_k,t_l)/2$};
        \node[font=\small] at (-1.8,-1.8) {$\mathcal A_k$};
    \end{tikzpicture}
    \caption{The shells $\mathcal A_k=\{x:t_k\le w(x,y)<2t_k\}$ in the proof of Lemma~\ref{lem:commute}, with the shell $\mathcal A_k$ shaded.
    For two bonds in the same or in neighboring shells, the weights nearly agree, and the commutator gains the factor $|s|\,d(x,x')/t_k$.
    For bonds in distant shells, the decay~\eqref{eq:p-kernel} of the projection kernel makes the contribution small.}
    \label{fig:shells}
\end{figure}

\begin{lemma}
    \label{lem:commute}
    The kernel of the projection satisfies
    \begin{equation}
        \label{eq:p-kernel}
        |P(x,x')|\le C(1+d(x,x'))^{-2}.
    \end{equation}
    Let $\ell_0\ge1$ and $w(x,y)=\ell_0+d(x,y)$, and suppose that $J_x\ge0$ satisfies, for every site $i$ and every radius $m\ge\ell_0$,
    \begin{equation}
        \label{eq:comm-good}
        \sum_{x:\,d(x,i)\le m}(1+J_x)^2\le C_zm^2 .
    \end{equation}
    Then, for $|s|\le1/2$, the commutator $[P_x,w^s]=P_xw^s-w^sP_x$ satisfies
    \begin{equation}
        \label{eq:commute}
        \big\|(1+J_x)^{1/2}[P_x,w^s]w^{-s}F\big\|\le C_z|s|\,\|F\|.
    \end{equation}
    The same holds with the roles of the two indices interchanged and with arbitrary auxiliary Hilbert space indices, and the constants are uniform in $\ell_0$ and $\ell$.
\end{lemma}

\begin{proof}
    The Fourier symbol of $P$ at $p\in(2\pi/\ell)\Z^2$, modulo $2\pi$, vanishes at $p=0$, and elsewhere it is the identity on the displacement components times the matrix with entries
    \[
        p_{\beta\beta'}(p)=\frac{(e^{\mathrm ip\cdot\beta}-1)\,\overline{(e^{\mathrm ip\cdot\beta'}-1)}}{\sum_{\beta''}|e^{\mathrm ip\cdot\beta''}-1|^2},
    \]
    where $\beta,\beta',\beta''$ run over the three steps.
    The denominator is comparable to $|p|^2$ in the centered square of frequencies, and away from zero, each derivative of order $j$ of the symbol is bounded by $C_j|p|^{-j}$.
    We use a smooth dyadic partition into annuli $|p|\asymp\lambda$ near zero, leaving one smooth periodic term at unit scale; the cutoffs have derivatives of order $j$ bounded by $C_j\lambda^{-j}$, and only $\lambda\ge c/\ell$ can contribute.
    For such a piece, the sum of the absolute values of the symbol over the frequency grid, divided by $\ell^2$, is $O(\lambda^2)$, and the corresponding bound for its third coordinate difference on the grid is $C\lambda^2(\ell\lambda)^{-3}$.
    Indeed, the support enlarged by three mesh widths contains $O((\ell\lambda)^2)$ points, and the third derivative bounds the difference by integration.
    In the coordinate of maximal separation $d=d(x,x')>0$, three summations by parts divide this last bound by $|e^{2\pi\mathrm id/\ell}-1|^3\ge c(d/\ell)^3$.
    Thus, each contribution to the kernel is bounded by $C\lambda^2(1+\lambda d)^{-3}$, including $d=0$ by the first bound, and summing over the dyadic pieces gives~\eqref{eq:p-kernel}.

    For the commutator, we fix $y$ and write $w_x=w(x,y)$, $t_k=2^k\ell_0$ and $\mathcal A_k=\{x:t_k\le w_x<2t_k\}$ for $k\ge0$; see Figure~\ref{fig:shells}.
    The absolute kernel of the commutator followed by $w^{-s}$ is bounded by
    \[
        C(1+d(x,x'))^{-2}\big|1-(w_x/w_{x'})^s\big| .
    \]
    For $x\in\mathcal A_k$ and $x'\in\mathcal A_l$ with $|k-l|\le1$, the power $s$ of the ratio of the weights differs from one by at most $C|s|d(x,x')/t_k$, and $d(x,x')\le6t_k$.
    Consequently, the block is bounded in absolute value by the convolution with
    \[
        \frac{C|s|}{t_k(1+d)}\,\indicator{\{d\le6t_k\}} ,
    \]
    whose $\|\cdot\|_{4/3}$ norm is at most $C|s|t_k^{-1/2}$, by summation over square shells.
    We apply Young's convolution inequality from $\|\cdot\|_2$ to $\|\cdot\|_4$, and then multiply by $(1+J_x)^{1/2}$, whose $\|\cdot\|_4$ norm on $\mathcal A_k$ is at most $C_zt_k^{1/2}$, by~\eqref{eq:comm-good}.
    This gives the bound $C_z|s|$ for the weighted norm of the block from $\mathcal A_l$ to $\mathcal A_k$, and the finitely many bond directions cost only a constant factor.

    When $h=|k-l|\ge2$, the distance is at least $\max(t_k,t_l)/2$, and the mean value theorem in the exponent bounds the factor of the weights by $C|s|(1+h)2^{|s|h}$.
    By~\eqref{eq:comm-good}, $\sum_{\mathcal A_k}(1+J_x)\le C_zt_k^2$, and $|\mathcal A_l|\le Ct_l^2$, so the Cauchy--Schwarz inequality bounds the weighted norm of the block by
    \[
        C_z|s|(1+h)2^{|s|h}\,\frac{t_kt_l}{\max(t_k,t_l)^2}\le C_z|s|(1+h)2^{-h/2}.
    \]
    These bounds are summable in the difference of the shell indices, so a convolution over the shell indices, followed by the summation of the squares over $y$, proves~\eqref{eq:commute}.
\end{proof}

\subsection{Weighted estimate for the second derivative}
\label{sec:weighted-estimate}

We now combine the equation for the second derivative, the bound on the forcing and the commutator estimate to prove the main result of the section.
From now on, and for the rest of Sections~\ref{sec:response} and~\ref{sec:limit}, we fix $\ell_0=\ell^{1/100}$ and $w(x,y)=\ell_0+d(x,y)$.
The solution of~\eqref{eq:F-source} then satisfies the following estimate, uniformly in the round index and in the period.

\begin{proposition}
    \label{prop:weighted}
    There is $s=s(z)\in(0,1/4)$ such that
    \begin{equation}
        \label{eq:Zweight}
        \|w^sZ\|_{\mathcal D_2}\le C_z\,\ell_0^s(1+\log\ell)^6\,\mathcal N .
    \end{equation}
\end{proposition}

\begin{proof}
    We work with real fields and apply the result to the real and imaginary parts of a complex solution separately.
    Let $\widetilde Z=w^sZ$ and $\Pi=P_xP_y$.
    The weight depends only on the bond indices, so it commutes with $d$, and in particular, all the estimates of Lemma~\ref{lem:commute} also apply to each component of a derivative in the displacements.
    Since $\widetilde Z$ need not be a gradient in either index, we compare it with its projections onto gradients.

    For a tensor $A$, we put
    \[
        N_i(A)^2=\E\big[\|A\|^2+\|dA\|^2+H''_{0,i}[A,A]\big],\qquad i=1,2,
    \]
    and we write $P_1=P_x$ and $P_2=P_y$.
    Since $P_iZ=Z$, we have, for either index,
    \begin{equation}
        \label{eq:P-cost}
        N_i(P_i\widetilde Z-\widetilde Z)\le C_zs\|\widetilde Z\|_{\mathcal D_2}+C_z\ell^{-2}\mathcal N .
    \end{equation}
    Indeed, $P_i\widetilde Z-\widetilde Z=[P_i,w^s]w^{-s}\widetilde Z$.
    The parts without the wall weights, including the derivative, follow from~\eqref{eq:commute} with the curvature set to zero.
    For the wall term in the first index, we use $\Omega_x\le J_xI$ on the complement of the event $\mathcal B$ of Lemma~\ref{lem:rare}, on which~\eqref{eq:comm-good} holds after an absolute change of the constant.
    On $\mathcal B$, we bound the wall contribution by $C\ell^{2s}\E[\indicator{\mathcal B}J_*\|Z\|^2]$ and use~\eqref{eq:tensor-rare} and~\eqref{eq:V-bounds}.
    The second index is treated in the same way.

    By Lemma~\ref{lem:coerc}, applied in the index $i$ and summed over the other index,
    \[
        \E\big[\|d(P_i\widetilde Z)\|^2+H''_i[P_i\widetilde Z,P_i\widetilde Z]\big]\ge cN_i(P_i\widetilde Z)^2,
    \]
    and the bilinear form on the left-hand side is bounded by $CN_i(\cdot)N_i(\cdot)$.
    We use~\eqref{eq:P-cost} to replace $P_i\widetilde Z$ by $\widetilde Z$, and we add half of each of the two resulting inequalities.
    The terms still missing for $a_2(\widetilde Z,\widetilde Z)$ are half of the two Hessian terms, which are bounded below together by $-\omega\E\|\widetilde Z\|^2$.
    For sufficiently large $z$ and then sufficiently small $s>0$, this gives
    \begin{equation}
        \label{eq:U-coerc}
        a_2(\widetilde Z,\widetilde Z)\ge c'\|\widetilde Z\|_{\mathcal D_2}^2-C_z\ell^{-4}\mathcal N^2 .
    \end{equation}

    Next, we test~\eqref{eq:tensor-eqn} with $Q=\Pi w^{2s}Z$, which is admissible, since $\E[J_*\|Z\|^2]<\infty$ at fixed period.
    The derivative term equals $\E\|d\widetilde Z\|^2$ exactly, because $\Pi\,dZ=dZ$ in the first two indices, and in $H''_i[Z,Q]$, the projection in the other index can be moved to $Z$ and dropped.
    We have
    \[
        w^{-s}P_iw^{2s}Z=\widetilde Z+R_i,\qquad R_i=\big(w^{-s}P_iw^s-w^sP_iw^{-s}\big)\widetilde Z .
    \]
    Subtracting $P_i$ from each of the two conjugated projections, using both signs of $s$ in Lemma~\ref{lem:commute}, and treating the exceptional event as in~\eqref{eq:P-cost}, we obtain
    \[
        N_i(R_i)\le C_zs\|\widetilde Z\|_{\mathcal D_2}+C_z\ell^{-2}\mathcal N ;
    \]
    here, the squared wall error on $\mathcal B$ is bounded by $C\ell^{4s}\E[\indicator{\mathcal B}J_*\|Z\|^2]$, which is still covered by~\eqref{eq:tensor-rare}.
    The wall part commutes with $w$, and for the weak part,
    \[
        \|w^{-s}K_iw^s-K_i\|_{\mathrm{op}}\le C_zs .
    \]
    Indeed, the ratio of the weights at two first indices $x,x'$ with a common second index, and its reciprocal, are at most $1+d(x,x')$, so this bound follows from $|t^s-1|\le s|\log t|\max(1,t^s)$ and the weighted row and column sums for $K$.
    More explicitly, the weak Hessian term for the index $i$ becomes $\E\langle\widetilde Z,(w^{-s}K_iw^s)(\widetilde Z+R_i)\rangle$, and the corresponding wall term is $\E H''_{0,i}[\widetilde Z,\widetilde Z+R_i]$.
    It follows that
    \[
        |a_2(Z,Q)-a_2(\widetilde Z,\widetilde Z)|\le C_zs\|\widetilde Z\|_{\mathcal D_2}^2+C_z\ell^{-2}\mathcal N\|\widetilde Z\|_{\mathcal D_2}.
    \]

    Finally, $w^{-s}Q=(w^{-s}P_1w^s)(w^{-s}P_2w^s)\widetilde Z$, and by the unweighted commutator estimate, both factors are bounded on the ordinary space of fields indexed by pairs of bonds, also for the derivative.
    Thus, the bound~\eqref{eq:tensor-force} on the forcing gives
    \[
        |\mathcal R(Q)|\le C_z(1+\log\ell)^6\,\ell_0^s\,\mathcal N\,\|\widetilde Z\|_{\mathcal D_2}.
    \]
    Taking $s$ small enough once more,~\eqref{eq:U-coerc} and Young's inequality prove~\eqref{eq:Zweight}.
\end{proof}

\subsection{Modulated gradient fields}
\label{sec:modulation}

Section~\ref{sec:limit} uses the weighted estimate through two consequences: a modulated gradient field is nearly a gradient, and a linear statistic of the centered gradient whose coefficients are spread out is small.
For a frequency $p$ on the torus, let $\mathcal M_p$ multiply the value at each bond with base point $x$ by $e^{\mathrm ip\cdot x}$.
We use the shortest Euclidean representative to measure the length of a frequency, and the norm~\eqref{eq:edge-norm} also outside the image of $\partial$.

\begin{lemma}
    \label{lem:modulate}
    Let $Y=\partial V-\E\,\partial V$, and let $Z$ be the matrix of $dV$ indexed by pairs of bonds, extended by zero on the orthogonal complement of the gradients.
    Suppose that $0<s<1$, $\ell_0\ge1$ and
    \begin{equation}
        \label{eq:weighted-input}
        (\E\|\partial V\|^4)^{1/4}\le\mathcal A,\qquad\E\sum_{x,y}(\ell_0+d(x,y))^{2s}|Z_{xy}|^2\le\ell_0^{2s}\mathcal A^2 ,
    \end{equation}
    where the bonds based at each site are grouped together and the Hilbert--Schmidt norm of each block of the matrix is used.
    Then, for every nonzero frequency $p$,
    \begin{equation}
        \label{eq:modulate}
        \|(I-P)\mathcal M_pY\|_{\mathcal D}\le C_{z,s}(1+\log\ell)^2(\ell_0|p|)^s\mathcal A .
    \end{equation}
    Moreover, for a deterministic array $\zeta$ over the bonds with $\|\zeta\|\le1$ and $\|\zeta\|_\infty\le1/R$, where $R\ge1$,
    \begin{equation}
        \label{eq:stein-rate}
        \|\langle\zeta,Y\rangle\|_{L^2(\nu)}\le C_s(\ell_0/R)^s\mathcal A .
    \end{equation}
\end{lemma}

\begin{proof}
    We use the unitary discrete Fourier transform in the first site index.
    For every array $z$, every base point $y$ and every $\delta\ge\ell^{-1}$, we have
    \[
        \sum_{|\xi|\le\delta}|\widehat z(\xi)|^2\le C_s\delta^{2s}\sum_x(\ell_0+d(x,y))^{2s}|z(x)|^2 .
    \]
    Indeed, the part of $z$ with $d(x,y)>\delta^{-1}$ satisfies this estimate by the Plancherel theorem.
    For the rest, when $\delta\le1$, each Fourier coefficient is bounded by $\ell^{-1}$ times the sum of the absolute values, and the Cauchy--Schwarz inequality bounds this sum by the square root of $\sum_{d(x,y)\le1/\delta}(\ell_0+d(x,y))^{-2s}\le C_s\delta^{-2+2s}$ times the weighted Euclidean norm; since there are at most $C\ell^2\delta^2$ frequencies in the sum, this gives the claim.
    For $\delta>1$, we use the Plancherel theorem directly.

    The multiplier $P(\xi)$ is the projection, in each displacement coordinate, onto the column $(e^{\mathrm i\beta\cdot\xi}-1)_\beta$ indexed by the three steps $\beta$, with $P(0)=0$.
    The length of this column is comparable to $|\xi|$, since two of the steps are the coordinate steps, so the Lipschitz bound on the column before normalization gives
    \[
        \|(I-P(\xi+p))P(\xi)\|_{\mathrm{op}}\le C\min(1,|p|/|\xi|),\qquad\xi\ne0 .
    \]
    Each column of $Z$ satisfies $Pz=z$.
    We apply the preceding estimate at low frequencies up to $|p|$, and on the successive shells $2^j|p|<|\xi|\le2^{j+1}|p|$ with the additional factor $C2^{-2j}$ in the squared estimate; since $s<1$, the resulting series is geometric.
    For $F=(I-P)\mathcal M_pY$, this gives
    \[
        \E\|dF\|_{\mathrm{HS}}^2=\E\|(I-P)\mathcal M_pZ\|_{\mathrm{HS}}^2\le C_s(\ell_0|p|)^{2s}\mathcal A^2 ,
    \]
    and since $F$ is centered, the Poincar\'e inequality gives the same bound, up to a constant factor, for $\E\|F\|^2$.

    For the wall term of~\eqref{eq:edge-norm}, let $J$ be the maximum over the bonds of their total wall curvature.
    By the exponential tails of the individual wall energies and the bound on the curvature by $C_z$ times the fourth power of one plus the energy, a union bound over the $O(\ell^2)$ walls and an integration of the tail give, for sufficiently large $C_z$,
    \[
        \big\|J\,\indicator{\{J>C_z(1+\log\ell)^4\}}\big\|_{L^2}\le C_z\ell^{-4}.
    \]
    Outside this exceptional event, the wall term costs at most $C_z(1+\log\ell)^4\E\|F\|^2$, and on the event, we use the Cauchy--Schwarz inequality and $(\E\|F\|^4)^{1/4}\le2\mathcal A$.
    This proves~\eqref{eq:modulate}, since $|p|\ge2\pi/\ell$.

    Finally, the Poincar\'e inequality bounds the square of the left-hand side of~\eqref{eq:stein-rate} by $C\E\|\zeta^*Z\|^2$.
    For each column based at $y$, we use the weighted Cauchy--Schwarz inequality and
    \[
        \sum_x|\zeta_x|^2(\ell_0+d(x,y))^{-2s}\le C_sR^{-2s},
    \]
    which follows from the bound on $\|\zeta\|_\infty$ within distance $R$ and from the bound on $\|\zeta\|$ outside.
    Summing over $y$ and applying~\eqref{eq:weighted-input} completes the proof.
\end{proof}

\section{A quantitative Gaussian limit}
\label{sec:limit}

Section~\ref{sec:response} bounded the second derivative of the response by a power of the distance between its two bonds.
We now use this bound twice, to show that macroscopic averages of the displacement field are nearly Gaussian, with a covariance given by a single elastic tensor and with an error that is a power of the scale.
First, applied to the source of a macroscopic linear statistic, the bound controls the random term in an identity for characteristic functions in the spirit of Stein's method.
Second, applied to plane waves, it shows that their inverse variances are approximated by a single elastic tensor at all sufficiently small frequencies.
Finally, a comparison of two scales on the same torus removes the finite-volume tensor from the error bound.
The result is the input for Section~\ref{sec:exact}, where the errors must be summable over the scales.

Along the tori of Section~\ref{sec:inputs}, the laws of the increments of $u$ on fixed finite sets of bonds have weak limit points, by the boundedness of the increments at fixed $z$, and we let $\nu_\infty$ be one of them; under $\nu_\infty$, differences of the field $u$ are defined by sums along paths, and we show at the end of Section~\ref{sec:comparison} that $\nu_\infty$ is unique.
Let $f$ be a real function on the plane with values in $\R^2$ such that
\[
    \int f=0,\qquad\|f\|_1+\|f\|_2\le1,\qquad\operatorname{supp}f\subset[-A,A]^2,\qquad A\ge1 ,
\]
and for $R\ge1$, put
\[
    l_i(R,f)=\int_{(i+[0,1)^2)/R}f(x)\,dx,\qquad X_R(f)=\sum_il_i(R,f)\cdot u_i .
\]
Thus, $\sum_il_i=0$ and $\|l\|\le1/R$, and $X_R(f)$ is the pairing of $f$ with the displacement field seen at scale $R$.
As before, $\widehat f(k)=\int e^{-\mathrm ik\cdot x}f(x)\,dx$.

\begin{theorem}
    \label{thm:gff}
    There are a real symmetric $2\times2$ matrix $\Theta(k)$, quadratic in $k\in\R^2$, with $c|k|^2I\le\Theta(k)\le C|k|^2I$ for absolute constants $c,C>0$, and an exponent $\sigma_0=\sigma_0(z)>0$ with the following property.
    Put
    \[
        v_\Theta(f)=(2\pi)^{-2}\int_{\R^2}\widehat f(k)^*\,\Theta(k)^{-1}\,\widehat f(k)\,dk .
    \]
    Then, uniformly for $f$ as above, $1\le A\le R$ and $|t|\le t_0$,
    \begin{equation}
        \label{eq:quant-gff}
        \big|\Var_{\nu_\infty}X_R(f)-v_\Theta(f)\big|+\big|\E_{\nu_\infty}e^{\mathrm itX_R(f)}-e^{-t^2v_\Theta(f)/2}\big|\le C_{z,t_0}A^2R^{-\sigma_0}.
    \end{equation}
\end{theorem}

The matrix $\Theta(k)$ is the \textbf{elastic tensor} in index coordinates: the quadratic form $v^*\Theta(k)v$ is the energy per site of a uniform strain with wave vector $k$ and polarization $v$, relaxed by the fluctuations of the displacement field.
In Section~\ref{sec:pair-asymptotics}, we express it in physical coordinates, where the symmetry of the lattice makes it isotropic.

\subsection{The inverse covariance at small frequencies}
\label{sec:inverse-covariance}

We begin by comparing the inverse covariance of the displacements with the energy of uniform strains.
For $p$ in the centered square of frequencies of the torus, we write $\Sigma_\ell(p)$ for the Fourier multiplier of the covariance $\Sigma_\ell$, which exists by the invariance under translations of the indices.
By Lemma~\ref{lem:elliptic},
\begin{equation}
    \label{eq:invcov-bounds}
    c|p|^2I\le\Sigma_\ell(p)^{-1}\le C|p|^2I,\qquad p\ne0 .
\end{equation}
To compare the inverse covariance with the energy of uniform strains, we put, for an index covector $\xi\in\R^2$ and $v\in\mathbb C^2$,
\[
    M(\xi,v)_{i,\beta}=\mathrm i(\xi\cdot\beta)v ,
\]
independently of $i$; this is the array of bond increments of the linear field $i\mapsto\mathrm i(\xi\cdot i)v$.
We define a real symmetric matrix $\Theta_\ell(\xi)$, quadratic in $\xi$, by
\begin{equation}
    \label{eq:finite-symbol}
    v^*\Theta_\ell(\xi)v=\ell^{-2}\min_Wa\big(M(\xi,v)+\partial W,\,M(\xi,v)+\partial W\big),
\end{equation}
where the minimum is over random fields $W$; this is the energy per site of the uniform strain, relaxed by the best random gradient.
Here and below, the round index implicit in $\Sigma_\ell$ and in $\Theta_\ell$ is the same.
The minimum is a quadratic form in the prescribed array, because the minimizer depends linearly on that array by~\eqref{eq:V-identity}, and its real coefficients before complexification give the symmetry.
Moreover, $|\Theta_\ell(\xi)|\le C_z|\xi|^2$, by~\eqref{eq:V-bounds}.

\begin{lemma}
    \label{lem:acoustic}
    For the exponent $s$ of Proposition~\ref{prop:weighted} and every nonzero frequency $p$ of the torus,
    \begin{equation}
        \label{eq:wave}
        \big\|\Sigma_\ell(p)^{-1}-\Theta_\ell(p)\big\|_{\mathrm{op}}\le C_z|p|^2(1+\log\ell)^8(\ell_0|p|)^s .
    \end{equation}
    In particular, once $\ell$ is sufficiently large depending on $z$, $c'|\xi|^2I\le\Theta_\ell(\xi)\le C'|\xi|^2I$ for all $\xi$, with absolute constants $c',C'>0$.
\end{lemma}

\begin{proof}
    Let $\xi=p/|p|$ and $|v|=1$.
    We compare~\eqref{eq:finite-symbol} with~\eqref{eq:constrained} for the prescribed mean displacement $u^{\mathrm{pw}}_i=e^{\mathrm ip\cdot i}v/|p|$, a plane wave.
    After division by $\ell^2$, the second minimum is $v^*\Sigma_\ell(p)^{-1}v/|p|^2$.
    The mean arrays for the two problems are $M=M(\xi,v)$ and $N=\partial u^{\mathrm{pw}}$, and Taylor's formula gives
    \[
        \|N-\mathcal M_pM\|_{\mathcal D}\le C_z\ell|p| ,
    \]
    by the moments of the walls, since the array is deterministic.
    For each minimizer $F$, the quantity $\mathcal N$ of~\eqref{eq:V-bounds} is at most $C\ell$, and its centered part $Y=F-\E F$ is a gradient, so Lemma~\ref{lem:modulate} applies with $\mathcal A=C_z\ell(1+\log\ell)^6$, by~\eqref{eq:Zweight}.

    Starting from the minimizer $F=M+Y$ with constant mean, we use $N+P\mathcal M_pY$ as a competitor for the plane wave.
    Its mean is $N$, and its distance in $\|\cdot\|_{\mathcal D}$ from $\mathcal M_pF$ is at most $C_z\ell\tau_p$, where $\tau_p=(1+\log\ell)^8(\ell_0|p|)^s$.
    Conversely, given the minimizer $F=N+Y$ for the plane wave, we use $M+P\mathcal M_{-p}Y$ as a competitor in~\eqref{eq:finite-symbol}, with the same error relative to $\mathcal M_{-p}F$.
    Modulation is an isometry for $\|\cdot\|_{\mathcal D}$, and moreover,
    \[
        |a(\mathcal M_pF,\mathcal M_pF)-a(F,F)|\le C_z|p|\,\E\|F\|^2 ,
    \]
    since only the weak Hessian changes, by the factor $e^{\mathrm ip\cdot(i'-i)}$ on the block from $i$ to $i'$, and the first moment of the diameters of its terms is bounded.
    For $\tau_p\le1$, the two comparisons, the continuity of $a$ and~\eqref{eq:V-bounds} give~\eqref{eq:wave}, and for $\tau_p>1$, we use the bounds on the two forms separately.
    Finally, every unit vector can be approximated to within $O(\ell^{-1/2})$ by the direction of a frequency of the torus of size comparable to $\ell^{-1/2}$, and at these frequencies, $\tau_p=o(1)$ as $\ell\to\infty$ at fixed $z$.
    Applying~\eqref{eq:invcov-bounds} and the boundedness of the coefficients of the quadratic forms gives the last claim.
\end{proof}

\subsection{Two scales in one torus}
\label{sec:two-scales}

We now prove the Gaussian approximation on a torus whose period is a fixed power of the scale.
The key point is that the same finite-volume elastic tensor serves two scales $R$ and $R'$ that differ by a bounded factor.

\begin{lemma}
    \label{lem:finite-clt}
    Let $\ell=\lceil R^6\rceil$, and fix a round index for which all the interactions fit in this torus.
    For $R'\in[R,2R]$, $1\le A\le R$ and $f$ as above, let $l=l(R',f)$, whose support embeds in the torus for large $R$, and put $X=l\cdot u$ and $v_\ell=\Var X$.
    Then, with $\sigma_0=s/4$, where $s$ is the exponent of Proposition~\ref{prop:weighted},
    \begin{equation}
        \label{eq:finite-clt}
        \big|v_\ell-v_{\Theta_\ell}(f)\big|+\big|\E e^{\mathrm itX}-e^{-t^2v_\ell/2}\big|\le C_{z,t_0}A^2R^{-\sigma_0},\qquad|t|\le t_0 .
    \end{equation}
\end{lemma}

\begin{proof}
    Let $\zeta=\partial(\partial^*\partial)^{-1}l$ on the torus, with the inverse taken on fields of mean zero.
    Then,
    \[
        \|\zeta\|=\|l\|_{E^*}\le CA,\qquad\|\zeta\|_\infty\le C(1+\log\ell)^{1/2}/R .
    \]
    For the first bound, we subtract the average of the displacement over a square that contains the support of $l$, use the Poincar\'e inequality on that square, whose constant is $CAR$ in norm, and use $\|l\|\le R^{-1}$.
    For the second bound, the squared Euclidean norm of each row of $\partial(\partial^*\partial)^{-1}$ is at most $C\ell^{-2}\sum_{p\ne0}|p|^{-2}\le C(1+\log\ell)$, by the Plancherel theorem.

    We take this $l$ and $M=0$ in~\eqref{eq:F-source}.
    Since $\E[l\cdot V]=v_\ell$, Proposition~\ref{prop:weighted} and~\eqref{eq:stein-rate}, applied to $\zeta$ divided by $CA(1+\log\ell)^{1/2}$, yield
    \[
        \|l\cdot V-v_\ell\|_{L^2}=\big\|\langle\zeta,\partial V-\E\,\partial V\rangle\big\|_{L^2}\le C_zA^2(1+\log\ell)^7(\ell_0/R)^s\le C_zA^2R^{-\sigma_0}.
    \]
    For the characteristic function, integration by parts with $\delta V=X$ gives
    \[
        \frac d{dt}\E e^{\mathrm itX}+tv_\ell\,\E e^{\mathrm itX}=-t\,\E\big[e^{\mathrm itX}(l\cdot V-v_\ell)\big] .
    \]
    In the language of Stein's method, $l\cdot V$ is a Stein kernel for $X$, obtained from the Poisson equation as in~\cite{courtade2019existence}, and this identity is the corresponding equation for the characteristic function~\cite{stein1986approximate}.
    Bounding the fluctuations of the Stein kernel through second derivatives, as we have just done with Proposition~\ref{prop:weighted}, is the idea of the second-order Poincar\'e inequalities of Chatterjee~\cite{chatterjee2009fluctuations}, which Nolen~\cite{nolen2014normal} applied to an elliptic equation with random coefficients.
    Integrating it from zero proves the bound on the characteristic function in~\eqref{eq:finite-clt}, since the integrating factor in the solution from $u$ to $t$ is $e^{-(t^2-u^2)v_\ell/2}\le1$ for $|u|\le|t|$.

    To compare the variances, we put $L(p)=\sum_il_ie^{-\mathrm ip\cdot i}$.
    Then,
    \[
        v_\ell=\ell^{-2}\sum_{p\ne0}L(p)^*\,\Sigma_\ell(p)\,L(p),\qquad\ell^{-2}\sum_{p\ne0}\frac{|L(p)|^2}{|p|^2}\le CA^2 ,
    \]
    where the second bound is the estimate on $\|\zeta\|$.
    The frequencies with $|p|>R^{-1/2}$ contribute $O(R^{-1})$ to $v_\ell$, by~\eqref{eq:invcov-bounds} and the Plancherel theorem.
    Below this threshold, we replace $\Sigma_\ell(p)$ by $\Theta_\ell(p)^{-1}$, and by Lemma~\ref{lem:acoustic}, the error in the sum is at most
    \[
        C_zA^2(1+\log\ell)^8(\ell_0R^{-1/2})^s\le C_zA^2R^{-\sigma_0},
    \]
    since $\ell_0=\ell^{1/100}$.
    Moreover, $|L(p)-\widehat f(R'p)|\le C|p|$, by integration over the cells, and both terms have modulus at most one, so replacing $L(p)$ by $\widehat f(R'p)$ costs at most $C\ell^{-2}\sum_{0<|p|\le R^{-1/2}}|p|^{-1}\le CR^{-1/2}$.

    By homogeneity, the resulting expression is a Riemann sum for $v_{\Theta_\ell}(f)$ in the variable $k=R'p$, with mesh $h=2\pi R'/\ell$ and cutoff $K=R'R^{-1/2}$.
    The integrand $g$ satisfies $|g|\le CA^2$ and, off zero, $|\nabla g|\le CA^2/|k|$, since $\widehat f(0)=0$, $|\nabla\widehat f|\le CA$, and the ellipticity bounds control the coefficients of $\Theta_\ell$.
    The cells at zero and on the cutoff circle cost at most $CA^2(h^2+hK)$, and integrating the gradient bound over concentric shells gives $CA^2hK$ for the remaining error.
    Finally, the omitted part of the integral costs at most $C/K^2$, by the Plancherel theorem, which proves~\eqref{eq:finite-clt}.
\end{proof}

\subsection{Comparison with the infinite-volume law}
\label{sec:comparison}

It remains to compare the limiting law $\nu_\infty$ with the law on the torus of Lemma~\ref{lem:finite-clt}.
Two parameters differ between them, the round index of the interaction and the period of the torus, and we control the two changes separately.
We use the transport inequality~\cite[(7.9)]{HD} and the coupling of~\cite[Proposition~11.1(c)]{HD}.
For the round index, we use the radii $d_i$ of Section~\ref{sec:restoration}, and we let $i=i(R)$ be the largest index with $d_i\le R$, which is defined for $R$ large at fixed $z$.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.62]
        \draw[gray!70] (-5.2,-3.6) rectangle (5.2,3.6);
        \node[anchor=south east, font=\small, gray!70!black] at (5.2,3.6) {torus of period $\ell'$};
        \draw (-3.0,-3.0) rectangle (3.0,3.0);
        \node[anchor=north west, font=\small] at (-3.0,3.0) {torus of period $\ell$};
        \fill[blue!10] (-2.2,-2.2) rectangle (2.2,2.2);
        \draw[dashed] (-2.2,-2.2) rectangle (2.2,2.2);
        \draw[dotted] (-1.5,-1.5) rectangle (1.5,1.5);
        \draw[dotted] (-0.75,-0.75) rectangle (0.75,0.75);
        \draw[thick] (0.35,-0.2) circle (0.32);
        \node[anchor=west, font=\small, align=left] at (6.0,2.0) {common square of side $S=c\ell$,\\where the two domains agree};
        \draw[->] (6.0,2.0) -- (2.25,1.7);
        \node[anchor=west, font=\small, align=left] at (6.0,0.3) {concentric square of side $c'S$,\\where the laws are coupled};
        \draw[->] (6.0,0.3) -- (1.55,0.9);
        \node[anchor=west, font=\small, align=left] at (6.0,-1.5) {patch of radius $4R^2$, averaged over\\the middle half of that square};
        \draw[->] (6.0,-1.5) -- (0.68,-0.3);
    \end{tikzpicture}
    \caption{The comparison of periods in the proof of Lemma~\ref{lem:compare-patch}.
    The torus of period $\ell=\lceil R^6\rceil$ and a much larger torus agree in sites, constraints and interactions on a common square, on a concentric part of which their laws are coupled with a bounded total squared difference of the increments.
    Averaging the position of a patch of radius $4R^2$ over the middle half of that part spreads this difference over order $\ell^2$ bonds, which gives the bound $CL^2/\ell^2$ per bond.}
    \label{fig:two-tori}
\end{figure}

\begin{lemma}
    \label{lem:compare-patch}
    Let $\ell=\lceil R^6\rceil$, and let $\nu_{i,\ell}$ denote the law~\eqref{eq:law} of the displacement field with round index $i=i(R)$ on the torus of period $\ell$.
    On a patch of radius $4R^2$, there is a coupling of $\nu_\infty$ and $\nu_{i,\ell}$ such that
    \begin{equation}
        \label{eq:compare-patch}
        \sup_e\E|\partial_eu_\infty-\partial_eu_{i,\ell}|^2\le C_z(R^{-40}+\ell^{-2})\le C_zR^{-12}.
    \end{equation}
    Moreover, the limit $\nu_\infty$ is unique.
\end{lemma}

\begin{proof}
    We first change the round index, on a fixed torus.
    For $j\ge i$, we compare $\nu_{i,\ell}$ and $\nu_{j,\ell}$ on the same index torus, large enough for both; the physical tori may have different dilations.
    We write $H^{(i)}$ and $H^{(j)}$ for the two energies, omitting the fugacity constants of the disks, and $Z_{i,\ell}$ and $Z_{j,\ell}$ for the normalizing integrals of $e^{-H^{(i)}}$ and $e^{-H^{(j)}}$.
    For a sufficiently small $c>0$, we put
    \[
        \Delta_{ij}=|s_j-s_i|+e^{-cm_i},\qquad r=1-K\Delta_{ij},
    \]
    with $K$ a sufficiently large constant.
    By~\cite[(11.8)]{HD}, we have $|s_j-s_i|\le Ce^{-cm_i}$ uniformly for $j\ge i$, where $c$ is chosen below half the exponent in~\cite[(11.8)]{HD} and below the exponent of the comparison of energies in its proof.
    For large $i$, we have $0<r<1$, and $\bar s=(s_j-rs_i)/(1-r)$ lies within $1/K$ of $s_i$.
    Every argument of a wall evaluated at $ru$ with the parameter $s_j$ is then the convex combination, with weights $r$ and $1-r$, of the argument at $u$ with the parameter $s_i$ and the argument at $0$ with the parameter $\bar s$, at which all walls vanish.
    By convexity, the wall energy at $ru$ is therefore at most the old wall energy at $u$.

    To compare the complete energies, we write $H^{(k)}_\mu$ for the energy of round index $k$ at the dilation parameter $\mu$, so that $H^{(k)}=H^{(k)}_{s_k}$, and we split
    \[
        H^{(j)}(ru)-H^{(i)}(u)=\big[H^{(j)}_{s_j}(ru)-H^{(i)}_{s_j}(ru)\big]+\big[H^{(i)}_{s_j}(ru)-H^{(i)}_{s_i}(u)\big].
    \]
    In the first bracket, both energies are evaluated at the same admissible configuration with the same offsets.
    In the calculation of a bulk positional term, appending the structural factors of later rounds leaves the term unchanged~\cite[Section~5.3]{HD}, so by~\cite[(3.7) and Remark~7.2]{HD}, the additional terms cost at most $C_zNe^{-cm_i}$ in absolute value.
    In the second bracket, the round index is fixed; the contribution of the walls is nonpositive by the convexity argument, and each bond argument changes by $O_z(\Delta_{ij})$, by the boundedness of the increments, so summing the first derivatives in~\cite[(7.4)]{HD} along the intervening segment gives
    \[
        H^{(j)}(ru)\le H^{(i)}(u)+C_zN\Delta_{ij}.
    \]
    The reverse comparison, with $i$ and $j$ interchanged, holds with the same $r$, and changing variables, including the Jacobian $r^{2N-2}$, gives $|\log Z_{i,\ell}-\log Z_{j,\ell}|\le C_zN\Delta_{ij}$.
    With $\operatorname{Ent}(\cdot\mid\cdot)$ denoting relative entropy, the same change of variables gives
    \[
        \begin{aligned}
            \operatorname{Ent}\big((r\,\cdot)_*\nu_{i,\ell}\,\big|\,\nu_{j,\ell}\big)
            &=\E_{\nu_{i,\ell}}\big[H^{(j)}(ru)-H^{(i)}(u)\big]+\log\frac{Z_{j,\ell}}{Z_{i,\ell}}-(2N-2)\log r\\
            &\le C_zN\Delta_{ij}.
        \end{aligned}
    \]
    By the transport inequality~\cite[(7.9)]{HD}, which~\cite{HD} derives from a logarithmic Sobolev inequality by the theorem of Otto and Villani~\cite{otto2000generalization}, and by the discrete Korn inequality of~\cite[Section~2.1]{HD}, we can therefore couple the two fields with an expected squared distance in $E$ of at most $C_zN\Delta_{ij}$, where undoing the factor $r$ costs $O_z(N\Delta_{ij}^2)$, by the boundedness of the increments.
    Averaging the coupling over the translations of the indices makes the expected squared difference on any single bond at most $C_z\Delta_{ij}$.
    Moreover, by $d_{i+1}=Bd_i$ and $\sup_i\log(2+d_i)/m_i=o_z(1)$, increasing the threshold for $z$ if necessary gives
    \[
        \sup_{j\ge i}\Delta_{ij}\le C_zR^{-40}
    \]
    for $i=i(R)$, by~\cite[(11.8)]{HD}.

    Next, we change the period.
    The interaction of round index $i$ has range at most $C_zR$, since the nonconstant additions to the energy on the complete lattice are the bulk single-site terms, evaluated in disks of radius at most $Cd_i$~\cite[Sections~5.3 and~11.1]{HD}.
    We use the period $\ell=\lceil R^6\rceil$ for this interaction; only the law of the displacement field on this auxiliary torus enters, and no comparison of pressures for the original configuration at this period is needed.
    We compare this law with the law for the same interaction on an arbitrarily large torus of period $\ell'\ge\ell$; see Figure~\ref{fig:two-tori}.
    The two domains agree in sites, increments, constraints and interactions in and around a square of side $S=c\ell$, with the margin required by~\cite[Proposition~11.1(c) and Lemma~11.6 at zero mass]{HD}, when $c$ is sufficiently small.
    The designated sites can be placed far from the square, since the choice of the additive constant does not affect the increments, and both laws are centered, by translation invariance.
    Then, that proposition couples the two laws so that the expected sum of the squared differences of the increments on a concentric square of side $c'S$ is at most $CL^2$.
    We average the location of a patch of radius $4R^2$ over the middle half of this smaller square; by translation invariance, this gives a coupling on the patch with an expected squared difference of at most $CL^2/\ell^2$ per bond, because, for each fixed bond of the patch, the translations sample order $\ell^2$ different bonds of the square.

    Finally, on the larger torus, we can also change the round index from $i$ to any $j\ge i$ for which $\ell'$ is large enough.
    Combining the couplings through their common marginals and taking a subsequential limit of the laws on the patch, as in the definition of $\nu_\infty$, gives a coupling between $\nu_\infty$ and $\nu_{i,\ell}$ on the patch that satisfies~\eqref{eq:compare-patch}; the passage to the limit uses the compactness of the laws of finitely many bounded increments.
    Since the right-hand side of~\eqref{eq:compare-patch} does not depend on the choice of the limit point, letting $R\to\infty$ on each fixed patch also proves that $\nu_\infty$ is unique.
\end{proof}

\subsection{Proof of the Gaussian limit}
\label{sec:gff-proof}

We now combine the Gaussian approximation on the torus of period $R^6$ with the comparison of Lemma~\ref{lem:compare-patch}.

\begin{proof}[Proof of Theorem~\ref{thm:gff}]
    We apply~\eqref{eq:compare-patch} to $X_{R'}(f)$ for $R\le R'\le2R$ and $1\le A\le R$.
    We subtract the displacement at the origin and write each difference as a sum along a path of length at most $CAR$.
    Since $\sum_i|l_i|\le1$, the $L^2$ norm of the resulting error is at most $C_zAR^{-5}$, whereas the variable on the finite torus has $L^2$ norm at most $CA$, by Lemma~\ref{lem:elliptic} and the estimate on $\zeta$ in the proof of Lemma~\ref{lem:finite-clt}.
    Thus, the variances differ by at most $C_zA^2R^{-5}$, and the characteristic functions by at most $C_z|t|AR^{-5}$.

    We write $v_R(f)=\Var_{\nu_\infty}X_R(f)$.
    By~\eqref{eq:finite-clt}, both $v_R(f)$ and $v_{R'}(f)$ differ from $v_{\Theta_\ell}(f)$ by at most $C_zA^2R^{-\sigma_0}$, and consequently,
    \[
        \sup_{R\le R'\le2R}|v_R(f)-v_{R'}(f)|\le C_zA^2R^{-\sigma_0}.
    \]
    Summing these bounds over successive doublings of $R$, with a final comparison within a factor of two, proves that $v_R(f)$ converges as $R\to\infty$, with an error bounded by a constant times $A^2R^{-\sigma_0}$.

    By Lemma~\ref{lem:acoustic}, we can take a sequence of $R\to\infty$ along which the finitely many coefficients of $\Theta_{\lceil R^6\rceil}$, at the round index $i(R)$, converge, and we denote the limiting symbol by $\Theta$; it has the asserted ellipticity.
    For every $f$, the integrand of $v_{\Theta_\ell}(f)$ is bounded by $C|\widehat f(k)|^2/|k|^2$, which is integrable, by $\widehat f(0)=0$, the bound on the first moment of $f$ and the Plancherel theorem.
    Hence, by dominated convergence, the limit of the variances is $v_\Theta(f)$ for every test $f$, with the same symbol, and the rate follows from the previous paragraph.
    The estimate for the characteristic functions follows from the one on the finite torus, the coupling, and the Lipschitz bound $t^2/2$ for $v\mapsto e^{-t^2v/2}$ on $v\ge0$.
    For bounded $R$, we increase the constant, using the Poincar\'e inequality on squares and the same integrable bound in Fourier space.
    This proves~\eqref{eq:quant-gff}.
\end{proof}

\subsection{Application to annuli}
\label{sec:annuli-clt}

Section~\ref{sec:exact} uses Theorem~\ref{thm:gff} for the annular averages of Section~\ref{sec:pointwise}, taken under $\nu_\infty$, in the following form.

\begin{corollary}
    \label{cor:ann-clt}
    Let $q\in\R^2$, let $w\ge r\ge1$ be integers, and let $n\in\Z^2$.
    The characteristic functions at one of the two variables
    \[
        q\cdot(U_r(0)-U_w(0)),\qquad q\cdot(U_r(n)-U_r(0))
    \]
    differ from their continuum Gaussian values $e^{-v_\Theta(f)/2}$, where $f$ is $q$ times the difference of the uniform probability densities on the corresponding square annuli, scaled by $1/r$, by at most
    \begin{equation}
        \label{eq:ann-clt}
        C_{z,q}\,r^{-\sigma_0}\big(1+w/r+\|n\|_\infty/r\big)^2 .
    \end{equation}
\end{corollary}

\begin{proof}
    We scale lengths by $r$ and take $f$ as in the statement.
    Its $L^1$ and $L^2$ norms are bounded by $C|q|$, so we rescale it by a constant in Theorem~\ref{thm:gff}, and we take $A=C(1+w/r+\|n\|_\infty/r)$; if $A>r$, the bound is trivial.
    For each discrete annular average of radius $v$, the weights differ from the integrals over the cells by $O(v^{-2})$ on $O(v)$ sites near the boundary, and by $O(v^{-3})$ on the other $O(v^2)$ sites, the latter because of the normalization.
    The difference of the weights therefore has zero sum and Euclidean norm $O(v^{-3/2})$.
    By the Poincar\'e inequality on squares and the upper bound on covariances of Lemma~\ref{lem:elliptic}, passed to the limit, the error in the random variable has $L^2$ norm at most $C|q|Ar^{-1/2}$, which gives~\eqref{eq:ann-clt}.
\end{proof}

\section{Convergence of the positional amplitudes}
\label{sec:exact}

The estimates of Part~\ref{part:power-law} bound the correlations above and below by powers of the distance whose exponents differ by constant factors.
To obtain the leading term, we use the rate of Theorem~\ref{thm:gff} on a range of annular scales that grows with the distance.
The main difficulty is that the characteristic functions decay, so the errors must be small relative to them, and they must be summable over dyadic scales.
We first estimate the effect of replacing the innermost phase, at the site itself, by the phase of an annular average at a smaller radius, and we then choose this radius so that both this replacement and the Gaussian approximation have summable errors.

Let $k\in\mathcal T^*\setminus\{0\}$, let $k_j$ be the vector with the same reciprocal index for $D_j\Z^2$, and put $q=k/\log z$.
By Theorem~\ref{thm:gff}, the limiting Gaussian covariance in index coordinates has the symbol $\Theta(p)^{-1}$, with the integration measure $(2\pi)^{-2}\,dp$, and we define
\begin{equation}
    \label{eq:eta}
    \eta=\eta(q)=\frac1{(2\pi)^2}\int_{\mathbb S^1}q^{\mathrm t}\,\Theta(\omega)^{-1}q\,d\omega ,
\end{equation}
where $d\omega$ is the arclength on the Euclidean unit circle.
For $x\ne0$, we put $R_x=\|D_\infty^{-1}x\|_\infty$ and $\zeta_x=D_\infty^{-1}x/R_x$, the distance and the direction of $x$ in index coordinates.
Throughout, $z$ is sufficiently large for the chosen reciprocal index.
For the limiting law $\nu_\infty$ of Section~\ref{sec:limit}, let
\[
    a_r^0(k)=\E_{\nu_\infty}\exp\big(\mathrm iq\cdot(u_0-U_r(0))\big),\qquad u_0-U_r(0)=\frac1{|A_r|}\sum_{i\in A_r}(u_0-u_i) .
\]
This is the mean $a_r$ of Section~\ref{sec:pointwise} for the choice $h_i=1$, and the superscript $0$ indicates this choice.

\begin{theorem}
    \label{thm:exact}
    There are $a_*(k)>0$ and $\sigma>0$ such that, for integers $r$,
    \[
        r^{\eta/2}a_r^0(k)=a_*(k)+O_{z,q}(r^{-\sigma}).
    \]
    In particular, $R^\eta|a_{\lfloor R\rfloor}^0(k)|^2$ converges to $a_*(k)^2$ with an error of $O_{z,q}(R^{-\sigma})$.
    Moreover, after decreasing $\sigma$ if necessary, there are $\mathcal L_\infty>0$ and a strictly positive H\"older continuous function $\Psi_q$ on $\{\zeta:\|\zeta\|_\infty=1\}$ such that the correlation $J_f$ of the smoothed densities of the original configuration in Theorem~\ref{thm:physical-point} satisfies
    \begin{equation}
        \label{eq:slow-phys}
        e^{-\mathrm ik\cdot x}J_f(x)=\frac{|\widehat f(k)|^2}{(\det D_\infty)^2}\,\mathcal L_\infty R_x^{-\eta}\big(\Psi_q(\zeta_x)+O_{z,q,f}(R_x^{-\sigma})\big),
    \end{equation}
    uniformly in the direction.
    In particular, $|J_f(x)|\asymp_{z,q,f}|x|^{-\eta}$.
\end{theorem}

\subsection{Replacement of the innermost phase}
\label{sec:innermost}

We first show that the innermost factor $F_0$ can be replaced by the phase of an annular average at a much smaller radius, at a cost that decreases exponentially in the number of scales between the two radii.
We work at finite volume, with $p=k_j$ and $q_j=k_j/\log z$ in the definitions of Section~\ref{sec:pointwise}, and we continue to write $\kappa=|q_j|\sqrt{\log b}$.
All radii in the finite-volume argument are much smaller than $\ell$.
For the limits, we take a further subsequence along which the laws of the increments converge to $\nu_\infty$, and along which the bounded numbers $C_n(k_j)$ and $a_t$ converge for every fixed $n\in\Z^2$ and every integer $t$.
For $h_i=1$, the limits of $a_t$ are $a_t^0(k)$, by the continuity in finitely many increments, and the limiting Gibbs measure $\mu$ is unchanged; we use the same notation for the limiting numbers.
Every limit as $R\to\infty$ of such expectations is taken after the thermodynamic limit.

Let $r=r_h$ be a selected radius as in Section~\ref{sec:pointwise}, let $m$ be an integer with $1\le m\le h-h_*$, and put $s=r/b^m$.
For all integers $t\ge s$, we consider, in parallel with $g_t$,
\[
    g_t^{(s)}=P_t\big(\phi_s(0)\overline{\phi_t(0)}\big),\qquad a_t^{(s)}=\E g_t^{(s)},
\]
the conditional variable and its mean in which the innermost factor $F_0$ is replaced by the annular phase at radius $s$; see Figure~\ref{fig:innermost}.
At $t=s$, this variable equals one.
At $t\ge bs$, the sites of the inner phase lie in $B_{t/2}$, so the local approximation of Lemma~\ref{lem:local-g} holds for $g_t^{(s)}$ with the same error, and Lemmas~\ref{lem:phase-step}--\ref{lem:recursion} apply to this family on the selected radii as well.
In particular,~\eqref{eq:rel-x} holds from the initial radius $s$ on, since the centered part starts at zero.
Until~\eqref{eq:reset}, we use only the radii $t=sb^l$, $0\le l\le m$, and one-step ratios for $l<m$.
At these radii, both means have inverse modulus at most $Ct^{C|q_j|^2}$, by the lower bound in~\eqref{eq:ar-scaling}, or simply by the product of the lower bounds $1-C\kappa^2$ on the ratios.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.6]
        \draw[gray!70] (-4.5,-4.5) rectangle (4.5,4.5);
        \draw[gray!70] (-3.9,-3.9) rectangle (3.9,3.9);
        \draw (-2.0,-2.0) rectangle (2.0,2.0);
        \fill[blue!15] (-0.9,-0.9) rectangle (0.9,0.9);
        \fill[white] (-0.45,-0.45) rectangle (0.45,0.45);
        \draw[dashed] (-0.9,-0.9) rectangle (0.9,0.9);
        \draw[dashed] (-0.45,-0.45) rectangle (0.45,0.45);
        \fill (0,0) circle (0.07);
        \node[anchor=west, font=\small, align=left] at (5.2,0.0) {annulus $A_s(0)$: the phase $\phi_s(0)$\\replaces $F_0$};
        \draw[->] (5.2,0.0) -- (0.75,0.3);
        \node[anchor=west, font=\small] at (5.2,2.0) {square $B_r$, $r=sb^m$};
        \draw[->] (5.2,2.0) -- (2.05,1.6);
        \node[anchor=west, font=\small, align=left] at (5.2,4.0) {annuli of the outer radii\\$w,w'\in[10r,20br]$};
        \draw[->] (5.2,4.0) -- (4.2,3.6);
    \end{tikzpicture}
    \caption{The scales in the replacement of the innermost phase.
    The conditional variable $g_r$, which starts from the factor $F_0$ at the origin, is compared with the variable $g_r^{(s)}$, which starts from the annular phase at the much smaller radius $s=r/b^m$; their normalized difference decreases by a factor two at each of the $m$ steps (Lemma~\ref{lem:innermost}).
    The means at the outer radii $w$ and $w'$ are then computed from the Gaussian approximation of the annular averages between the radii $s$ and $w$.}
    \label{fig:innermost}
\end{figure}

We compare the two families through the normalized differences and the ratios of consecutive means,
\[
    \mathcal E_t=\frac{g_t}{a_t}-\frac{g_t^{(s)}}{a_t^{(s)}},\qquad\beta_t=\frac{a_{bt}}{a_t},\qquad\beta_t^{(s)}=\frac{a_{bt}^{(s)}}{a_t^{(s)}} .
\]

\begin{lemma}
    \label{lem:innermost}
    The normalized difference at the selected radius $r$ satisfies
    \begin{equation}
        \label{eq:reset}
        \|\mathcal E_r\|_2\le C2^{-m}+C_zs^{-4}.
    \end{equation}
    Consequently, the following hold, with error constants that do not depend on $m$.
    \begin{enumerate}[label=(\alph*)]
        \item \label{itm:reset-one} For all integer radii $w$ and $w'$ between $10r$ and $20br$,
        \begin{equation}
            \label{eq:reset-one}
            \frac{a_w}{a_{w'}}=\frac{\E e^{\mathrm iq_j\cdot(U_s(0)-U_w(0))}}{\E e^{\mathrm iq_j\cdot(U_s(0)-U_{w'}(0))}}+O_z(2^{-m}+s^{-4}).
        \end{equation}
        \item \label{itm:reset-two} If $R=\|n\|_\infty$ and $r$ is the largest selected radius with $r\le R/10$, then
        \begin{equation}
            \label{eq:reset-two}
            \frac{C_n(k_j)}{|a_R|^2}=\frac{\E e^{\mathrm iq_j\cdot(U_s(n)-U_s(0))}}{\big|\E e^{\mathrm iq_j\cdot(U_s(0)-U_R(0))}\big|^2}+O_z(2^{-m}+s^{-4}).
        \end{equation}
    \end{enumerate}
\end{lemma}

\begin{proof}
    Since $\mathcal E_t$ is centered,
    \[
        |\beta_t-\beta_t^{(s)}|=\big|\E[(\phi_{t,bt}-1)\mathcal E_t]\big|\le C\kappa\|\mathcal E_t\|_2 .
    \]
    We may apply Lemma~\ref{lem:perturb} to $\mathcal E_t/t$, which is uniformly bounded and has the required local approximation, since $C|q_j|^2<1$.
    By the tower property,
    \[
        \mathcal E_{bt}=\frac{P_{bt}(\phi_{t,bt}\mathcal E_t)}{\beta_t}+\frac{\beta_t^{(s)}-\beta_t}{\beta_t}\,\frac{g_{bt}^{(s)}}{a_{bt}^{(s)}} ,
    \]
    where $|\beta_t|\ge1-C\kappa^2$ and $\|g_{bt}^{(s)}/a_{bt}^{(s)}\|_2\le1+C\kappa$.
    For $z$ large, this gives $\|\mathcal E_{bt}\|_2\le\frac12\|\mathcal E_t\|_2+C_zt^{-4}$.
    Since $\|\mathcal E_s\|_2=\|x_s\|_2/|a_s|\le C\kappa$, iterating over $m$ steps and using $\sum_{l\ge0}(b^ls)^{-4}\le2s^{-4}$ proves~\eqref{eq:reset}.

    For~\ref{itm:reset-one}, the quotients $a_w/a_r$ and $a_w^{(s)}/a_r^{(s)}$ are $1+O(\kappa^2)$, by~\eqref{eq:tower},~\eqref{eq:ann-inc} and~\eqref{eq:rel-x}, with $w$ as the outer radius, and their difference is $\E[\phi_{r,w}\mathcal E_r]$; the same holds for $w'$.
    Dividing the two relations, and noting that $a_w^{(s)}=\E e^{\mathrm iq_j\cdot(U_s(0)-U_w(0))}$, gives~\eqref{eq:reset-one}.
    The error constants do not depend on $m$, because we divide by $a_{w'}/a_r$ and by $a_{w'}^{(s)}/a_r^{(s)}$, which both have modulus at least $1/2$.
    For every sufficiently large integer $w$, we may choose $r$ as the last selected radius that is at most $w/10$; then $10r\le w<10br$ and $|a_w|\ge|a_r|/2$, so these means stay nonzero in the thermodynamic limit at every such fixed $w$.

    For~\ref{itm:reset-two}, we divide~\eqref{eq:pair-g} by $|a_r|^2$ and replace each normalized conditional variable by $g_r^{(s)}/a_r^{(s)}$ at its center.
    The cost is bounded by a constant times~\eqref{eq:reset}, since the $L^2$ norms are bounded.
    We then apply~\eqref{eq:pair-g} in reverse, with the two inner phases in place of $F_0$ and $F_n$, which is possible because these phases depend only on the information on the squares of radius $r/2$ about the two sites.
    After division by the squared means, the additive errors are $O_z(r^{-6})$, by the bounds on the inverse moduli.
    Finally, we divide by $|a_R/a_r|^2$, which can be replaced by $|a_R^{(s)}/a_r^{(s)}|^2$ at the cost bounded by~\eqref{eq:reset}, and this gives~\eqref{eq:reset-two}.
\end{proof}

We now pass to the thermodynamic limit along the subsequence, with all radii and centers fixed.
By Lemma~\ref{lem:annular-averages}\ref{itm:annuli-increment} and~\ref{itm:annuli-distant}, we may replace $q_j$ by $q$ in the annular tests, and we write $c_n(k)$ for the limit of $C_n(k_j)$.

\subsection{Computation in the limiting Gaussian field}
\label{sec:gaussian-computation}

After the replacement, the quotients in~\eqref{eq:reset-one} and~\eqref{eq:reset-two} involve only characteristic functions of annular averages, which Corollary~\ref{cor:ann-clt} compares with those of the limiting Gaussian field.
We now compute the Gaussian variances.
Let $\psi_A$ be the Fourier transform of the uniform probability density on the square annulus $\{1\le\|x\|_\infty<2\}$, and let
\[
    Q(p)=\frac{q^{\mathrm t}\,\Theta(p)^{-1}q}{(2\pi)^2},\qquad\text{so that}\qquad Q(\lambda p)=\lambda^{-2}Q(p)\quad\text{for }\lambda>0 .
\]
By dilation, the continuum variance of the first test $q\cdot(U_s(0)-U_w(0))$ at the ratio $t=w/s$ is
\[
    V(t)=\int_{\R^2}|\psi_A(p/t)-\psi_A(p)|^2\,Q(p)\,dp ,
\]
and for the second test $q\cdot(U_s(n)-U_s(0))$, with $t=R/s$ and $\zeta=n/R$, it is
\[
    W(t,\zeta)=2\int_{\R^2}\big(1-\cos(p\cdot\zeta)\big)|\psi_A(p/t)|^2\,Q(p)\,dp .
\]
By~\eqref{eq:ann-clt} at the inner scale $s$, each characteristic function in the two quotients on the right-hand sides of~\eqref{eq:reset-one} and~\eqref{eq:reset-two} differs from $e^{-V(t)/2}$ or $e^{-W(t,\zeta)/2}$, as appropriate, by at most $C_{z,q}s^{-\sigma_0}(1+t)^2$, where $\sigma_0$ is the exponent of Theorem~\ref{thm:gff}.
Both variances grow like $\eta\log t$, with corrections that converge, as the following lemma shows.

\begin{lemma}
    \label{lem:variance-constants}
    There are a real constant $V_*$ and a real function $W_*$, H\"older continuous with exponent $1/5$ on $\{\|\zeta\|_\infty=1\}$, such that, as $t\to\infty$, uniformly in $\|\zeta\|_\infty=1$,
    \begin{equation}
        \label{eq:ann-variance-constants}
        \begin{aligned}
            V(t)&=\eta\log t+V_*+O_{z,q}(t^{-1/5}),\\
            \tfrac12W(t,\zeta)&=\eta\log t+W_*(\zeta)+O_{z,q}(t^{-1/5}).
        \end{aligned}
    \end{equation}
\end{lemma}

\begin{proof}
    We have $\psi_A(0)=1$ and $|\psi_A(p)|+|\nabla\psi_A(p)|\le C/(1+|p|)$, by integration over the two squares in the coordinate of largest modulus.
    On $\{|p|\le1\}$, replacing $\psi_A(p/t)$ by $1$ in each integral costs $O_{z,q}(1/t)$, since $|\psi_A(p/t)-1|\le C|p|/t$.
    On $\{|p|>1\}$, both expressions in~\eqref{eq:ann-variance-constants} contain $\int|\psi_A(p/t)|^2Q(p)\,dp$.
    In polar coordinates, its radial integral in each direction $\omega$ is
    \[
        \int_{1/t}^\infty|\psi_A(u\omega)|^2\,\frac{du}u=\log t+\int_0^\infty\big(|\psi_A(u\omega)|^2-\indicator{\{u<1\}}\big)\frac{du}u+O(1/t),
    \]
    uniformly in $\omega$, and integrating the coefficient of $\log t$ over the directions gives~\eqref{eq:eta}.
    In the cross term of $V(t)$ on $\{|p|>1\}$, replacing $\psi_A(p/t)$ by $1$ costs at most
    \[
        C_{z,q}\int_1^\infty\min(1,v/t)\,\frac{dv}{v^2}\le C_{z,q}\frac{\log(2t)}t ,
    \]
    and the term with $|\psi_A(p)|^2$ is absolutely integrable.

    For the cosine term, we put $\alpha=\omega\cdot\zeta$ and $G(v)=|\psi_A(v\omega/t)|^2$.
    The function $G$ is uniformly bounded, and its total variation is uniformly bounded, by the estimate on $\nabla\psi_A$.
    For $M\ge2$, an integration by parts gives
    \[
        \Big|\int_M^\infty G(v)\cos(\alpha v)\,\frac{dv}v\Big|\le\frac C{M|\alpha|},\qquad\alpha\ne0 ,
    \]
    whereas splitting the integral at $\max(M,1/|\alpha|)$ instead gives the bound $C(1+|\log|\alpha||)$.
    We use the first bound for $|\alpha|\ge M^{-1/2}$ and the second for $|\alpha|<M^{-1/2}$.
    Then, the angular integral of the tail with the weight $Q(\omega)$ is at most $CM^{-1/2}(1+\log M)$ in absolute value, uniformly in $\zeta$ and $t$, and this bound also holds with $G=1$.
    On $[1,M]$, replacing $G$ by one costs $O_{z,q}(M/t)$, and taking $M=t^{1/2}$ gives the claimed rate of convergence to the improper integral.
    For the limiting integral, changing $\zeta$ by a distance $h$ costs $O_{z,q}(Mh)$ up to $M$, including the part on $\{|p|\le1\}$ with the subtraction at zero, and with $M=h^{-1/2}$, the tail bound gives the H\"older continuity with exponent $1/5$ for small $h$.
\end{proof}

\subsection{Summable errors on dyadic scales}
\label{sec:dyadic}

It remains to choose the number $m$ of steps between the inner radius $s$ and the selected radius $r$.
For a large selected radius $r=r_h$, we take
\[
    m=\lfloor\tau\log_br\rfloor,\qquad0<\tau<1/2,\qquad\sigma_1=\sigma_0(1-\tau)-\tau(2+\eta)>0 ;
\]
for example, $\tau=\sigma_0/(2(\sigma_0+2+\eta))$ gives $\sigma_1=\sigma_0/2$.
Then, $h-m\ge h_*$ and $s\asymp_zr^{1-\tau}$, and every ratio $t$ that enters the quotients in~\eqref{eq:reset-one} and~\eqref{eq:reset-two} satisfies $10b^m\le t\le20b^{m+1}$, hence $t\asymp_zr^\tau$.
In particular, the absolute error of the Gaussian approximation is small even compared with the decaying characteristic functions.
Indeed,~\eqref{eq:ann-variance-constants} gives, uniformly,
\[
    e^{-V(t)/2}\asymp_{z,q}t^{-\eta/2},\qquad e^{-W(t,\zeta)/2}\asymp_{z,q}t^{-\eta},
\]
so dividing the error bound $C_{z,q}s^{-\sigma_0}(1+t)^2$ by either of these sizes gives at most $C_{z,q}r^{-\sigma_1}$.
Both Gaussian quotients are bounded above and away from zero, so replacing the characteristic functions by the Gaussian ones in the quotients costs $O_{z,q}(r^{-\sigma_1})$.

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
    We take $0<\sigma<\min\{\sigma_1,\tau\log_b2,4(1-\tau),\tau/5\}$, decreasing it further when necessary, so that $2^{-m}+s^{-4}+t^{-1/5}=O_z(r^{-\sigma})$.
    For any two large integer radii $w$ and $w'$ with $1/2\le w/w'\le2$, we choose $r$ as the largest selected radius with $r\le\min(w,w')/10$.
    Then,~\eqref{eq:reset-one} and~\eqref{eq:ann-variance-constants}, with $t=w/s$ and $t'=w'/s$, give
    \[
        \frac{a_w}{a_{w'}}=\exp\big((V(t')-V(t))/2\big)+O_{z,q}(r^{-\sigma})=(w/w')^{-\eta/2}\big(1+O_{z,q}(w^{-\sigma})\big),
    \]
    where the constant $V_*$ cancels.
    In particular, the successive ratios of $2^{j\eta/2}a_{2^j}$ are $1+O_{z,q}(2^{-j\sigma})$.
    Their product from a sufficiently large index on converges to a nonzero complex number, since the logarithms of the ratios, on the branch that vanishes at one, are absolutely summable, and the product from $j$ on differs from one by $O_{z,q}(2^{-j\sigma})$.
    Comparing an arbitrary integer $w$ with the preceding power of two gives
    \begin{equation}
        \label{eq:limit-mean}
        w^{\eta/2}a_w=\mathfrak a(k)+O_{z,q}(w^{-\sigma}),\qquad\mathfrak a(k)\ne0 .
    \end{equation}
    In particular, for real $v\to\infty$,
    \[
        \mathcal L(v)=v^\eta|a_{\lfloor v\rfloor}|^2=\mathcal L_\infty+O_{z,q}(v^{-\sigma}),\qquad\mathcal L_\infty=|\mathfrak a(k)|^2>0 .
    \]

    Next, in~\eqref{eq:reset-two}, we let $t=R/s$ and $\zeta=n/R$.
    The Gaussian quotient is then
    \[
        \exp\big(V(t)-W(t,\zeta)/2\big)=\Psi_q(\zeta)+O_{z,q}(R^{-\sigma}),\qquad\Psi_q(\zeta)=\exp\big(V_*-W_*(\zeta)\big),
    \]
    and combining the errors as above with~\eqref{eq:limit-mean} gives, uniformly in the direction,
    \begin{equation}
        \label{eq:limit-pair}
        c_n(k)=\mathcal L_\infty R^{-\eta}\big(\Psi_q(n/R)+O_{z,q}(R^{-\sigma})\big),\qquad R=\|n\|_\infty .
    \end{equation}

    The same proof applies with $h_i=1$, giving a nonzero number $\mathfrak a^0(k)$ and the same $\eta$ and $\Psi_q$.
    For this choice, the finite-volume means are real, because the lattice inversion $u_i\mapsto-u_{-i}$ preserves the law and the centered annuli are symmetric.
    They are positive at the initial radius, by the bound near one in Lemma~\ref{lem:means}, and they stay positive on the selected radii, since each ratio is real and within $C\kappa$ of one, by~\eqref{eq:cash} and the bound on the ratio for the centered part.
    For an arbitrary sufficiently large integer $w$, the same follows from the estimate on $a_w/a_r$ in the proof of Lemma~\ref{lem:innermost}, and the lower bounds pass to the limiting law at every such fixed radius.
    Hence, $\mathfrak a^0(k)=a_*(k)>0$.
    By the uniqueness of the limiting increments in Lemma~\ref{lem:compare-patch}, this number does not depend on the subsequence, and the exponent is unique as well, since two different powers cannot both give a finite nonzero limit.

    Finally, in~\eqref{eq:pointphysical}, the radius $\|n_*\|_\infty$ is $R_x+O(1)$, and the direction differs from $\zeta_x$ by $O(1/R_x)$, so the H\"older continuity of $\Psi_q$ bounds the latter error by $O_{z,q}(R_x^{-1/5})$.
    The leading term is real after the removal of the lattice phase.
    Since $\gamma\ge c(\log z)^{-1/32}$ and $\eta\le C|q|^2=O((\log z)^{-2})$, we may take $\sigma$ smaller than $\gamma/2-\eta$ to absorb the error in~\eqref{eq:pointphysical}.
    This proves Theorem~\ref{thm:exact}.
\end{proof}

\section{Asymptotics of the pair density}
\label{sec:pair-asymptotics}

We now complete the proof of Theorem~\ref{thm:main}.
Theorem~\ref{thm:exact} gives the exact asymptotics of the correlations of the smoothed densities, one reciprocal vector at a time, and Section~\ref{sec:first-shell} showed that the first shell of reciprocal vectors dominates the truncated pair density.
Combining the two gives the leading waves of the pair density, and the elastic tensor of Section~\ref{sec:limit} then determines how their amplitudes depend on the direction and the shape of the structure factor near the first reciprocal shell.

Throughout, $\mathcal K$ is the set of the six shortest nonzero vectors of $\mathcal T^*$, as in Theorem~\ref{thm:main}, and $\mathcal K_+\subset\mathcal K$ contains one vector from each pair $\{k,-k\}$.
We fix $k_0\in\mathcal K$ to set the normalization and put $q_0=k_0/\log z$; by the symmetry of the lattice, the exponent $\eta=\eta(q)$ of~\eqref{eq:eta} is the same for all $k\in\mathcal K$.
For the choice $h_i=1$, we use the superscript $0$ as in Section~\ref{sec:exact}.

\subsection{The leading waves}
\label{sec:exact-raw}

We first combine the expansion of Section~\ref{sec:first-shell}, in which the first shell of reciprocal vectors dominates, with the asymptotics of Theorem~\ref{thm:exact}.

\begin{proposition}
    \label{prop:leading-waves}
    There are $0<L_{0,\infty}<\infty$, continuous and strictly positive functions $A_k$, $k\in\mathcal K_+$, on the unit circle, and $\sigma>0$ such that, with $R=|x|$ and $\xi=x/R$, uniformly in the direction,
    \begin{equation}
        \label{eq:exact-raw}
        \rho^{(2)}(x)-\rho^2=R^{-\eta}L_{0,\infty}\Big(2\sum_{k\in\mathcal K_+}A_k(\xi)\cos(k\cdot x)+O_z(R^{-\sigma})\Big).
    \end{equation}
    Here, $L_{0,\infty}=a_*(k_0)^2$, with $a_*(k_0)$ as in Theorem~\ref{thm:exact}.
\end{proposition}

On the neighborhoods of the lattice points and of the centers of the triangular holes in Theorem~\ref{thm:pair-density}, all three cosines have the same sign and stay away from zero, so~\eqref{eq:exact-raw} gives $|\rho^{(2)}(x)-\rho^2|\asymp_zR^{-\eta}$ there.

\begin{proof}
    We take common subsequences for all the vectors of $\mathcal K$ and for both choices of the functions $h_i$, namely those of Section~\ref{sec:pointwise} and $h_i=1$.
    By~\eqref{eq:limit-pair}, the two expansions at a given vector have the same angular function, which is bounded away from zero, and the same exponent.
    Hence,
    \begin{equation}
        \label{eq:mark-constant}
        c_n(k)=B_k\,c_n^0(k)\big(1+O_z(\|n\|_\infty^{-\sigma})\big),\qquad B_k=\Big|\frac{\mathfrak a(k)}{\mathfrak a^0(k)}\Big|^2>0 .
    \end{equation}
    The constants for the functions $h_i$ of Section~\ref{sec:pointwise} refer to the chosen joint subsequence; we use rotations only for the choice $h_i=1$, and we allow $B_k$ to depend on $k$.

    Next, we relate the different vectors of the first shell by rotations.
    For each $k\in\mathcal K$, let $O_k$ be the rotation that carries $k_0$ to $k$.
    The rotation symmetry used in the proof of Lemma~\ref{lem:first-shell} gives
    \[
        c_n^0(k)=c^0_{D_\infty^{-1}O_k^{\mathrm t}D_\infty n}(k_0),
    \]
    since the transformation of the indices is an integer matrix that does not depend on the dilation.
    The transformed and the original radii are comparable, so~\eqref{eq:limit-pair} on both sides implies that the exponents agree throughout the shell.
    By~\eqref{eq:limit-mean}, the radial factor for $h_i=1$ at $k_0$ satisfies
    \begin{equation}
        \label{eq:L0-limit}
        L_0(R)=R^\eta\big|a^0_{\lfloor R\rfloor}(k_0)\big|^2=L_{0,\infty}+O_z(R^{-\sigma}),\qquad L_{0,\infty}=a_*(k_0)^2>0 .
    \end{equation}

    For the direction $\xi$, we put $\zeta_k=D_\infty^{-1}O_k^{\mathrm t}\xi$ and $l_k=\|\zeta_k\|_\infty$.
    The transformed index of $n_*$ differs from $R\zeta_k$ by $O(1)$, and the numbers $l_k$ are bounded above and away from zero.
    Thus,~\eqref{eq:mark-constant} and the formula~\eqref{eq:limit-pair} for $h_i=1$ at $k_0$ give the amplitudes
    \[
        A_k(\xi)=\frac{B_k}{(\det D_\infty)^2}\,l_k^{-\eta}\,\Psi_{q_0}(\zeta_k/l_k),
    \]
    with a rounding error of order $O_z(R^{-1/5})$ inside the parentheses of~\eqref{eq:exact-raw}, by the H\"older continuity of $\Psi_{q_0}$.
    The coefficients of opposite vectors are complex conjugates before the asymptotics are taken.
    Finally, $Q_1(x)=O_z(R^{-\eta})$ by~\eqref{eq:limit-pair}, so substituting into~\eqref{eq:raw-first} proves~\eqref{eq:exact-raw}, after taking $\sigma\le c_1/(\log z)^2$.
\end{proof}

\subsection{A finite-volume formula}
\label{sec:torus-formula}

Both $\eta$ and $L_{0,\infty}$ can be approximated on a single torus for each integer $r$, which gives a formula for them in terms of finite-volume expectations.
We use the round index $i=i(r)$ and the period $\ell=\lceil r^6\rceil$ of Section~\ref{sec:comparison}, and we write $k_{0,i}$ for the vector with the reciprocal index of $k_0$ at the corresponding dilation.

\begin{proposition}
    \label{prop:torus-formula}
    On this torus, let
    \[
        a^0_{v,\ell}=\E_{\nu_{i,\ell}}\cos\big((k_{0,i}/\log z)\cdot(u_0-U_v(0))\big),\qquad v=r,2r .
    \]
    For all large $r$, both numbers are positive, and
    \begin{equation}
        \label{eq:torus-formula}
        \eta_r=-\frac{2\log(a^0_{2r,\ell}/a^0_{r,\ell})}{\log2}=\eta+O_z(r^{-\sigma}),\qquad r^{\eta_r}(a^0_{r,\ell})^2=L_{0,\infty}+O_z(r^{-\sigma}\log r).
    \end{equation}
\end{proposition}

\begin{proof}
    By~\eqref{eq:compare-patch}, summed along paths of length $O(r)$, each of the two means differs from $a_v^0(k_0)$ by $O_z(r^{-5})$, and replacing $k_{0,i}$ by $k_0$ costs only $O_z(r^{-39})$, by the bound on $|s_i-s_\infty|$ and the boundedness of the increments.
    We then use Theorem~\ref{thm:exact} and $r^{\eta_r-\eta}=\exp((\eta_r-\eta)\log r)$, taking $\sigma<1$.
\end{proof}

\subsection{Angular dependence of the amplitudes}
\label{sec:raw-angular}

The amplitudes $A_k$ depend on the direction only through the elastic tensor, which the symmetry of the lattice makes isotropic in physical coordinates.
We write $P(p)=\Theta(D_\infty^{\mathrm t}p)$ for the elastic tensor in physical coordinates and $M_q=(\det D_\infty)|q_0|^2/(2\pi)^2$.

\begin{proposition}
    \label{prop:angular}
    There are constants $\mu_{\mathrm{el}}>0$ and $\lambda_{\mathrm{el}}$ with $\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}}>0$, bounded above and below by absolute constants, such that
    \begin{equation}
        \label{eq:isotropic}
        P(p)=\mu_{\mathrm{el}}|p|^2I+(\lambda_{\mathrm{el}}+\mu_{\mathrm{el}})\,pp^{\mathrm t}.
    \end{equation}
    Moreover,
    \begin{equation}
        \label{eq:raw-angular}
        \eta=\pi M_q\,\frac{\lambda_{\mathrm{el}}+3\mu_{\mathrm{el}}}{\mu_{\mathrm{el}}(\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}})},\qquad A_k(\xi)=A_k^*\exp\big(-\alpha\cos(2\angle(k,\xi))\big),
    \end{equation}
    for positive constants $A_k^*$, where $\alpha=-\pi M_q(\lambda_{\mathrm{el}}+\mu_{\mathrm{el}})/(2\mu_{\mathrm{el}}(\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}}))$ satisfies $|\alpha|<\eta/2$.
\end{proposition}

The coefficients $\mu_{\mathrm{el}}$ and $\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}}$ are the transverse and the longitudinal elastic moduli of the crystal, normalized per site, with displacements measured in units of $1/\log z$; thus, $\lambda_{\mathrm{el}}$ and $\mu_{\mathrm{el}}$ play the role of the Lam\'e coefficients.
In these terms, the formula for $\eta$ in~\eqref{eq:raw-angular} is the one predicted by the KTHNY theory for the decay of the positional correlations of a two-dimensional solid~\cite{nelson1979dislocation}: the exponent is proportional to $|k_0|^2(\lambda_{\mathrm{el}}+3\mu_{\mathrm{el}})/(\mu_{\mathrm{el}}(\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}}))$.

\begin{proof}
    The Gaussian limit inherits the dihedral symmetry of the finite-volume law of the displacements.
    In particular,
    \[
        P(Op)=O\,P(p)\,O^{\mathrm t}
    \]
    for the rotations by multiples of $\pi/3$ and the reflections that preserve the triangular lattice.
    Indeed, for $B=D_\infty^{-1}OD_\infty$, the symmetry of the lattice gives $\Sigma_\ell(B^{-\mathrm t}p)=O\,\Sigma_\ell(p)O^{\mathrm t}$ at the frequencies of the torus, since $B$ is unimodular over the integers.
    For a fixed nonzero $p_0$, we take frequencies $p$ with $\ell^{1/2}p\to p_0$ along the subsequence that defines $\Theta$; inverting, multiplying by $\ell$ and applying~\eqref{eq:wave}, we obtain $\Theta(B^{-\mathrm t}p_0)=O\,\Theta(p_0)O^{\mathrm t}$, and substituting $p_0=D_\infty^{\mathrm t}p$ gives the claim.
    Since $P$ is a symmetric matrix of quadratic forms, the identity extends to every rotation, just as a hexagonal crystal is elastically isotropic in its basal plane~\cite[Section~10]{landau1986theory}.
    Indeed, for fixed $p$ and $v$, the trigonometric polynomial $(Ov)^{\mathrm t}P(Op)Ov$ in the angle of the rotation has degree at most four and is invariant under the addition of $\pi/3$, so it is constant.
    Moreover, the reflection in the first coordinate axis makes $P((1,0))$ diagonal, and these two facts give~\eqref{eq:isotropic}; the bounds on the constants follow from the ellipticity bounds of Theorem~\ref{thm:gff}.
    Consequently,
    \[
        P(p)^{-1}=\frac1{\mu_{\mathrm{el}}}\,\frac I{|p|^2}+\Big(\frac1{\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}}}-\frac1{\mu_{\mathrm{el}}}\Big)\frac{pp^{\mathrm t}}{|p|^4}.
    \]

    Next, we compute the angular integrals.
    After the change of the frequency variable $p\mapsto D_\infty^{\mathrm t}p$, the measure $Q(p)\,dp$ of Section~\ref{sec:gaussian-computation} becomes, in polar coordinates $p=\varrho\omega$,
    \[
        M_q\Big(\frac1{\mu_{\mathrm{el}}}+\Big(\frac1{\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}}}-\frac1{\mu_{\mathrm{el}}}\Big)(\widehat q\cdot\omega)^2\Big)\frac{d\varrho}\varrho\,d\omega,\qquad\widehat q=q_0/|q_0| .
    \]
    Integrating over a circular annulus whose radii have the ratio $e$ in the original variables gives the formula for $\eta$, since the two radial endpoints still have the ratio $e$ in every new direction, and the average of $(\widehat q\cdot\omega)^2$ over the circle is $1/2$.
    Next, we extend $W_*$ by $W_*(v)=W_*(v/\|v\|_\infty)+\eta\log\|v\|_\infty$ for $v\ne0$, which agrees with the limiting constant in~\eqref{eq:ann-variance-constants}, by dilation.
    For Euclidean unit vectors $\xi$ and $\xi'$, we obtain
    \[
        W_*(D_\infty^{-1}\xi)-W_*(D_\infty^{-1}\xi')=M_q\int_{\mathbb S^1}\Big(\frac1{\mu_{\mathrm{el}}}+\Big(\frac1{\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}}}-\frac1{\mu_{\mathrm{el}}}\Big)(\widehat q\cdot\omega)^2\Big)\log\frac{|\omega\cdot\xi|}{|\omega\cdot\xi'|}\,d\omega .
    \]
    Indeed, the difference removes the constant terms of the two cosine integrals, and the cutoff $|\psi_A(D_\infty^{\mathrm t}p/t)|^2$ can be dropped in the limit by the tail estimate in the proof of Lemma~\ref{lem:variance-constants}, since $|D_\infty^{\mathrm t}\omega|$ is bounded above and away from zero.
    Here, the radial integral of $(\cos(v\varrho)-\cos(u\varrho))/\varrho$ equals $\log|u/v|$ for $uv\ne0$, as follows by rescaling the endpoints of a truncated integral.
    Finally, $\int_0^{2\pi}\cos(2v)\log|\cos v|\,dv=\pi$, by integration by parts, and the corresponding integral with the sine vanishes.
    Therefore, the displayed difference is $\alpha$ times the difference of the values of $\cos(2\angle(k_0,\cdot))$ at the two directions, and by the formula for $\Psi_{q_0}$ in the proof of Theorem~\ref{thm:exact} and the rotation through $O_k$, this proves the formula for $A_k$ in~\eqref{eq:raw-angular}.
    The bound $|\alpha|<\eta/2$ holds because $|\lambda_{\mathrm{el}}+\mu_{\mathrm{el}}|<\lambda_{\mathrm{el}}+3\mu_{\mathrm{el}}$, as $\mu_{\mathrm{el}}>0$ and $\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}}>0$.
\end{proof}

\subsection{Scaling profile in reciprocal space}
\label{sec:profile}

Finally, we translate the leading waves into reciprocal space.
Recall from Section~\ref{sec:model} that the structure factor $\mathcal S_\mu$ is the Fourier transform of the positive-definite tempered distribution $\rho\delta_0+(\rho^{(2)}(x)-\rho^2)\,dx$.
For $k\in\mathcal K$, we define the rescaled measures
\[
    \mathcal S_{\mu,R}(E)=\frac{R^\eta}{L_{0,\infty}}\,\mathcal S_\mu(k+R^{-1}E)
\]
on the plane, and we put
\[
    g_m=\frac{\Gamma(m+1-\eta/2)}{\Gamma(m+\eta/2)},\qquad I_m(t)=\sum_{l\ge0}\frac{(t/2)^{2l+m}}{l!\,(l+m)!},\qquad m\ge0 ;
\]
the functions $I_m$ are the modified Bessel functions of the first kind.

\begin{proposition}
    \label{prop:profile}
    As $R\to\infty$, the measures $\mathcal S_{\mu,R}$ converge vaguely to the measure with the positive density
    \begin{equation}
        \label{eq:profile}
        P_k(v)=A_k^*\,\pi2^{2-\eta}|v|^{\eta-2}\Big[g_0I_0(\alpha)+2\sum_{m\ge1}g_mI_m(\alpha)\cos(2m\angle(k,v))\Big],
    \end{equation}
    which is smooth for $v\ne0$.
    In particular, as $r\downarrow0$,
    \[
        \mathcal S_\mu(B_r(k))\sim A_k^*\,\frac{2^{3-\eta}\pi^2}\eta\,g_0I_0(\alpha)\,L_{0,\infty}\,r^\eta ,
    \]
    and every fixed sector of positive aperture receives a positive share of this mass in the limit.
\end{proposition}

\begin{proof}
    We test against a smooth function $\psi$ of compact support.
    The Fourier transform of $\psi(R(\cdot-k))$ at $x$ is $R^{-2}e^{-\mathrm ik\cdot x}\widehat\psi(x/R)$.
    Bounded sets of $x$, including the atom at zero, contribute $o(1)$, since $\eta<2$.
    In the remaining integral, we use~\eqref{eq:exact-raw} and put $x=Ry$; the integrands are then bounded by $C_z|y|^{-\eta}|\widehat\psi(y)|$, which is integrable, so the remainder tends to zero by dominated convergence, and all the nonconstant phase factors disappear in the limit, by the Riemann--Lebesgue lemma.
    Taking $A_{-k}=A_k$, we obtain
    \[
        \lim_{R\to\infty}\int\psi\,d\mathcal S_{\mu,R}=\int_{\R^2}|y|^{-\eta}A_k(y/|y|)\,\widehat\psi(y)\,dy ,
    \]
    and positivity extends the convergence to continuous compactly supported tests.

    To compute the density, we use coordinates whose first axis points along $k$, and we identify the plane with $\mathbb C$.
    The angular Fourier coefficients of $\exp(-\alpha\cos(2\arg y))$ at the frequencies $\pm2m$ are $(-1)^mI_m(\alpha)$, as follows by multiplying exponential series.
    Moreover, the Fourier transform of $|y|^{-\eta}e^{2\mathrm im\arg y}$ is $\pi2^{2-\eta}(-1)^mg_m|v|^{\eta-2}e^{2\mathrm im\arg v}$.
    To verify this identity, we multiply $(y_1+\mathrm iy_2)^{2m}$ by
    \[
        \frac1{\Gamma(m+\eta/2)}\int_0^\infty t^{m+\eta/2-1}e^{-t|y|^2}\,dt=|y|^{-2m-\eta},
    \]
    transform the Gaussian, and apply $\mathrm i^{2m}(\partial_{v_1}+\mathrm i\partial_{v_2})^{2m}$; each derivative contributes the factor $-(v_1+\mathrm iv_2)/(2t)$, since the same derivative kills that linear factor, and the substitution $|v|^2/(4t)$ in the resulting integral gives the formula.
    All these integrals converge absolutely after pairing with Schwartz tests, since the radial powers on both sides are locally integrable, and the negative angular frequencies follow by reflection.
    This proves~\eqref{eq:profile}.

    Finally, $g_0=\eta/2+O(\eta^2)$, $g_1=1+O(\eta)$ and $g_m\le Cm$ for $m\ge1$, by the recursion of the gamma function.
    Hence, the series in~\eqref{eq:profile} converges with all its angular derivatives, and the bracket equals $\eta/2+\alpha\cos(2\angle(k,v))+O(\eta^2)$, uniformly.
    By Proposition~\ref{prop:angular}, $2|\alpha|/\eta=|\lambda_{\mathrm{el}}+\mu_{\mathrm{el}}|/(\lambda_{\mathrm{el}}+3\mu_{\mathrm{el}})\le1-c$ for an absolute $c>0$, since $\mu_{\mathrm{el}}$ and $\lambda_{\mathrm{el}}+2\mu_{\mathrm{el}}$ are bounded above and away from zero, and this proves the positivity of $P_k$ for large $z$.
    Integrating $P_k$ over the Euclidean unit disk, whose boundary has zero limiting mass, gives the asymptotics of $\mathcal S_\mu(B_r(k))$, since the angular terms integrate to zero and $\int_{B_1}|v|^{\eta-2}\,dv=2\pi/\eta$; the positivity of $P_k$ gives the statement about sectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
    We take $\mu$ as in Proposition~\ref{prop:gibbs-limit}, which is a translation-invariant Gibbs measure of the hard-disk gas with $\operatorname{Re}M_6(\mu)=1-o_z(1)$, and which is extremal by Proposition~\ref{prop:extremality}.
    Part~\ref{itm:main-orientation} follows from these two propositions, as explained after Proposition~\ref{prop:extremality}.
    For part~\ref{itm:main-waves}, we take $\lambda=\lambda_\infty$, so that $\lambda\bA_2=D_\infty\Z^2$ and $\mathcal K$ is the first shell of its reciprocal lattice; the exponent $\eta$ of~\eqref{eq:eta} satisfies $c(\log z)^{-2}\le\eta\le C(\log z)^{-2}$, by the ellipticity bounds of Theorem~\ref{thm:gff}, and~\eqref{eq:main} is~\eqref{eq:exact-raw}.
    Part~\ref{itm:main-signs} follows from Theorem~\ref{thm:pair-density}, together with the remark after Proposition~\ref{prop:leading-waves}, which sharpens the bounds there to $|\rho^{(2)}(x)-\rho^2|\asymp_z|x|^{-\eta}$.
    Finally, part~\ref{itm:main-peaks} is the last assertion of Proposition~\ref{prop:profile}, with $C_k=A_k^*2^{3-\eta}\pi^2g_0I_0(\alpha)L_{0,\infty}/\eta$.
\end{proof}

\bibliographystyle{plain}
\bibliography{bibliography}

\appendix
\part*{Appendix}
\addcontentsline{toc}{part}{Appendix}

\section{Parameters and notation}
\label{app:notation}

Tables~\ref{tab:parameters} and~\ref{tab:parameters-2} list the parameters and the notation of Part~\ref{part:displacement} and of Parts~\ref{part:power-law} and~\ref{part:exact}, and Tables~\ref{tab:glossary} and~\ref{tab:glossary-2} list the terms that the paper introduces or borrows from~\cite{HD}.
Each entry points to the place where the parameter or term is defined.

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{7.6cm}l@{}}
        \toprule
        Symbol & Meaning & Defined in \\
        \midrule
        $z$ & fugacity of the hard-disk gas & Section~\ref{sec:model} \\
        $\bA_2$ & triangular lattice $\{m(2,0)+n(1,\sqrt3):m,n\in\Z\}$ of spacing two, as in~\cite{HD} & Section~\ref{sec:model} \\
        $\lambda$ & dilation of the limiting lattice $\lambda\bA_2$, equal to $1+(1+o_z(1))/\log z$ & Theorem~\ref{thm:main} \\
        $\mathcal K,\ \mathcal K_+$ & the six shortest nonzero reciprocal vectors of $\lambda\bA_2$, and one vector from each pair $\{k,-k\}$ & Theorem~\ref{thm:main} \\
        $\eta$ & exponent of the power law, of order $(\log z)^{-2}$ & Theorem~\ref{thm:main} \\
        $\sigma$ & exponent of the error term in~\eqref{eq:main} & Theorem~\ref{thm:main} \\
        $L_{0,\infty}$ & normalizing constant of the amplitudes & Theorem~\ref{thm:main} \\
        $A_k$ & angular profile of the wave with reciprocal vector $k$ & Theorem~\ref{thm:main} \\
        $d_0$ & radius of the neighborhoods where the signs are determined & Theorem~\ref{thm:main} \\
        $j$ & round index of the replacement procedures & Section~\ref{sec:two-configurations} \\
        $\ell,\ N$ & side length of the discrete torus, and $N=\ell^2$ & Section~\ref{sec:inputs} \\
        $s_j,\ \lambda_j$ & dilation parameter of~\cite[Proposition~11.2]{HD}, and $\lambda_j=1+s_j/\log z$ & Section~\ref{sec:inputs} \\
        $D,\ D_j$ & matrix with $D\Z^2=\bA_2$ (denoted by $B_0$ in~\cite{HD}), and $D_j=\lambda_jD$ & Section~\ref{sec:inputs} \\
        $\vartheta$ & uniformly random shift of the numbered configuration & Section~\ref{sec:inputs} \\
        $u$ & displacement field, measured in units of $1/\log z$ & Section~\ref{sec:inputs} \\
        $\varepsilon$ & smoothing scale of the lower walls, equal to $(\log z)^{-1/64}$ & Section~\ref{sec:two-configurations} \\
        $L$ & bound on the upper arguments, equal to $(\log\log z)^{1/40}$ & Section~\ref{sec:two-configurations} \\
        $i^{\mathrm{str}}$ & first index of the structural procedure & Section~\ref{sec:two-configurations} \\
        $m_0,\ m_i$ & parameters of~\cite{HD} that control how rare the defects removed at index $i$ are, with $m_0=L^{1.7}$ & Sections~\ref{sec:two-configurations} and~\ref{sec:reverse-steps} \\
        $d_i,\ B,\ \tau$ & outer radius at index $i$, with $d_{i+1}=Bd_i$, $B>4$, and $m_{i+1}\le\tau m_i$, $\tau<2$ & Section~\ref{sec:reverse-steps} \\
        $C_0$ & radius of a disk that contains every cell $V_v-y_v$ & Section~\ref{sec:restoration} \\
        \bottomrule
    \end{tabular}
    \caption{Parameters and notation of the introduction and of Part~\ref{part:displacement}.}
    \label{tab:parameters}
\end{table}

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{7.6cm}l@{}}
        \toprule
        Symbol & Meaning & Defined in \\
        \midrule
        $B_r(i),\ A_r(i)$ & square of radius $r$ about the site $i$, and the annulus $B_{2r}(i)\setminus B_r(i)$ & Section~\ref{sec:annular-transfer} \\
        $\mathcal F_r(i),\ P^i_r$ & $\sigma$-field of the information outside $B_r(i)$, and the conditional expectation given it & Section~\ref{sec:annular-transfer} \\
        $\theta,\ b$ & contraction factor and ratio of the squares in the decorrelation lemma, with $\log b\asymp(\log z)^{1/32}$ & Lemma~\ref{lem:mix-ann} \\
        $M_s,\ J_e$ & average of the squared wall curvatures over $B_{4s}$, and the total wall curvature of a bond & Section~\ref{sec:cutoff} \\
        $h_i,\ F_i,\ C_n$ & conditional characteristic function of the cell of site $i$, its product with the phase of $u_i$, and the correlation of $F_0$ and $F_n$ & Section~\ref{sec:pointwise} \\
        $q,\ \gamma$ & frequency divided by $\log z$, and the H\"older exponent $\log2/\log b$ & Section~\ref{sec:pointwise} \\
        $\phi_r(i),\ \phi_{r,s}$ & annular phase $e^{\mathrm iq\cdot U_r(i)}$, and the ratio of the annular phases at two radii & Section~\ref{sec:conditioning} \\
        $g_r,\ a_r,\ x_r$ & conditional mean of $F_0$ with the annular phase removed, its mean and its centered part & Section~\ref{sec:conditioning} \\
        $\kappa$ & size $|q|\sqrt{\log b}$ of one step of the phase & Section~\ref{sec:conditioning} \\
        $r_0,\ r_h,\ h_*$ & initial radius $\lceil(\log z)^{A_0}\rceil$, selected radii $r_0b^h$, and the index $\lceil3\log\log z\rceil$ & Section~\ref{sec:means} \\
        $\mathcal T^*$ & reciprocal lattice of $D_\infty\Z^2$ & Section~\ref{sec:two-configurations} \\
        $f,\ J_f$ & window for a reciprocal vector, and the correlation of the smoothed densities & Section~\ref{sec:fixed-windows} \\
        $\alpha_{\mathrm h}$ & damping exponent at high frequencies, $c_0(\log z)^{-33/32}$ & Lemma~\ref{lem:high-frequencies} \\
        $c_n(k)$ & limit of $C_n(k_j)$ along a subsequence & Section~\ref{sec:shrinking-windows} \\
        $\partial,\ \ell_0,\ w$ & lattice gradient along the three positive steps, the cutoff $\ell^{1/100}$, and the weight $\ell_0+d(x,y)$ & Section~\ref{sec:response} \\
        $\mathcal N,\ Z$ & size of the source of the response, and the second derivative of the response & Sections~\ref{sec:minimizer} and~\ref{sec:tensor} \\
        $s$ & exponent of the weighted estimate & Proposition~\ref{prop:weighted} \\
        $\Sigma_\ell,\ \Theta_\ell,\ \Theta$ & covariance of $u$ on the torus, finite-volume elastic tensor, and elastic tensor in index coordinates & Section~\ref{sec:limit} \\
        $\nu_\infty,\ \sigma_0$ & limiting law of the increments, and the exponent of the Gaussian approximation & Theorem~\ref{thm:gff} \\
        $R_x,\ \zeta_x$ & distance and direction of $x$ in index coordinates & Section~\ref{sec:exact} \\
        $a_r^0(k),\ a_*(k)$ & mean for $h_i=1$, and its normalized limit & Theorem~\ref{thm:exact} \\
        $\mathcal L_\infty,\ \Psi_q$ & normalization and angular function of the correlations of smoothed densities & Theorem~\ref{thm:exact} \\
        $\mu_{\mathrm{el}},\ \lambda_{\mathrm{el}},\ \alpha$ & elastic constants in physical coordinates, and the anisotropy of the amplitudes & Proposition~\ref{prop:angular} \\
        \bottomrule
    \end{tabular}
    \caption{Parameters and notation of Parts~\ref{part:power-law} and~\ref{part:exact}.}
    \label{tab:parameters-2}
\end{table}

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{8.4cm}l@{}}
        \toprule
        Term & Meaning & Defined in \\
        \midrule
        packing & locally finite set of centers at mutual distance at least two & Section~\ref{sec:model} \\
        hard-disk gas & finite-volume Gibbs distribution of a packing at fugacity $z$ & Section~\ref{sec:model} \\
        Gibbs measure & measure satisfying the Dobrushin--Lanford--Ruelle equations & Section~\ref{sec:model} \\
        intensity & expected number of disk centers per unit area & Section~\ref{sec:model} \\
        pair density & density of ordered pairs of distinct centers at a given separation & Section~\ref{sec:model} \\
        truncated pair density & the pair density minus the square of the intensity & Section~\ref{sec:model} \\
        structure factor & Fourier transform of the reduced covariance measure & Section~\ref{sec:model} \\
        order parameter & the average $s_X(x)$ of the sixth powers of the bond directions at a center $x$, as in~\cite{HD} & Section~\ref{sec:model} \\
        normalized sixth moment & $M_6(\mu)$, the expected sum of the order parameter per unit area, divided by $\rho_*$ & Section~\ref{sec:model} \\
        two-dimensional solid & state with long-range bond-orientational order and quasi-long-range positional order & Section~\ref{sec:background} \\
        structural procedure & first sequence of random replacements of~\cite{HD}, removing defects of the packing & Section~\ref{sec:strategy} \\
        positional procedure & second sequence of random replacements of~\cite{HD} & Section~\ref{sec:strategy} \\
        displacement field & the field $u$ in the representation $y_i=\vartheta+D_ji+u_i/\log z$ & Section~\ref{sec:strategy} \\
        wall potential & convex potential that keeps two neighboring disks apart & Section~\ref{sec:strategy} \\
        \bottomrule
    \end{tabular}
    \caption{Glossary of the terms of the introduction.}
    \label{tab:glossary}
\end{table}

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{8.4cm}l@{}}
        \toprule
        Term & Meaning & Defined in \\
        \midrule
        original configuration & the configuration $X$ of the conditioned periodic hard-disk gas & Section~\ref{sec:two-configurations} \\
        structural time, positional time & the stages after the structural rounds and after the positional rounds & Section~\ref{sec:two-configurations} \\
        final state & the state at positional time $j$ & Section~\ref{sec:two-configurations} \\
        numbered configuration & the configuration $Y$ of the final state, numbered by the sites of the discrete torus & Section~\ref{sec:two-configurations} \\
        lower margin & $2s_j+n_\beta\cdot\partial_eu$; to first order, $\log z$ times the gap between the two disks of a bond & Section~\ref{sec:two-configurations} \\
        upper argument & $n_d\cdot(s_jD\beta+\partial_eu)$ for a reference direction $d$ & Section~\ref{sec:two-configurations} \\
        neighborhood condition & the test of~\cite[Section~2.2]{HD} that a center has a crystalline neighborhood & Section~\ref{sec:numbered-branch} \\
        crystal event & the event of~\cite[Section~17.2]{HD} on which the procedures end in a numbered crystal configuration & Section~\ref{sec:numbered-branch} \\
        retained numbering & the numbering chosen at structural time $j$ and kept by the positional rounds & Section~\ref{sec:numbered-branch} \\
        wall part & the sum $H_0$ of the lower walls $U_-$ and the upper walls $U_+$ & Section~\ref{sec:displacement-bounds} \\
        weak interaction & the rest $H-H_0$ of the Hamiltonian & Section~\ref{sec:displacement-bounds} \\
        reverse step & the undoing of the replacements of one round, by redrawing the erased data & Section~\ref{sec:reverse-steps} \\
        polymer & connected set of centers drawn in a reverse step & Section~\ref{sec:reverse-steps} \\
        restricted draw & reverse step that uses only polymers near a target disk & Section~\ref{sec:localized-draws} \\
        possible bond & bond whose lower margin is below a small fixed threshold & Section~\ref{sec:variance} \\
        information & the collection of the differences $u_x-u_y$ over the pairs of sites of a set & Section~\ref{sec:annular-transfer} \\
        annular phase & the phase $e^{\mathrm iq\cdot U_r(i)}$ of the average displacement on an annulus & Section~\ref{sec:conditioning} \\
        selected radii & the radii $r_0b^h$ at which the means are compared & Section~\ref{sec:means} \\
        window & Schwartz function whose Fourier transform is supported near one reciprocal vector & Section~\ref{sec:fixed-windows} \\
        response & solution of the Poisson equation for a linear source or a tilt of the bonds & Section~\ref{sec:response} \\
        elastic tensor & energy per site of a uniform strain, relaxed by the fluctuations & Section~\ref{sec:inverse-covariance} \\
        \bottomrule
    \end{tabular}
    \caption{Glossary of the terms of the construction and of the proof.}
    \label{tab:glossary-2}
\end{table}

\end{document}